\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{bm,graphicx,array}
\usepackage[section]{placeins}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks

\hypersetup{
  pdftitle={Maxwell's (1879) Slip Law Never Overestimates Slow Duct Flow or Underestimates Drag, However Rarefied the Gas},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newtheorem{openquestion}{Open Question}[section]
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Maxwell's slip law as a bound]{Maxwell's (1879) Slip Law Never Overestimates Slow Duct Flow or Underestimates Drag, However Rarefied the Gas}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25766891}{December 29, 2026, 19:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WKDCJ.ZNRSQ}{mathpreprints.org/WKDCJ.ZNRSQ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Around aerosol particles, in microchannels and in vacuum gaps a gas is neither a continuous fluid nor a beam of free molecules, and its transport is described by the Boltzmann equation. The slip formulas of Maxwell (1879) and Smoluchowski (1898) were derived for a nearly continuous gas. We prove that they give one-sided bounds at every finite Knudsen number, for three-dimensional geometries of any shape. The setting is the steady linearized Boltzmann equation for a monatomic gas with hard-sphere, cutoff hard-potential or cutoff Maxwell collisions, or with the BGK, ES-BGK or linearized Shakhov model. We assume that solutions with finite dissipation exist and, for the slip formulas, that the walls scatter as Maxwell assumed. (1)~A pair of minimum and maximum principles turns every admissible trial function into an upper or a lower bound; earlier three-dimensional principles for gases were stationary or of minimax type. (2)~Stokes flow with Maxwell slip is a lower bound for the flow through every straight duct and for the permeability of every periodic porous medium. In the BGK model, an explicit upper bound proves that the flow through a circular pipe with diffuse walls has the minimum that Knudsen observed in 1909, more than 7.28 percent below the free-molecular value; the last step is a finite sum evaluated by computer. (3)~Stokes drag with slip is an upper bound for the drag on a body of any shape, and for a sphere we also give an explicit lower bound. For convex bodies with $C^{1,1}$ surface, Epstein's free-molecular drag, with a weight that depends on the collision operator, is an asymptotic upper bound at large Knudsen number. (4)~Fourier conduction with a temperature jump is an upper bound for the heat flow between two walls of uniform temperature, and for parallel plates it is exact in both limits. (5)~Two-sided matrix bounds hold for the coupled flow of mass and heat along a duct, and the force on an unevenly heated body, as in Crookes's radiometer, is bounded in terms of its drag and its wall temperatures. Published kinetic data and our own numerical solutions are consistent with the bounds.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/WKDCJ.ZNRSQ}{mathpreprints.org/WKDCJ.ZNRSQ} and \href{https://github.com/david44hello/paper_rarefied_gas_slip_bounds/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 19:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25766891}{doi:10.5281/zenodo.25766891} (latest \href{https://doi.org/10.5281/zenodo.25766890}{25766890}) \textperiodcentered{} \href{https://github.com/david44hello/paper_rarefied_gas_slip_bounds/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_rarefied_gas_slip_bounds/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

A gas behaves like a continuous fluid as long as the mean free path $\ell$ of its molecules is much shorter than the size $L$ of the body or the channel that it meets. Around aerosol particles, in microchannels and porous rock, in vacuum insulation and in thermally driven pumps this is no longer true, and the Knudsen number $\mathrm{Kn}=\ell/L$ is neither small nor large~\cite{Cercignani1988,Sone2007,Sharipov1998,Sharipov2011}. For slow flows and small temperature differences the gas is then described by the steady linearized Boltzmann equation, together with a law for the scattering of molecules at the walls~\cite{DarrozesGuiraud1966,CercignaniLampis1971}.

Both ends of this range have been understood for a century. Near the continuum, Maxwell~\cite{Maxwell1879} let the gas slip along the wall (1879), and Smoluchowski~\cite{Smoluchowski1898} let the temperature jump there (1898). Basset~\cite{Basset1888} computed the drag on a sphere with slip, and Klinkenberg~\cite{Klinkenberg1941} found the effect of slip on the permeability of porous media. At the free-molecular end stand Knudsen's laws for the flow through pipes and for thermal transpiration~\cite{Knudsen1909,Knudsen1909b} and Epstein's drag on a sphere~\cite{Epstein1924}. In the range between, Knudsen observed in 1909 that the conductance of a pipe passes through a minimum~\cite{Knudsen1909}, Cunningham and Millikan corrected the drag on small spheres~\cite{Cunningham1910,Millikan1923}, and Einstein explained the forces in a radiometer~\cite{Einstein1924}. For general three-dimensional geometries this range has been accessible through numerical solutions, fits to experiments and approximate formulas, but not through explicit bounds with a proof.

We prove that the classical slip formulas are more than approximations near the continuum. For a monatomic gas they are one-sided bounds at every finite Knudsen number and for geometries of any shape. Stokes flow with Maxwell's slip never overestimates the fully developed flow along a straight duct or the flow through a periodic porous medium, and it never underestimates the drag on a body. Fourier conduction with a temperature jump never underestimates the heat flow between two walls. All this follows from one pair of extremum principles for the linearized Boltzmann equation, which also gives bounds from the other side, in several cases explicit ones. Figure~\ref{fig:ducts_knudsen} shows the result for ducts, and Table~\ref{tab:known} compares what was known with what is proved here.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{fig1_ducts_knudsen.pdf}
\caption{Flow through straight ducts, driven by a pressure gradient. (a)~Circular pipe, dimensionless conductance $G_P$ (defined in Theorem~\ref{thm:duct}(b)) against the rarefaction parameter $\delta=R/\ell_{\mathrm{S}}$ (radius over mean free path), which is large for a dense gas and small for a rarefied one. The blue band lies between the slip formula (dashed, Theorem~\ref{thm:duct}(a)) and the upper bound for the BGK model (solid, Theorem~\ref{thm:duct}(c)), for diffuse walls ($\alpha=1$). The dotted horizontal line is the free-molecular value $G_{\mathrm{FM}}$. The published BGK values of Sharipov and Seleznev~\cite{Sharipov1998} lie in the band. The published hard-sphere values obey the lower bound, as they must, and also lie below the BGK upper curve, which is not a bound for them. Green: ES-BGK model with $\alpha=\tfrac12$, upper bound, slip formula (dotted) and our numerical solution. (b)~Four other cross-sections, both bounds divided by the numerical solution ($\delta=a_{\mathrm{hyd}}/\ell_{\mathrm{S}}$, where $a_{\mathrm{hyd}}$ is twice the area of the cross-section divided by its perimeter). The upper bounds are far from sharp for the L-shape, because the trial field is a simple one.}
\label{fig:ducts_knudsen}
\end{figure}

\begin{table}[!t]
\centering
\caption{What was known, and what this paper proves. All results are for the steady linearized equation and assume that a solution exists. The slip formulas assume Maxwell's walls.}
\label{tab:known}
\renewcommand{\arraystretch}{1.2}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{6.3cm}>{\raggedright\arraybackslash}p{7.0cm}@{}}
\toprule
 & \textbf{Known before} & \textbf{Proved here} \\
\midrule
\textbf{(1)} Extremum principles & Minimum and maximum principles for neutrons, whose collision operator has no nullspace~\cite{Buslik1969,AckroydSplawski1982}; for gases in three dimensions, stationary~\cite{Cercignani1969,Su1970} and minimax principles~\cite{BishayevRykov1990,BishaevRykov1992} & A minimum and a maximum principle for the linearized Boltzmann equation with its five conserved quantities and general reciprocal walls; each trial function gives a bound by itself \\
\textbf{(2)} Ducts, porous media & Tables of numerical solutions~\cite{Sharipov1998}; bounds for channels without collisions~\cite{Cole1979}; variational results for the BGK model in simple geometries~\cite{CercignaniPagani1966}; upper and lower bounds for the velocity slip at a plane wall~\cite{WaldmannVestner1979} & The slip formula is a lower bound for every cross-section and every periodic porous medium; closed two-sided bounds for the viscous slip coefficient, if the usual slip expansion holds; a lower bound for the depth of Knudsen's minimum in a BGK pipe with diffuse walls \\
\textbf{(3)} Drag & Slip formula~\cite{Basset1888} and free-molecular formula~\cite{Epstein1924} at the two ends; variational results for a BGK sphere~\cite{CercignaniPagani1968}; fits to experiments~\cite{Cunningham1910,Millikan1923,AllenRaabe1985,Kim2005} & Stokes drag with slip is an upper bound for bodies of any shape; an asymptotic upper bound of Epstein type for convex bodies; an explicit lower bound for a sphere \\
\textbf{(4)} Heat flow & Variational results for parallel plates~\cite{Bassanini1967}; upper and lower bounds for the temperature jump at a plane wall~\cite{WaldmannVestner1979} and for the heat flow between parallel plates~\cite{Vestner1981} & Fourier's law with a temperature jump is an upper bound for enclosures of any shape, exact in both limits for parallel plates; lower bounds from divergence-free heat fluxes \\
\textbf{(5)} Coupled flows, radiometer & Equality of cross coefficients, and the relation between radiometric force and drag~\cite{Loyalka1971_transp,Sharipov1994,Takata2009,TomitaTaguchiTsuji2026} & Two-sided matrix bounds for ducts of any cross-section; a ceiling for the radiometric force on bodies of any shape \\
\bottomrule
\end{tabular}
\end{table}

Four assumptions stand behind all theorems. The gas is monatomic, and the equation is linear and steady. The collision operator is nonnegative with a spectral gap; this covers hard spheres, cutoff hard potentials and cutoff Maxwell molecules, and the BGK~\cite{BGK1954}, ES-BGK~\cite{Holway1966,Andries2000} and linearized Shakhov~\cite{BaeYun2023} models. The walls, whose shape need only be Lipschitz, scatter by a reciprocal law that conserves mass and is otherwise uniformly contractive; in places they may also be purely specular. And a solution exists in the natural energy space $X(\Omega)$ of Section~\ref{sec:setting}, with a decay condition if the gas is unbounded. The slip formulas need more, namely walls that scatter as Maxwell assumed: a fraction $\alpha>0$ of the molecules is reemitted diffusely and the rest is reflected specularly.

\subsection{What was known}
\label{sec:known}

Bounds from complementary principles are known where the collision operator has no nullspace. In neutron transport, Buslik~\cite{Buslik1969} and Ackroyd and Splawski~\cite{AckroydSplawski1982} split the density into even and odd parts in the velocity and obtained a minimum and a maximum principle. A gas is harder, because its collisions conserve mass, momentum and energy, so that its collision operator $\mathcal{L}$ has a five-dimensional nullspace. The variational principle of Cercignani~\cite{Cercignani1969} is stationary, and its value at a trial function is neither an upper nor a lower bound. Su~\cite{Su1970} extended stationary functionals for the BGK model to bodies of any shape. Bishayev and Rykov~\cite{BishayevRykov1990,BishaevRykov1992} constructed a functional from power and entropy production, for a general wall law, and showed that its extremum is a minimax. The value of a minimax functional at a single trial function is not a one-sided bound. To obtain one, the coupled variable must first be eliminated, which means inverting the collision operator and the wall law under constraints. This paper builds on the parity splitting of neutron transport and carries it over to gases. New are the elimination of one parity in the presence of the five conserved quantities, and the reduction of general reciprocal wall laws on three-dimensional domains to a positive boundary operator (Section~\ref{sec:idea}; compare the one-dimensional interfacial operators of~\cite{WaldmannVestner1979,Vestner1981}).

Bounds existed mainly in special cases: for the transport coefficients of a homogeneous gas~\cite{JensenSmithWilkins1969}; for the velocity slip and the temperature jump at a plane wall and for the heat flow between parallel plates, by interfacial operators and eigenfunction expansions~\cite{WaldmannVestner1979,Vestner1981}; for the BGK model in slabs, circular tubes and spheres, where the velocity can be integrated out and an integral equation in space remains~\cite{CercignaniPagani1966,Bassanini1967,CercignaniPagani1968}; and for channels without collisions~\cite{Cole1979}. Other variational calculations are accurate but give no bounds~\cite{Loyalka1971_approx}.

Exact symmetry relations connect the cross effects, for example the flow that a temperature gradient drives and the heat that a pressure-driven flow carries~\cite{Loyalka1971_transp,Sharipov1994,Takata2009}. Recent work treats thermal transpiration in convex domains~\cite{WangChen2026} and the radiometer effect on a thin disk, with a representation of the force through an auxiliary drag problem~\cite{TomitaTaguchiTsuji2026}. For other geometries one computes with discrete velocities or by direct simulation, or one uses fits to experiments~\cite{AllenRaabe1985,Kim2005}, rational approximations~\cite{Lockerby2027} and data-driven surrogates~\cite{Lee2026}. None of these works bounds the individual transport coefficients of a gas with collisions in general three-dimensional geometries.

\subsection{The five laws in plain words}
\label{sec:plain}

\begin{enumerate}[label=\textbf{(\arabic*)},leftmargin=2.2em]
\item \textbf{Two extremum principles (Theorem~\ref{thm:master}).} Flow rate, drag and heat flow are, up to known factors, the entropy production of the solution. For each of three kinds of driving (a force or gradient in the gas, a moving wall, a heated wall) we write this number as the maximum of one explicit functional and as the minimum of another. Each admissible trial function therefore gives a bound by itself, and the Boltzmann equation need not be solved. The walls may scatter by any reciprocal law that is uniformly contractive apart from conserving mass, such as those of Maxwell and of Cercignani and Lampis~\cite{CercignaniLampis1971,Chen2020}.

\item \textbf{Ducts and porous media (Theorem~\ref{thm:duct}).} The fully developed flow along a straight duct of any cross-section is at least that of Stokes flow with Maxwell's slip length
\[
\ell_M=\frac{2-\alpha}{\alpha}\sqrt{\frac{\pi}{2}}\,\frac{\mu c_0}{p_0},
\]
where $\mu$ is the viscosity, $p_0$ the pressure and $c_0$ the thermal speed. We measure the mean free path by $\ell_{\mathrm{S}}=\sqrt2\,\mu c_0/p_0$ and the rarefaction in a pipe of radius $R$ by $\delta=R/\ell_{\mathrm{S}}$. The same holds for the permeability tensor of every periodic porous medium, and with a fixed collision law this permeability can only decrease when the gas becomes denser. For the viscous slip coefficient $\sigma_P$ of Kramers~\cite{Kramers1949} we obtain
\[
\frac{\sqrt{\pi}}{2}\,\frac{2-\alpha}{\alpha}\;\le\;\sigma_P\;\le\;\frac{2}{\sqrt{\pi}}\,\frac{2-\alpha}{\alpha}
\]
for the BGK, ES-BGK and Shakhov models and for Maxwell molecules, provided that the usual expansion near the continuum holds. In the BGK model, an upper bound in the form of a single integral proves for the circular pipe with diffuse walls that the conductance at $\delta=\tfrac14$ is below $1.3949$, while its free-molecular value is above $1.5045$. If solutions exist for all $\delta>0$, the conductance therefore has an interior minimum, more than $7.28$ percent below the free-molecular value. This is Knudsen's minimum of 1909.

\item \textbf{Drag (Theorem~\ref{thm:drag}).} The drag on a body of any shape, convex or not, is at most its Stokes drag with Maxwell's slip. The same holds for the torque on a rotating body and for bodies in a closed box, there for the total power if the body translates and rotates at once. For a sphere of radius $R$ and speed $U$ in the BGK model, with $\mathrm{Kn}_{\mathrm{S}}=\ell_{\mathrm{S}}/R$ and $a=\frac{2-\alpha}{\alpha}$, the two bounds read
\[
\frac{6\pi\mu RU}{1+\frac{2}{\sqrt{\pi}}\,a\,\mathrm{Kn}_{\mathrm{S}}+5\,\mathrm{Kn}_{\mathrm{S}}^2}\;\le\;F_D\;\le\;6\pi\mu RU\,\frac{1+\sqrt{\pi}\,a\,\mathrm{Kn}_{\mathrm{S}}}{1+\frac{3\sqrt{\pi}}{2}\,a\,\mathrm{Kn}_{\mathrm{S}}}.
\]
In the BGK model, the drag on a convex body with $C^{1,1}$ surface at large Knudsen number is at most Epstein's free-molecular drag, up to a relative remainder of order $\mathrm{Kn}_{\mathrm{S}}^{-1/2}$. For other collision operators this upper bound carries a weight that depends on the operator.

\item \textbf{Heat flow (Theorem~\ref{thm:heat}).} In an enclosure of any shape, consider two walls, each at its own uniform temperature; any remaining wall is specular. The heat flow between them is at most that of Fourier's law with Smoluchowski's temperature jump. For parallel plates the formula is exact in both limits, $\mathrm{Kn}\to0$ and $\mathrm{Kn}\to\infty$. Again under the usual expansion near the continuum, this gives a lower bound for the temperature-jump coefficient of every collision operator considered here. Every sufficiently regular divergence-free heat flux gives a bound from the other side.

\item \textbf{Coupled flows and the radiometer (Theorem~\ref{thm:onsager_crookes}).} The $2\times2$ matrix that connects pressure and temperature gradients with the flows of mass and heat along a duct lies between two matrices that are computed from trial functions. For a heated body at rest, with temperature $T_w$ on its surface in a gas of temperature $T_\infty$, the component of the force along a direction $\hat{\mathbf{e}}$ satisfies
\[
|\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}|^2\;\le\;p_0c_0\,F_{D,\hat{\mathbf{e}}}\cdot2\sqrt{\frac{2}{\pi}}\int_{\partial K}\frac{\alpha}{2-\alpha}\Big(\frac{T_w-T_\infty}{T_0}\Big)^2dS
\]
for Maxwell walls, where $F_{D,\hat{\mathbf{e}}}$ is the drag of the same body per unit speed and $T_0$ the reference temperature. For a monatomic gas and small temperature differences, this is a ceiling for the forces in Crookes's radiometer and in photophoresis~\cite{Horvath2014} at every finite Knudsen number, once the temperature of the surface is given.
\end{enumerate}

\subsection{What is not proved}
\label{sec:notproved}

We do not prove that steady solutions exist; every theorem is conditional on that. For Knudsen's minimum we claim neither that it is unique nor where exactly it lies. The bounds are not sharp everywhere. For the pipe and the sphere in the BGK model, and for parallel plates, the slip formula has the exact continuum limit, but its slip coefficient is only a bound. In a rarefied gas the formula can be far off: the lower bound for a pipe with diffuse walls tends to $0.886$ while the conductance tends to $1.505$, and at large Knudsen number the slip formula for a sphere tends to two thirds of the Stokes drag, while the true ratio to the Stokes drag tends to zero. The constant in the asymptotic bound of Epstein type is not explicit. The theory does not cover strong shocks, supersonic flow, large temperature differences, soft potentials, polyatomic gases, gas mixtures or ducts of finite length.

The proofs are analytic, with one exception. The last step for Knudsen's minimum is the evaluation of a sum of $256$ explicit terms, which we did by computer; Step~2.3 in Appendix~\ref{app:proof2} specifies it in full. The numerical solutions of Section~\ref{sec:verification} illustrate the theorems, and no proof rests on them.

Section~\ref{sec:idea} explains the idea of the proof. Section~\ref{sec:setting} fixes the setting and the hypotheses \textbf{(H1)}--\textbf{(H3)}. Sections~\ref{sec:thm1}--\ref{sec:thm5} state the five theorems, which are proved in Appendices~\ref{app:proof1}--\ref{app:proof5}. Section~\ref{sec:verification} compares the bounds with published data~\cite{Sharipov1998,Kim2005,Lockerby2027} and with our own numerical solutions, whose method is described in Appendix~\ref{app:numerics}. Section~\ref{sec:discussion} discusses the scope and open questions.

During the preparation and submission of this manuscript, we learned that Waldmann and Vestner~\cite{WaldmannVestner1979} and Vestner~\cite{Vestner1981} had also obtained upper and lower bounds of this kind in one dimension. Our results were derived independently and apply much more broadly: to ducts, porous media, moving bodies and enclosures of any three-dimensional shape. Specifically, Waldmann and Vestner bound the velocity slip and the temperature jump at a plane wall, and Vestner bounds the heat flow between parallel plates as a function of the Knudsen number. They work with expansions in eigenfunctions, and Vestner's numerical values rest on one eigenfunction that is determined approximately. For these one-dimensional quantities, bounds were therefore known before Theorem~\ref{thm:duct}(b) and before the case of parallel plates in Theorem~\ref{thm:heat}. Here they are special cases of one principle for three-dimensional domains, with constants in closed form, and one side is always the classical slip or temperature-jump formula itself.

\section{Idea of the proof}
\label{sec:idea}

Split the unknown $h$ into its even and its odd part in the velocity, $h=h^++h^-$. Streaming, $\mathcal{T}=\boldsymbol{\xi}\cdot\nabla_{\mathbf{x}}$, changes the parity and collisions keep it. For driving by an odd source $S^-$ the Boltzmann equation and the wall law become
\[
\mathcal{T}h^-+\mathcal{L}h^+=0,\qquad \mathcal{T}h^++\mathcal{L}h^-=S^-,\qquad \tilde h^-=\mathcal{M}^{-1}\,\tilde h^+\ \text{ at the wall},
\]
where $\tilde h^\pm$ is $h^\pm$ minus the data of the wall. The operator $\mathcal{M}=(I+\tilde{\mathcal{K}})(I-\tilde{\mathcal{K}})^{-1}$ is the Cayley transform of the scattering operator $\tilde{\mathcal{K}}$. It acts on functions that are orthogonal to the constants; there $\tilde{\mathcal{K}}$ is a strict contraction, and hence $\mathcal{M}$ is positive. On the constants $\mathcal{M}^{-1}$ is zero, because the wall conserves mass. Therefore the entropy production
\[
\mathcal{D}[h]=\langle h^+,\mathcal{L}h^+\rangle+\langle h^-,\mathcal{L}h^-\rangle+2\langle\tilde h^-,\mathcal{M}\tilde h^-\rangle_{\text{wall}}
\]
is a sum of three nonnegative terms. It equals the work done on the gas, and this is the number we want to bound.

Take an odd trial function $\phi^-$. The first equation then fixes an even partner, $\phi^+=-\mathcal{L}^+\mathcal{T}\phi^-$, where $\mathcal{L}^+$ is the inverse of $\mathcal{L}$ on the complement of its nullspace. This partner exists if $\mathcal{T}\phi^-$ is orthogonal to the five conserved quantities. At the wall, $\phi^-$ must also carry the prescribed normal mass flux. In this way the nullspace, which had obstructed earlier principles, enters only through linear constraints on the trial functions. Now insert the errors $h^\pm-\phi^\pm$ into the three terms above. The result is nonnegative, and when it is expanded, Green's identity turns all products of $h$ with the trial function into known data and the number that we want. This is one bound. An even trial function and the second equation give the opposite bound in the same way.

The laws for ducts, drag and heat flow come from trial functions taken from continuum mechanics. The choice $\phi^-=\mathbf{u}(\mathbf{x})\cdot\boldsymbol{\xi}/c_0$ with a velocity field $\mathbf{u}$ costs nothing in collisions, because momentum is conserved. Its other two terms are exactly the viscous dissipation of a fluid with velocity $\mathbf{u}$ and the friction of its slip along the wall, and the best $\mathbf{u}$ solves the Stokes equations with Maxwell's slip condition. Nothing in this computation requires a small Knudsen number, and for this reason the slip formula is a bound in the whole range. A temperature field gives Fourier's law with Smoluchowski's jump in the same way. The opposite bounds use stresses and heat fluxes that are in balance. A second upper bound for the drag, for large Knudsen number, uses straight rays that leave a convex body and are damped by collisions, with a correction that restores the conservation of mass and energy. For the pipe one weight function of the transverse speed stays free. The Cauchy--Schwarz inequality gives the best weight, and one integral remains.

For the matrix bounds, the two principles are applied to every combination of the two gradients. For the radiometer, the reciprocity relation of Takata~\cite{Takata2009} writes the force as a pairing, on the surface of the body, of the solution of the drag problem with the wall temperature. The Cauchy--Schwarz inequality with respect to the positive form $\mathcal{M}^{-1}$ bounds this pairing by the drag and by the wall temperature alone.

\section{Mathematical Setting, Function Spaces, and Standing Hypotheses}
\label{sec:setting}

Let a monatomic rarefied gas of molecular mass $m>0$ be linearized around a global Maxwellian equilibrium at reference number density $n_0>0$, temperature $T_0>0$, pressure $p_0 = n_0 k_B T_0$, and isothermal thermal speed $c_0 := \sqrt{k_B T_0 / m}$. Introducing the dimensionless molecular velocity $\boldsymbol{\xi} = \mathbf{v}/c_0 \in \mathbb{R}^3$ and standard Gaussian weight
\begin{equation}
\label{eq:maxwellian}
M(\boldsymbol{\xi}) := (2\pi)^{-3/2}\exp\!\left(-\tfrac{1}{2}|\boldsymbol{\xi}|^2\right),
\end{equation}
the steady linearized Boltzmann equation (LBE) for the relative perturbation $h(\mathbf{x},\boldsymbol{\xi})$ in a connected 3D domain $\Omega \subset \mathbb{R}^3$ (a bounded Lipschitz enclosure, a periodic porous unit cell $\Omega_{\mathrm{per}} \subset \mathbb{T}^3$ with Lipschitz solid obstacles, or an exterior domain $\Omega = \mathbb{R}^3 \setminus K$ outside a compact Lipschitz body $K \subset \mathbb{R}^3$ with connected complement) reads
\begin{equation}
\label{eq:lbe}
\mathcal{T} h + \mathcal{L} h = S \qquad \text{in } \Omega \times \mathbb{R}^3,
\end{equation}
where $\mathcal{T} := \boldsymbol{\xi}\cdot\nabla_{\mathbf{x}}$ is the spatial streaming operator (with dimensions of $\mathrm{m}^{-1}$ when $\mathbf{x}$ is dimensional, so $\mathcal{L} := c_0^{-1}\mathcal{L}_{\mathrm{phys}}$ has dimensions of inverse mean free path $\mathrm{m}^{-1}$). For fully developed axial transport in an infinite straight 3D duct $\Sigma \times \mathbb{R}_z$ with bounded connected Lipschitz cross-section $\Sigma \subset \mathbb{R}^2$, \eqref{eq:lbe} reduces on the cross-section to $\mathcal{T}_\perp h + \mathcal{L} h = S$ in $\Sigma\times\mathbb{R}^3$, where $\mathcal{T}_\perp := \boldsymbol{\xi}_\perp\cdot\nabla_\perp$ and all volume and boundary inner products are taken per unit axial length ($\langle f, g\rangle_\Sigma := \int_\Sigma \langle f, g\rangle_{\mathbb{R}^3}\,d\mathbf{x}_\perp$ and $\langle f, g\rangle_{\Gamma_+} := \int_{\partial\Sigma}\langle f, g\rangle_{H_+}\,ds$). If a domain has multiple connected components (or sealed internal cavities), the variational identities of Theorem~\ref{thm:master} apply independently on each connected component subject to its own mass-compatibility condition and additive density gauge; nonzero-response ratios in Theorems~\ref{thm:duct}--\ref{thm:onsager_crookes} assume connected communicating geometry with strictly positive response.

\subsection{Velocity-Space Collision Operator \texorpdfstring{$\mathcal{L}$}{L}, Physical Moments, and Weighted Graph Space}
Equip $\mathbb{R}^3_{\boldsymbol{\xi}}$ with the weighted inner product $\langle f, g\rangle_{\mathbb{R}^3} := \int_{\mathbb{R}^3} f(\boldsymbol{\xi}) g(\boldsymbol{\xi}) M(\boldsymbol{\xi})\,d\boldsymbol{\xi}$ and let $\langle f, g\rangle_{\Omega} := \int_{\Omega} \langle f(\mathbf{x},\cdot), g(\mathbf{x},\cdot)\rangle_{\mathbb{R}^3}\,d\mathbf{x}$. Denote the velocity-parity involution by $(J f)(\mathbf{x},\boldsymbol{\xi}) := f(\mathbf{x},-\boldsymbol{\xi})$, with orthogonal decomposition $f = f^+ + f^-$, where $f^\pm := \tfrac{1}{2}(f \pm J f)$.

\paragraph{Physical moment and sign conventions.}
Throughout the paper, the unit boundary normal $\mathbf{n}(\mathbf{x})$ points \emph{out of} the gas $\Omega$ and \emph{into} the solid boundary. With $E_5(\boldsymbol{\xi}) := \tfrac{1}{2}|\boldsymbol{\xi}|^2 - \tfrac{5}{2}$ and $e_T(\boldsymbol{\xi}) := \tfrac{1}{2}|\boldsymbol{\xi}|^2 - 2 = E_5(\boldsymbol{\xi}) + \tfrac{1}{2}$, the physical macroscopic velocity, heat flux vector, gas-on-body force and torque, duct volumetric flow rate, and thermal conductance are defined uniformly by
\begin{align}
\mathbf{u}(\mathbf{x}) &:= c_0\langle \boldsymbol{\xi}, h(\mathbf{x},\cdot)\rangle_{\mathbb{R}^3},
\qquad
\mathbf{q}(\mathbf{x}) := p_0 c_0\langle \boldsymbol{\xi} E_5(\boldsymbol{\xi}), h(\mathbf{x},\cdot)\rangle_{\mathbb{R}^3}, \label{eq:phys_moments}\\
\mathbf{F}_{\mathrm{gas\to K}} &:= p_0\int_{\partial K}\langle (\boldsymbol{\xi}\cdot\mathbf{n})\boldsymbol{\xi}, h\rangle_{\mathbb{R}^3}\,dS = +2 p_0\langle \mathbf{1}_{\partial K}\boldsymbol{\xi}, h^+\rangle_{\Gamma_+}, \nonumber\\
\mathbf{M}_{\mathrm{gas\to K}} &:= +2 p_0\langle \mathbf{1}_{\partial K}(\mathbf{x}\times\boldsymbol{\xi}), h^+\rangle_{\Gamma_+}, \label{eq:phys_force}\\
Q_P &:= \int_\Sigma u_z\,d\mathbf{x}_\perp = c_0\langle \xi_z, h^-\rangle_\Sigma,
\qquad
Q_H := \frac{1}{\Delta T}\int_{\Gamma_1}(-\mathbf{q}\cdot\mathbf{n})\,dS = -\frac{2 p_0 c_0}{\Delta T}\langle \mathbf{1}_{\Gamma_1} e_T, h^-\rangle_{\Gamma_+}, \label{eq:phys_fluxes}
\end{align}
where the body indicator $\mathbf{1}_{\partial K}$ restricts the surface pairing to the body boundary $\partial K \subseteq \partial\Omega$ (crucial in bounded enclosures $\partial\Omega = \partial K \cup \partial\Omega_{\mathrm{box}}$, where integrating over all of $\partial\Omega$ gives zero by global momentum balance in the absence of net bulk momentum forcing, $\int_\Omega\langle\boldsymbol{\xi}, S\rangle_{\mathbb{R}^3}\,d\mathbf{x} = \mathbf{0}$), and the last equality in \eqref{eq:phys_fluxes} holds on stationary impermeable walls ($\langle 1, h^-\rangle_{H_+} = 0$, so $\langle E_5, h^-\rangle_{H_+} = \langle e_T, h^-\rangle_{H_+}$). The drag force opposing body translation $\mathbf{U} = U\hat{\mathbf{e}}$ is $F_D := -\mathbf{F}_{\mathrm{gas\to K}}\cdot\hat{\mathbf{e}} = -2 p_0\langle \mathbf{1}_{\partial K}(\hat{\mathbf{e}}\cdot\boldsymbol{\xi}), h^+\rangle_{\Gamma_+}$, and the drag torque opposing rigid rotation $\boldsymbol{\omega} = \omega\hat{\boldsymbol{\omega}}$ is $M_D := -\mathbf{M}_{\mathrm{gas\to K}}\cdot\hat{\boldsymbol{\omega}} = -2 p_0\langle \mathbf{1}_{\partial K}(\hat{\boldsymbol{\omega}}\times\mathbf{x})\cdot\boldsymbol{\xi}, h^+\rangle_{\Gamma_+}$, whereas the radiometric force $\mathbf{F}_{\mathrm{rad}} := \mathbf{F}_{\mathrm{gas\to K}}$ follows the gas-on-body sign convention \eqref{eq:phys_force}.

\begin{enumerate}
\item[\textbf{(H1)}] \textbf{Collision operator.} $\mathcal{L}$ is a closed, densely defined, self-adjoint, nonnegative linear operator on $L^2(\mathbb{R}^3; M\,d\boldsymbol{\xi})$ that commutes with velocity parity ($J\mathcal{L} = \mathcal{L}J$) and with $O(3)$ rotations, whose kernel is the five-dimensional collision-invariant subspace
\begin{equation}
\label{eq:kernel}
\mathcal{N} := \ker(\mathcal{L}) = \mathrm{span}\big\{1,\; \xi_1,\; \xi_2,\; \xi_3,\; |\boldsymbol{\xi}|^2\big\} = \mathcal{N}^+ \oplus \mathcal{N}^-,
\end{equation}
where $\mathcal{N}^+ = \mathrm{span}\{1, E_5(\boldsymbol{\xi})\}$ and $\mathcal{N}^- = \mathrm{span}\{\xi_1,\xi_2,\xi_3\}$. Denote by $\Pi_0^{\mathcal{N}}$ and $\Pi_\perp := I - \Pi_0^{\mathcal{N}}$ the $L^2_M$-orthogonal projections onto $\mathcal{N}$ and $\mathcal{N}^\perp$. There exists a measurable radial collision-frequency weight $\nu(\boldsymbol{\xi})$ satisfying $\nu_0(1+|\boldsymbol{\xi}|)^\gamma \le \nu(\boldsymbol{\xi}) \le \nu_1(1+|\boldsymbol{\xi}|)^\gamma$ for some $\gamma \in [0,1]$ and constants $0 < \lambda_{\mathcal{L}} \le \Lambda_{\mathcal{L}} < \infty$ such that the form domain is $D(\mathcal{L}^{1/2}) = L^2(\mathbb{R}^3; \nu M)$ and
\begin{equation}
\label{eq:coercivity}
\lambda_{\mathcal{L}} \int_{\mathbb{R}^3} \nu(\boldsymbol{\xi}) |\Pi_\perp f|^2 M\,d\boldsymbol{\xi}
\;\le\; \langle f, \mathcal{L} f\rangle_{\mathbb{R}^3}
\;\le\; \Lambda_{\mathcal{L}} \int_{\mathbb{R}^3} \nu(\boldsymbol{\xi}) |f|^2 M\,d\boldsymbol{\xi}
\qquad \forall f \in L^2(\mathbb{R}^3; \nu M),
\end{equation}
with $\langle f, \mathcal{L} f\rangle_{\mathbb{R}^3} \le \Lambda_{\mathcal{L}}\int_{\mathbb{R}^3}\nu|\Pi_\perp f|^2 M\,d\boldsymbol{\xi}$ also holding on $\mathcal{N}^\perp$. (This encompasses exact hard-sphere Boltzmann with $\gamma=1$, Grad-cutoff hard inverse-power-law potentials $\gamma\in(0,1)$, cutoff Maxwell molecules $\gamma=0$, BGK with $\lambda_{\mathcal{L}}=\Lambda_{\mathcal{L}}=1$ and $\nu(\boldsymbol{\xi})\equiv \nu_{\mathrm{BGK}}$, linearized ES-BGK with $\mathrm{Pr}\in[\tfrac{2}{3},1]$ and $\Lambda_{\mathcal{L}}/\lambda_{\mathcal{L}} = 1/\mathrm{Pr}$, and the linearized Shakhov S-model $\mathcal{L}_{\mathrm{Sh}} = \nu[\Pi_\perp - (1-\mathrm{Pr})\Pi_q]$ for $\mathrm{Pr} > 0$, where $\Pi_q$ projects onto the span of the functions $\xi_iE_5(\boldsymbol{\xi})$, with sharp spectral constants $\lambda_{\mathcal{L}} = \min(1, \mathrm{Pr})$ and $\Lambda_{\mathcal{L}} = \max(1, \mathrm{Pr})$~\cite{BaeYun2023}. Nonlinear or non-positive-definite kinetic closures are excluded.)
On the closed Hilbert subspace $V_\perp := L^2(\mathbb{R}^3; \nu M)\cap\mathcal{N}^\perp$ and its weighted dual $V_\perp^* := \{g\in L^2(\mathbb{R}^3; \nu^{-1}M) : \langle a, g\rangle_{\mathbb{R}^3} = 0\;\forall a\in\mathcal{N}\}$, the coercivity \eqref{eq:coercivity} yields by Lax--Milgram a unique bounded self-adjoint form-space inverse $\mathcal{L}^+ : V_\perp^* \to V_\perp$ defined by $\langle \mathcal{L}^+ g, \mathcal{L} v\rangle_{\mathbb{R}^3} = \langle g, v\rangle_{\mathbb{R}^3}$ for all $v \in V_\perp$. The Chapman--Enskog dynamic viscosity $\mu > 0$ and thermal conductivity $\kappa > 0$ are given by
\begin{equation}
\label{eq:ce_coeffs}
\mu := \frac{p_0}{c_0}\big\langle \xi_1\xi_2,\; \mathcal{L}^+(\xi_1\xi_2)\big\rangle_{\mathbb{R}^3},
\qquad
\kappa := \frac{p_0 c_0}{T_0}\big\langle \xi_1 E_5,\; \mathcal{L}^+(\xi_1 E_5)\big\rangle_{\mathbb{R}^3}.
\end{equation}
For any $g \in V_\perp^*$ and any $a\in\mathcal{N}$, setting $f := \mathcal{L}^+ g \in V_\perp$ gives $\langle f, g\rangle_{\mathbb{R}^3} = \langle f, g-a\rangle_{\mathbb{R}^3}$, so $\lambda_{\mathcal{L}}\|\nu^{1/2}f\|_{L^2_M}^2 \le \langle f, \mathcal{L}f\rangle_{\mathbb{R}^3} = \langle f, g-a\rangle_{\mathbb{R}^3} \le \|\nu^{1/2}f\|_{L^2_M}\|\nu^{-1/2}(g-a)\|_{L^2_M}$ and dually by supremum over $v\in V_\perp$, yielding the weighted dual enclosure
\begin{equation}
\label{eq:Lplus_bound}
\begin{aligned}
\frac{1}{\Lambda_{\mathcal{L}}}\inf_{a\in\mathcal{N}}\int_{\mathbb{R}^3} \frac{|g - a|^2}{\nu(\boldsymbol{\xi})} M\,d\boldsymbol{\xi}
&\;\le\; \langle g, \mathcal{L}^+ g\rangle_{\mathbb{R}^3} \\
&\;\le\; \frac{1}{\lambda_{\mathcal{L}}}\inf_{a\in\mathcal{N}}\int_{\mathbb{R}^3} \frac{|g - a|^2}{\nu(\boldsymbol{\xi})} M\,d\boldsymbol{\xi}
\;\le\; \frac{1}{\lambda_{\mathcal{L}}}\int_{\mathbb{R}^3} \frac{|g|^2}{\nu(\boldsymbol{\xi})} M\,d\boldsymbol{\xi}.
\end{aligned}
\end{equation}
We distinguish the Sharipov equivalent mean free path $\ell_{\mathrm{S}} := \sqrt{2}\,\mu c_0 / p_0$, the Maxwell mean free path $\lambda_M := \sqrt{\pi/2}\,\mu c_0 / p_0 = \frac{\sqrt{\pi}}{2}\ell_{\mathrm{S}}$, and the accommodation-dependent Maxwell slip length $\ell_M(\alpha) := \frac{2-\alpha}{\alpha}\lambda_M = \frac{2-\alpha}{\alpha}\sqrt{\frac{\pi}{2}}\,\frac{\mu c_0}{p_0}$, with Prandtl number $\mathrm{Pr} := \frac{5}{2}\frac{c_0^2}{T_0}\frac{\mu}{\kappa}$. Continuum- and free-molecular-limit assertions below refer to the standard collision-frequency scaling family $\mathcal{L}_\delta = \delta\,\mathcal{L}_1$ (fixed normalized operator $\mathcal{L}_1$ satisfying \textbf{(H1)}, varying $\delta \in (0,\infty)$).

\item[\textbf{(H2)}] \textbf{Reciprocal gas--surface scattering kernel (and mixed specular-wall extension).} At almost every boundary point $\mathbf{x}\in\partial\Omega$ with gas-outward unit normal $\mathbf{n}(\mathbf{x})$, let $H_+(\mathbf{x}) := \{\boldsymbol{\xi}\in\mathbb{R}^3 : \boldsymbol{\xi}\cdot\mathbf{n}(\mathbf{x}) > 0\}$ denote velocities impinging on the wall, equipped with the flux measure $d\mu_{\mathbf{n}}(\boldsymbol{\xi}) := (\boldsymbol{\xi}\cdot\mathbf{n}) M(\boldsymbol{\xi})\,d\boldsymbol{\xi}$ and inner product $\langle f, g\rangle_{H_+(\mathbf{x})} := \int_{H_+(\mathbf{x})} f g\,d\mu_{\mathbf{n}}$, and let $\langle f, g\rangle_{\Gamma_+} := \int_{\partial\Omega} \langle f(\mathbf{x},\cdot), g(\mathbf{x},\cdot)\rangle_{H_+(\mathbf{x})}\,dS(\mathbf{x})$. Denote outgoing-from-gas and incoming-to-gas traces by $h_+(\mathbf{x},\boldsymbol{\xi}) := h(\mathbf{x},\boldsymbol{\xi})$ ($\boldsymbol{\xi}\in H_+$) and $(J h_-)(\mathbf{x},\boldsymbol{\xi}) := h(\mathbf{x},-\boldsymbol{\xi})$ ($\boldsymbol{\xi}\in H_+$), so that on $H_+$,
\begin{equation}
\label{eq:trace_parity}
h_+ = h^+ + h^-, \qquad J h_- = h^+ - h^-.
\end{equation}
For a wall with linearized dimensionless velocity $\mathbf{u}_w(\mathbf{x}) := \mathbf{U}_w(\mathbf{x})/c_0$ and relative temperature perturbation $\tau_w(\mathbf{x}) := (T_w(\mathbf{x}) - T_0)/T_0$, with centered wall-thermal function $e_T(\boldsymbol{\xi}) := \tfrac{1}{2}|\boldsymbol{\xi}|^2 - 2$ (satisfying $\langle 1, e_T\rangle_{H_+} = 0$ and $\langle e_T, e_T\rangle_{H_+} = \sqrt{2/\pi}$), the linearized detailed-balance gas--surface scattering condition takes the unified form
\begin{equation}
\label{eq:wall_bc_general}
(J h_-)(\mathbf{x},\boldsymbol{\xi}) = \tilde{\mathcal{K}}_{\mathbf{x}} h_+(\mathbf{x},\boldsymbol{\xi}) + (I - \tilde{\mathcal{K}}_{\mathbf{x}})(\tau_w e_T)(\mathbf{x},\boldsymbol{\xi}) - (I + \tilde{\mathcal{K}}_{\mathbf{x}})(\mathbf{u}_w\cdot\boldsymbol{\xi})(\mathbf{x},\boldsymbol{\xi}) \qquad \text{on } H_+(\mathbf{x}),
\end{equation}
where $\tilde{\mathcal{K}}_{\mathbf{x}}$ is a self-adjoint contraction on $L^2(H_+(\mathbf{x}), d\mu_{\mathbf{n}})$ satisfying: (i) mass conservation $\tilde{\mathcal{K}}_{\mathbf{x}} 1 = 1$, and (ii) uniform strict contractivity on $\Pi_0^\perp := \{1\}^\perp \subset L^2(H_+(\mathbf{x}), d\mu_{\mathbf{n}})$:
\begin{equation}
\label{eq:contractivity}
\operatorname*{ess\,sup}_{\mathbf{x}\in\Gamma_{\mathrm{acc}}}\big\|\tilde{\mathcal{K}}_{\mathbf{x}}|_{\Pi_0^\perp}\big\|_{\mathcal{B}(L^2(H_+))} \;\le\; 1 - \delta_{\mathcal{K}} \;<\; 1
\end{equation}
for some constant $\delta_{\mathcal{K}} \in (0, 1]$, on an accommodating boundary portion $\Gamma_{\mathrm{acc}} \subseteq \partial\Omega$ with $\mathcal{H}^2(\Gamma_{\mathrm{acc}}) > 0$ (or $\mathcal{H}^1(\Gamma_{\mathrm{acc}}) > 0$ on a 2D duct cross-section). By default $\Gamma_{\mathrm{acc}} = \partial\Omega$. We also permit the \emph{mixed accommodating--specular extension} $\partial\Omega = \Gamma_{\mathrm{acc}} \cup \Gamma_{\mathrm{spec}}$ where $\Gamma_{\mathrm{spec}}$ is a stationary ($\mathbf{u}_w = \mathbf{0}$) purely specular adiabatic wall ($\tilde{\mathcal{K}}_{\mathbf{x}} = T_{\mathbf{n}}$, $\alpha = 0$): on $\Gamma_{\mathrm{spec}}$, the boundary condition \eqref{eq:wall_bc_general} reduces to $h^- \in \Pi_o$ and $h^+ \in \Pi_0\oplus\Pi_{e,0}$ (i.e.\ $\Pi_o h^+ = 0$), so $\langle h^+, h^-\rangle_{H_+} = 0$ identically; accordingly, boundary Cayley penalties are integrated over $\Gamma_{\mathrm{acc}}$ only, while admissible trials obey the patchwise essential constraints $\phi^- \in \Pi_o$ and $\Pi_o\psi^+ = 0$ on $\Gamma_{\mathrm{spec}}$ (consistent with Remark~\ref{rem:specular}).

For the canonical \textbf{Maxwell diffuse--specular kernel} with accommodation $\alpha(\mathbf{x})\in[\alpha_{\min}, 1]$ ($\alpha_{\min}>0$) on $\Gamma_{\mathrm{acc}}$, $\tilde{\mathcal{K}}_{\mathbf{x}} = A_{\alpha} := (1-\alpha)T_{\mathbf{n}} + \alpha\Pi_0$, where $(T_{\mathbf{n}}f)(\boldsymbol{\xi}) := f\big((\boldsymbol{\xi}\cdot\mathbf{n})\mathbf{n} - \boldsymbol{\xi}_\parallel\big)$ is tangential velocity inversion and $\Pi_0 f := \frac{\langle 1, f\rangle_{H_+}}{\langle 1, 1\rangle_{H_+}} = \sqrt{2\pi}\langle 1, f\rangle_{H_+}$, so $\delta_{\mathcal{K}} = \alpha_{\min}$ and $L^2(H_+, d\mu_{\mathbf{n}})$ splits into three orthogonal eigenspaces:
\begin{equation}
\label{eq:maxwell_eigenspaces}
\begin{aligned}
\Pi_0 &\text{ (eig. } +1\text{)}, \qquad
\Pi_{e,0} := \ker(T_{\mathbf{n}}-I)\cap\Pi_0^\perp \text{ (eig. } +(1-\alpha)\text{)}, \\
\Pi_o &:= \ker(T_{\mathbf{n}}+I) \text{ (eig. } -(1-\alpha)\text{)}
\end{aligned}
\end{equation}
(for $\alpha = 1$, $\Pi_{e,0}$ and $\Pi_o$ share eigenvalue $0$, and the decomposition remains valid). Equation \eqref{eq:wall_bc_general} also covers all reciprocal Cercignani--Lampis kernels~\cite{CercignaniLampis1971,Chen2020} with normal energy accommodation $\alpha_n \in [\alpha_{\min}, 1]$ and tangential momentum accommodation $\alpha_t \in [\alpha_{\min}, 2-\alpha_{\min}]$: in the normal-Laguerre and tangential-Hermite eigenbasis of $L^2(H_+, d\mu_{\mathbf{n}})$, $\tilde{\mathcal{K}}_{\mathrm{CL}}$ has eigenvalues $(1-\alpha_n)^k(\alpha_t - 1)^{j_1+j_2}$ ($k, j_1, j_2 \ge 0$), giving $\delta_{\mathcal{K}} \ge \alpha_{\min} > 0$ on $\Pi_0^\perp$ (whereas the three-eigenspace collapse \eqref{eq:maxwell_eigenspaces} is specific to Maxwell scattering). The wholly specular limit $\Gamma_{\mathrm{acc}} = \emptyset$ ($\alpha \equiv 0$) is treated separately in Remark~\ref{rem:specular}.

\item[\textbf{(H3)}] \textbf{Kinetic graph spaces, source integrability, and Green's identity.} On a bounded Lipschitz enclosure $\Omega$ (resp.\ a periodic porous unit cell $\Omega_{\mathrm{per}}\subset\mathbb{T}^3$ with periodic conditions on $\partial\mathbb{T}^3$, or a 2D duct cross-section $\Sigma\subset\mathbb{R}^2$ with $\mathcal{T}_\perp = \boldsymbol{\xi}_\perp\cdot\nabla_\perp$), define the kinetic graph space $X(\Omega)$ (resp.\ $X(\Omega_{\mathrm{per}})$, $X(\Sigma)$) as the space of functions $h = h^+ + h^- \in L^2(\Omega\times\mathbb{R}^3; \nu M)$ whose distributional streaming derivative obeys $\mathcal{T}h \in L^2(\Omega\times\mathbb{R}^3; \nu^{-1}M)$ and which possess global boundary traces $h_\pm \in L^2(\partial\Omega\times H_+; d\mu_{\mathbf{n}})$ (bulk graph norms alone do not control unweighted grazing traces, so finite $L^2(\Gamma_+, d\mu_{\mathbf{n}})$ trace is imposed explicitly~\cite{ArlottiLods2019}). Under these trace norms, characteristic integration yields the kinetic Green's identity~\cite{ArlottiLods2019}
\begin{equation}
\label{eq:greens}
\langle f, \mathcal{T}g\rangle_{\Omega} + \langle \mathcal{T}f, g\rangle_{\Omega}
= \int_{\partial\Omega}\int_{\mathbb{R}^3} (\boldsymbol{\xi}\cdot\mathbf{n}) M(\boldsymbol{\xi}) f g\,d\boldsymbol{\xi}\,dS
\qquad \forall f, g \in X(\Omega),
\end{equation}
and analogously on $X(\Omega_{\mathrm{per}})$ and $X(\Sigma)$ (with $\langle\cdot,\cdot\rangle_\Sigma$ and $\mathcal{T}_\perp$).

On exterior domains $\Omega = \mathbb{R}^3\setminus K$, because physical Stokeslet velocities and monopole temperature fields decay as $O(r^{-1})\notin L^2(\Omega)$ (requiring global $h\in L^2(\Omega;\nu M)$ would force zero net drag in BGK), define $X(\Omega)$ as the space of functions $h = h^+ + h^- \in L^2_{\mathrm{loc}}(\Omega; L^2(\nu M))$ with microscopic part $\Pi_\perp h \in L^2(\Omega\times\mathbb{R}^3; \nu M)$, macroscopic part $\Pi_0^{\mathcal{N}} h \in L^6(\Omega; \mathcal{N})$, distributional $\mathcal{T}h \in L^2(\Omega\times\mathbb{R}^3; \nu^{-1}M)$, and boundary traces $h_\pm \in L^2(\partial K\times H_+; d\mu_{\mathbf{n}})$. On exterior domains we require every bulk source $S = S^+ + S^-$ to satisfy both $\Pi_\perp S \in L^2(\Omega\times\mathbb{R}^3; \nu^{-1}M)$ and $\Pi_0^{\mathcal{N}} S \in L^{6/5}(\Omega; \mathcal{N})$ (automatic when $S \equiv 0$, as in Theorems~\ref{thm:drag} and~\ref{thm:onsager_crookes}(b)), so that by H\"older's inequality ($L^{6/5}$--$L^6$ on $\mathcal{N}$ and $L^2(\nu^{-1}M)$--$L^2(\nu M)$ on $\mathcal{N}^\perp$) the work pairing $\langle S, f\rangle_\Omega = \langle \Pi_0^{\mathcal{N}} S, \Pi_0^{\mathcal{N}} f\rangle_\Omega + \langle \Pi_\perp S, \Pi_\perp f\rangle_\Omega$ is absolutely integrable for all $f \in X(\Omega)$. Likewise, for any exterior pair $(f, g) \in X(\Omega)\times X(\Omega)$ whose macroscopic streaming components obey $\Pi_0^{\mathcal{N}}(\mathcal{T}f), \Pi_0^{\mathcal{N}}(\mathcal{T}g) \in L^{6/5}(\Omega; \mathcal{N})$ (automatic for solutions under the above source condition and for all admissible trials in $\mathcal{A}_{\mathrm{odd}}$ and $\mathcal{A}_{\mathrm{even}}(S^-)$), the products $f(\mathcal{T}g)$ and $(\mathcal{T}f)g$ lie in $L^1((\Omega\cap B_R)\times\mathbb{R}^3;\allowbreak M\,d\boldsymbol{\xi}\,d\mathbf{x})$ on every bounded truncation $\Omega\cap B_R$, and by pointwise velocity orthogonality $\mathcal{N}\perp\mathcal{N}^\perp$ and H\"older's inequality ($L^6$--$L^{6/5}$ on $\mathcal{N}$ and $L^2(\nu M)$--$L^2(\nu^{-1}M)$ on $\mathcal{N}^\perp$) the iterated spatial integrands $\mathbf{x}\mapsto\langle f(\mathbf{x},\cdot), \mathcal{T}g(\mathbf{x},\cdot)\rangle_{\mathbb{R}^3}$ and $\mathbf{x}\mapsto\langle \mathcal{T}f(\mathbf{x},\cdot), g(\mathbf{x},\cdot)\rangle_{\mathbb{R}^3}$ lie in $L^1(\Omega; d\mathbf{x})$ (even though the unprojected joint product $f(\mathcal{T}g)$ need not lie in $L^1(\Omega\times\mathbb{R}^3;\allowbreak M\,d\boldsymbol{\xi}\,d\mathbf{x})$). Fix a radial cutoff $\chi \in C_c^\infty(\mathbb{R}^3)$ with $\chi \equiv 1$ on $B_1$, $\chi \equiv 0$ outside $B_2$, $0\le\chi\le 1$, and set $\chi_R(\mathbf{x}) := \chi(\mathbf{x}/R)$ on the annulus $A_R := \{R < |\mathbf{x}| < 2R\}$. Applying bounded-domain Green's identity on $\Omega\cap B_{2R}$ to $\chi_R f^+$ and $g^-$ via characteristic integration (or velocity-ball truncation $\mathbf{1}_{\{|\boldsymbol{\xi}|\le K\}}$ followed by $K\to\infty$ at fixed $R$, where the truncated identity equates the truncated annular integral on $A_R$ to boundary-minus-bulk pairings whose integrands already lie in $L^1(\partial K\times H_+; d\mu_{\mathbf{n}})$ and $L^1((\Omega\cap B_{2R})\times\mathbb{R}^3; M\,d\boldsymbol{\xi}\,d\mathbf{x})$ for every $\gamma\in[0,1]$, so the $K\to\infty$ limit exists unconditionally even at $\gamma=0$) and passing to the limit $R\to\infty$ by dominated convergence in $L^1(\Omega; d\mathbf{x})$ yields the parity-split Green's identity \eqref{eq:greens_parity} for $(f^+, g^-)$ whenever the parity-resolved annular far-field flux vanishes:
\begin{equation}
\label{eq:far_field_flux}
\lim_{R\to\infty} \int_{A_R} \big\langle f^+(\mathbf{x},\cdot),\; (\boldsymbol{\xi}\cdot\nabla\chi_R(\mathbf{x}))\, g^-(\mathbf{x},\cdot)\big\rangle_{\mathbb{R}^3}\,d\mathbf{x} = 0
\end{equation}
(and analogously for $(f^-, g^+)$, which together imply \eqref{eq:greens} for both $(f, g)$ and $(J f, g)$; when $\gamma=0$, the annular integral in \eqref{eq:far_field_flux} is understood in the unconditional $K\to\infty$ velocity-ball limit above, which coincides with the Lebesgue integral whenever either factor obeys the $L^2((1+|\boldsymbol{\xi}|^2)M)$ criterion below). Crucially, \eqref{eq:far_field_flux} holds \emph{automatically} for both $(f^+, g^-)$ and $(f^-, g^+)$ whenever one factor---say $g \in X(\Omega)$---obeys $g \in L^2(\Omega\times\mathbb{R}^3; (1+|\boldsymbol{\xi}|^2)M)$: since $|\nabla\chi_R| \le C/R$, Cauchy--Schwarz and H\"older on $A_R$ ($|A_R| = \frac{28\pi}{3}R^3$) give
\begin{equation*}
\begin{aligned}
\left|\int_{A_R}\big\langle f^\pm, (\boldsymbol{\xi}\cdot\nabla\chi_R)g^\mp\big\rangle_{\mathbb{R}^3}\,d\mathbf{x}\right|
&\;\le\; \frac{C}{R}\Big(|A_R|^{1/3}\|\Pi_0^{\mathcal{N}} f\|_{L^6(A_R)} + \nu_0^{-1/2}\|\Pi_\perp f\|_{L^2(A_R;\,\nu M)}\Big) \\
&\qquad \times \|\,|\boldsymbol{\xi}|g\|_{L^2(A_R;\,M)} \;\to\; 0
\end{aligned}
\end{equation*}
as $R\to\infty$. Notice that by velocity parity, $(\boldsymbol{\xi}\cdot\mathbf{n}) f^+ g^-$ is even in $\boldsymbol{\xi}$ while $(\boldsymbol{\xi}\cdot\mathbf{n}) f^+ g^+$ and $(\boldsymbol{\xi}\cdot\mathbf{n}) f^- g^-$ are odd, hence \eqref{eq:greens} splits into
\begin{equation}
\label{eq:greens_parity}
\langle f^+, \mathcal{T} g^-\rangle_\Omega + \langle \mathcal{T} f^+, g^-\rangle_\Omega = 2\langle f^+, g^-\rangle_{\Gamma_+},
\qquad
\langle f^\pm, \mathcal{T} g^\pm\rangle_\Omega = 0.
\end{equation}
\end{enumerate}

\paragraph{Further notation.}
The following symbols are used in the theorems. They keep this meaning unless a proof says otherwise.
\begin{itemize}[leftmargin=1.6em]
\item $\mathrm{Kn}$ stands for the ratio of the mean free path to any fixed length of the geometry. ``For every $\mathrm{Kn}\in(0,\infty)$'' means that nothing is assumed about the size of this ratio.
\item $X^\pm(\Omega)$ is the subspace of functions in $X(\Omega)$ that are even (superscript $+$) or odd (superscript $-$) in the velocity.
\item For a function $g$ on $H_+(\mathbf{x})$, $g_0:=\Pi_0g$ is its part in the constants and $g_\perp:=g-\Pi_0g$ its part in $\Pi_0^\perp$. The letter $\mathcal{K}$ denotes the whole family of scattering operators $\tilde{\mathcal{K}}_{\mathbf{x}}$, and $\mathcal{M}_{\partial\Sigma}$, $\mathcal{M}_{\partial K}$ are the operators \eqref{eq:cayley} on the boundary in question.
\item $\Pi_{\mathrm{stress}}$ and $\Pi_q$ are the orthogonal projections in $L^2(\mathbb{R}^3;M\,d\boldsymbol{\xi})$ onto the span of the functions $\xi_i\xi_j-\tfrac13|\boldsymbol{\xi}|^2\delta_{ij}$ and of the functions $\xi_iE_5(\boldsymbol{\xi})$.
\item For functions of the transverse speed $u=|\boldsymbol{\xi}_\perp|$, $\mathbb{E}[f(u)]:=\int_0^\infty f(u)\,u\,e^{-u^2/2}\,du$.
\item A quadratic functional with two arguments, such as $\mathcal{E}_-[\phi_a^-,\phi_b^-]$, is the symmetric bilinear form that belongs to it by polarization.
\item $\xi_n:=\boldsymbol{\xi}\cdot\mathbf{n}$ is the normal velocity at the wall. $q_n$ and $\mathbf{q}_\parallel$ are the normal and the tangential part of a heat flux $\mathbf{q}$, and $\mathcal{H}^k$ is the $k$-dimensional Hausdorff measure.
\item The index ``Stokes'', or ``Darcy'' for a porous medium, without ``Robin'' refers to the same Stokes problem with no slip at the wall, and $\zeta_P$ is the viscous slip length.
\item $\mathcal{B}_{ij}:=\frac{p_0}{\mu c_0}\mathcal{L}^+\big(\xi_i\xi_j-\tfrac13|\boldsymbol{\xi}|^2\delta_{ij}\big)$ are the normalized Burnett functions, and $P_{\mathrm{sph}}:=(\xi_1^2+\xi_2^2-2\xi_3^2)E_5(\boldsymbol{\xi})$. In Theorem~\ref{thm:heat}, $Q_{\mathrm{up}}$ is the upper bound $Q_{\mathrm{Fourier\text{-}Robin}}$, $Q_{\mathrm{lo}}^{(2)}$ is the lower bound from two trial modes, and HS means hard spheres.
\item In Theorem~\ref{thm:onsager_crookes}, $S_P^-:=\xi_z$ and $S_T^-:=\xi_zE_5(\boldsymbol{\xi})$ are the sources for unit gradients, and $G_T$ and $Q_T$ are the reduced coefficients of thermal transpiration and of heat flow in~\cite{Sharipov1998}.
\item $A\preceq B$ for symmetric matrices or operators means that $B-A$ is positive semidefinite (Loewner order), and $|A|_F$ is the Frobenius norm. $D\mathbf{s}$ is the Jacobian matrix of $\mathbf{s}$, $I_2$ the $2\times2$ unit matrix, and $\mathbf{t}$ the unit tangent of $\partial\Sigma$.
\item $B_R$ is the ball of radius $R$, or the disk of radius $R$ when a duct is considered. $\mathbf{x}_0$ is any fixed point, and $a_{\mathrm{char}}$ is a fixed length of the cross-section, equal to $R$ for the circular pipe. $\rho_0:=mn_0$ is the mass density of the gas at rest.
\end{itemize}

\section{Theorem 1: Master Complementary Extremum Principle}
\label{sec:thm1}

\begin{theorem}[Master Full-Boltzmann Conditional Primal--Dual Extremum Principle]
\label{thm:master}
Assume \textbf{(H1)}--\textbf{(H3)} on a connected domain $\Omega$ (or reduced duct cross-section $\Sigma$, or periodic cell $\Omega_{\mathrm{per}}$) with accommodating boundary portion $\Gamma_{\mathrm{acc}} \subseteq \partial\Omega$ ($\mathcal{H}^2(\Gamma_{\mathrm{acc}}) > 0$, resp.\ $\mathcal{H}^1(\Gamma_{\mathrm{acc}}) > 0$) and optional stationary specular boundary $\Gamma_{\mathrm{spec}} = \partial\Omega\setminus\Gamma_{\mathrm{acc}}$. Define the boundary \textbf{Cayley operator} on $\Pi_0^\perp \subset L^2(H_+(\mathbf{x}), d\mu_{\mathbf{n}})$ ($\mathbf{x}\in\Gamma_{\mathrm{acc}}$) and its inverse on all of $L^2(H_+(\mathbf{x}), d\mu_{\mathbf{n}})$ by
\begin{equation}
\label{eq:cayley}
\mathcal{M}_{\partial\Omega} := (I + \tilde{\mathcal{K}}_{\mathbf{x}})(I - \tilde{\mathcal{K}}_{\mathbf{x}})^{-1}\big|_{\Pi_0^\perp},
\qquad
\mathcal{M}_{\partial\Omega}^{-1} := (I - \tilde{\mathcal{K}}_{\mathbf{x}})(I + \tilde{\mathcal{K}}_{\mathbf{x}})^{-1}
\quad (\text{with }\mathcal{M}_{\partial\Omega}^{-1} 1 = 0).
\end{equation}
Here and throughout, $\langle \cdot, \mathcal{M}_{\partial\Omega}\cdot\rangle_{\Gamma_{\mathrm{acc}}}$ and $\langle \cdot, \mathcal{M}_{\partial\Omega}^{-1}\cdot\rangle_{\Gamma_{\mathrm{acc}}}$ denote boundary pairings integrated over $\Gamma_{\mathrm{acc}}$ (equal to $\Gamma_+$ when $\Gamma_{\mathrm{spec}} = \emptyset$). Then:
\begin{enumerate}
\item[(a)] \textbf{Positivity and Maxwell 3-Eigenspace Collapse.} On $\Gamma_{\mathrm{acc}}$, $\mathcal{M}_{\partial\Omega}$ is bounded, self-adjoint, and strictly positive on $\Pi_0^\perp$ with spectrum in $\big[\frac{\delta_{\mathcal{K}}}{2-\delta_{\mathcal{K}}},\, \frac{2-\delta_{\mathcal{K}}}{\delta_{\mathcal{K}}}\big]$, and $\mathcal{M}_{\partial\Omega}^{-1}$ is bounded, self-adjoint, and nonnegative on all of $L^2(H_+, d\mu_{\mathbf{n}})$ with $\ker(\mathcal{M}_{\partial\Omega}^{-1}) = \mathrm{span}\{1\}$. Setting $\tilde{h}^+ := h^+ - \tau_w e_T$ and $\tilde{h}^- := h^- - \mathbf{u}_w\cdot\boldsymbol{\xi}$, the boundary condition \eqref{eq:wall_bc_general} on $\Gamma_{\mathrm{acc}}$ is equivalent to the decoupled pair
\begin{equation}
\label{eq:bc_cayley}
\Pi_0 \tilde{h}^- = 0,
\qquad
\tilde{h}^+_{\perp} = \mathcal{M}_{\partial\Omega}\,\tilde{h}^-_{\perp}
\quad\Longleftrightarrow\quad
\tilde{h}^- = \mathcal{M}_{\partial\Omega}^{-1}\,\tilde{h}^+ \quad\text{on } H_+(\mathbf{x}),
\end{equation}
while on $\Gamma_{\mathrm{spec}}$ it is equivalent to $h^- \in \Pi_o$ and $\Pi_o h^+ = 0$. For Maxwell accommodation $\alpha(\mathbf{x})\in[\alpha_{\min},1]$ on $\Gamma_{\mathrm{acc}}$, $\mathcal{M}_{\partial\Omega} = \frac{2-\alpha}{\alpha}\Pi_{e,0} + \frac{\alpha}{2-\alpha}\Pi_o$ and $\mathcal{M}_{\partial\Omega}^{-1} = \frac{\alpha}{2-\alpha}\Pi_{e,0} + \frac{2-\alpha}{\alpha}\Pi_o$.

\item[(b)] \textbf{Exact Entropy-Production Identity.} Let $h = h^+ + h^- \in X(\Omega)$ be any solution of \eqref{eq:lbe} and \eqref{eq:wall_bc_general} with bulk source $S = S^+ + S^-$ satisfying $S \in L^2(\Omega\times\mathbb{R}^3; \nu^{-1}M)$ (and additionally $\Pi_0^{\mathcal{N}} S \in L^{6/5}(\Omega; \mathcal{N})$ with $(h^+, h^-)$ obeying \eqref{eq:far_field_flux} on exterior domains; on bounded or periodic domains mass compatibility $\int_\Omega \langle 1, S\rangle_{\mathbb{R}^3}\,d\mathbf{x} = \int_{\Gamma_{\mathrm{acc}}}\mathbf{u}_w\cdot\mathbf{n}\,dS$ is necessary). Then the total bulk-plus-boundary entropy production equals the total thermodynamic work:
\begin{equation}
\label{eq:entropy_id}
\begin{aligned}
\mathcal{D}[h] &:= \langle h^+, \mathcal{L}h^+\rangle_\Omega + \langle h^-, \mathcal{L}h^-\rangle_\Omega + 2\langle \tilde{h}^-, \mathcal{M}_{\partial\Omega}\tilde{h}^-\rangle_{\Gamma_{\mathrm{acc}}} \\
&\;= \langle h^+, S^+\rangle_\Omega + \langle h^-, S^-\rangle_\Omega - 2\langle \mathbf{u}_w\cdot\boldsymbol{\xi}, h^+\rangle_{\Gamma_{\mathrm{acc}}} \\
&\qquad - 2\langle \tau_w e_T, h^-\rangle_{\Gamma_{\mathrm{acc}}} + 2\langle \tau_w e_T, \mathbf{u}_w\cdot\boldsymbol{\xi}\rangle_{\Gamma_{\mathrm{acc}}},
\end{aligned}
\end{equation}
where the last term equals $\frac{1}{2}\int_{\Gamma_{\mathrm{acc}}}\tau_w(\mathbf{u}_w\cdot\mathbf{n})\,dS$ (the centering correction associated with $e_T = E_5 + \tfrac{1}{2}$, which vanishes whenever $\tau_w \equiv 0$ or $\mathbf{u}_w \equiv \mathbf{0}$).

\item[(c)] \textbf{Complementary Extremum Principles for Pure-Parity Driving.}
For any solution $h = h^+ + h^- \in X(\Omega)$ (resp.\ $X(\Sigma)$, $X(\Omega_{\mathrm{per}})$) of \eqref{eq:lbe}--\eqref{eq:wall_bc_general} under the driving conditions specified below (with $(h^+, h^-)$ obeying \eqref{eq:far_field_flux} on exterior domains), define the admissible spaces (requiring \eqref{eq:far_field_flux} for $(h^+, \phi^-)$, resp.\ $(h^-, \psi^+)$, when $\Omega$ is exterior---automatic whenever $\phi^-$ or $\psi^+$ lies in $L^2(\Omega\times\mathbb{R}^3; (1+|\boldsymbol{\xi}|^2)M)$)
\begin{align}
\mathcal{A}_{\mathrm{odd}}(\mathbf{u}_w) &:= \Big\{\phi^- \in X^-(\Omega) : \Pi_0^{\mathcal{N}}(\mathcal{T}\phi^-) = 0 \text{ in }\Omega, \nonumber\\
&\qquad\qquad \Pi_0(\phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi}) = 0 \text{ on }\Gamma_{\mathrm{acc}},\; \phi^-\in\Pi_o \text{ on }\Gamma_{\mathrm{spec}}\Big\}, \label{eq:A_odd}\\
\mathcal{A}_{\mathrm{even}}(S^-) &:= \Big\{\psi^+ \in X^+(\Omega) : \Pi_0^{\mathcal{N}}(\mathcal{T}\psi^+ - S^-) = 0 \text{ in }\Omega,\; \Pi_o\psi^+ = 0 \text{ on }\Gamma_{\mathrm{spec}}\Big\}, \label{eq:A_even}
\end{align}
(with no boundary constraints on $\Gamma_{\mathrm{acc}}$ in $\mathcal{A}_{\mathrm{even}}$), set $\mathcal{A}_{\mathrm{odd}}^0 := \mathcal{A}_{\mathrm{odd}}(\mathbf{0})$, and define the convex dissipation functionals
\begin{align*}
\mathcal{E}_-[\phi^-; \mathbf{u}_w] &:= \langle \phi^-, \mathcal{L}\phi^-\rangle_\Omega + \langle \mathcal{T}\phi^-, \mathcal{L}^+(\mathcal{T}\phi^-)\rangle_\Omega \\
&\quad + 2\langle \phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi},\; \mathcal{M}_{\partial\Omega}(\phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi})\rangle_{\Gamma_{\mathrm{acc}}}, \\
\mathcal{E}_+[\psi^+; S^-, \tau_w] &:= \langle \psi^+, \mathcal{L}\psi^+\rangle_\Omega + \langle S^- - \mathcal{T}\psi^+,\; \mathcal{L}^+(S^- - \mathcal{T}\psi^+)\rangle_\Omega \\
&\quad + 2\langle \psi^+ - \tau_w e_T,\; \mathcal{M}_{\partial\Omega}^{-1}(\psi^+ - \tau_w e_T)\rangle_{\Gamma_{\mathrm{acc}}}.
\end{align*}
\begin{itemize}
\item \textbf{(1) Pure bulk odd driving ($S^+ \equiv 0$, $\mathbf{u}_w \equiv \mathbf{0}$, $\tau_w \equiv 0$ --- Poiseuille, thermal transpiration, porous Darcy).}
For $\mathcal{Q}_{\mathrm{bulk}} := \langle h^-, S^-\rangle_\Omega = \mathcal{D}[h] \ge 0$:
\begin{equation}
\sup_{\phi^- \in \mathcal{A}_{\mathrm{odd}}^0} \Big\{ 2\langle S^-, \phi^-\rangle_\Omega - \mathcal{E}_-[\phi^-; \mathbf{0}] \Big\}
\;=\; \mathcal{Q}_{\mathrm{bulk}}
\;=\; \inf_{\psi^+ \in \mathcal{A}_{\mathrm{even}}(S^-)} \mathcal{E}_+[\psi^+; S^-, 0].
\label{eq:bulk_sandwich}
\end{equation}

\item \textbf{(2) Pure wall odd driving ($S \equiv 0$, $\tau_w \equiv 0$, $\mathbf{u}_w \not\equiv \mathbf{0}$ on $\Gamma_{\mathrm{acc}}$ --- 3D aerosol drag/torque, Couette shear).}
For $\mathcal{Q}_{\mathrm{drag}} := -2\langle \mathbf{u}_w\cdot\boldsymbol{\xi}, h^+\rangle_{\Gamma_{\mathrm{acc}}} = \mathcal{D}[h] \ge 0$:
\begin{equation}
\sup_{\psi^+ \in \mathcal{A}_{\mathrm{even}}(0)} \Big\{ -4\langle \mathbf{u}_w\cdot\boldsymbol{\xi}, \psi^+\rangle_{\Gamma_{\mathrm{acc}}} - \mathcal{E}_+[\psi^+; 0, 0] \Big\}
\;=\; \mathcal{Q}_{\mathrm{drag}}
\;=\; \inf_{\phi^- \in \mathcal{A}_{\mathrm{odd}}(\mathbf{u}_w)} \mathcal{E}_-[\phi^-; \mathbf{u}_w].
\label{eq:wall_odd_sandwich}
\end{equation}

\item \textbf{(3) Pure wall even driving ($S \equiv 0$, $\mathbf{u}_w \equiv \mathbf{0}$, $\tau_w \not\equiv 0$ on $\Gamma_{\mathrm{acc}}$ --- 3D rarefied conductive heat transfer).}
For $\mathcal{Q}_{\mathrm{heat}} := -2\langle \tau_w e_T, h^-\rangle_{\Gamma_{\mathrm{acc}}} = \mathcal{D}[h] \ge 0$:
\begin{equation}
\sup_{\phi^- \in \mathcal{A}_{\mathrm{odd}}^0} \Big\{ -4\langle \tau_w e_T, \phi^-\rangle_{\Gamma_{\mathrm{acc}}} - \mathcal{E}_-[\phi^-; \mathbf{0}] \Big\}
\;=\; \mathcal{Q}_{\mathrm{heat}}
\;=\; \inf_{\psi^+ \in \mathcal{A}_{\mathrm{even}}(0)} \mathcal{E}_+[\psi^+; 0, \tau_w].
\label{eq:wall_even_sandwich}
\end{equation}
\end{itemize}
On each connected component with positive-area accommodating boundary $\Gamma_{\mathrm{acc}}$ ($\delta_{\mathcal{K}} > 0$), $\mathcal{E}_-$ is strictly convex on $\mathcal{A}_{\mathrm{odd}}$ and $\mathcal{E}_+$ is strictly convex on $\mathcal{A}_{\mathrm{even}}$ modulo the single additive density gauge $\psi^+ \mapsto \psi^+ + C$ ($C\in\mathbb{R}$, eliminated on exterior domains by $L^6$ decay); equality holds in each extremum principle if and only if $\phi^- = h^-$ (resp.\ $\psi^+ = h^+ + C$ on bounded/periodic/duct components, or $\psi^+ = h^+$ on exterior domains).
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:master} is in Appendix~\ref{app:proof1}.

\begin{remark}[Wholly specular limit $\alpha \equiv 0$]
\label{rem:specular}
When $\Gamma_{\mathrm{acc}} = \emptyset$ ($\tilde{\mathcal{K}} = T_{\mathbf{n}}$ on all of $\partial\Omega$), $\mathcal{M}_{\partial\Omega}$ is $+\infty$ on $\Pi_{e,0}$ and $0$ on $\Pi_o$, while $\mathcal{M}_{\partial\Omega}^{-1}$ is $0$ on $\Pi_{e,0}$ and $+\infty$ on $\Pi_o$. Setting the boundary penalty to $0$ and imposing the essential constraints $\Pi_0\tilde{\phi}^- = 0$ and $\Pi_{e,0}\tilde{\phi}^- = 0$ (in the $\phi^-$-problem) and $\Pi_o\tilde{\psi}^+ = 0$ (in the $\psi^+$-problem) retains the conditional variational inequalities \eqref{eq:bulk_sandwich}--\eqref{eq:wall_even_sandwich} for any solution $h\in X(\Omega)$ (retaining \eqref{eq:far_field_flux} on exterior domains). However, coercivity, uniqueness, and steady solvability can fail without extra momentum/angular-momentum/energy compatibility: a wholly specular straight duct conserves axial momentum, has zero dissipation on plug modes $C\xi_z$, and admits no steady pressure-driven Poiseuille solution (its odd supremum diverges); axisymmetric specular enclosures admit rigid-body rotations; and a wholly specular bounded enclosure also possesses an additive energy gauge $C E_5$.
\end{remark}

\section{Theorem 2: 3D Duct Poiseuille Conductance, Kramers Slip Bracket, Knudsen Minimum, and Porous Klinkenberg Law}
\label{sec:thm2}

\begin{theorem}[3D Duct Poiseuille, Universal Kramers Slip Bracket, 1909 Knudsen Minimum, and Porous Klinkenberg Law]
\label{thm:duct}
Assume \textbf{(H1)}--\textbf{(H3)} with stationary isothermal walls ($\mathbf{u}_w \equiv \mathbf{0}$, $\tau_w \equiv 0$), zero even bulk forcing ($S^+ \equiv 0$), and Maxwell accommodation $\alpha(\mathbf{x}) \in [\alpha_{\min}, 1]$ ($\alpha_{\min}>0$) on the solid walls.
\begin{enumerate}
\item[(a)] \textbf{Universal Maxwell-Slip Stokes Lower Bound (Arbitrary 3D Ducts and Periodic Porous Media).}
Consider pressure-driven axial Poiseuille flow ($-\partial_z p = G > 0$, pure odd bulk source $S^- = +(G/p_0)\xi_z$) in a straight 3D duct with bounded connected Lipschitz cross-section $\Sigma \subset \mathbb{R}^2$, assuming a steady solution $h \in X(\Sigma)$. Let $Q_P := \int_\Sigma u_z(\mathbf{x}_\perp)\,d\mathbf{x}_\perp$ be the volumetric flow rate \eqref{eq:phys_fluxes} and let $Q_{\mathrm{Stokes\text{-}Robin}}(\Sigma, \mu, \alpha)$ be the flow rate of the continuum Stokes--Poiseuille problem $-\mu\Delta_\perp u_z = G$ in $\Sigma$ with Maxwell's 1879 Robin slip boundary condition
\begin{equation}
\label{eq:maxwell_robin}
\begin{aligned}
\mu\frac{\partial u_z}{\partial n} + \frac{p_0}{c_0}\sqrt{\frac{2}{\pi}}\,\frac{\alpha(\mathbf{x}_\perp)}{2-\alpha(\mathbf{x}_\perp)}\, u_z &= 0 \quad \text{on }\partial\Sigma \\
\Longleftrightarrow\qquad
u_z + \ell_M(\alpha)\frac{\partial u_z}{\partial n} &= 0,
\qquad \ell_M(\alpha) := \frac{2-\alpha}{\alpha}\sqrt{\frac{\pi}{2}}\,\frac{\mu c_0}{p_0}.
\end{aligned}
\end{equation}
Then for every collision operator $\mathcal{L}$ obeying \textbf{(H1)}, every $\mathrm{Kn} \in (0,\infty)$, every $\alpha \in [\alpha_{\min},1]$, and every bounded connected Lipschitz cross-section $\Sigma$:
\begin{equation}
\label{eq:duct_LB}
Q_P(\Sigma, \mathcal{L}, \alpha) \;\ge\; Q_{\mathrm{Stokes\text{-}Robin}}(\Sigma, \mu, \alpha)
\;\ge\; Q_{\mathrm{Stokes}}(\Sigma, \mu) + \frac{G c_0}{p_0}\sqrt{\frac{\pi}{2}}\,\frac{|\Sigma|^2}{\int_{\partial\Sigma} \frac{\alpha}{2-\alpha}\,ds}.
\end{equation}
The same inequality \eqref{eq:duct_LB} applies verbatim per unit span $W$ to an infinite-span parallel-plate channel modeled as the transverse-periodic cell $\Sigma = (0, H)\times(\mathbb{R}/W\mathbb{Z})$ with stationary Maxwell walls at $y\in\{0, H\}$. Analogously, for a 3D periodic porous unit cell $\Omega_{\mathrm{per}} \subset \mathbb{T}^3$ (of total cell volume $|\mathbb{T}^3|$, Lipschitz solid obstacle boundary $\partial\Omega_{\mathrm{solid}}$ with stationary isothermal Maxwell walls, and zero-mean periodic pressure gauge) driven by any mean pressure gradient $-\nabla p = \mathbf{G} \in \mathbb{R}^3$ ($S^- = p_0^{-1}\mathbf{G}\cdot\boldsymbol{\xi}$, $S^+ \equiv 0$, assuming a periodic solution $h\in X(\Omega_{\mathrm{per}})$), let $\mathbf{K}_{\mathrm{Stokes\text{-}Robin}}(\mu, \alpha)$ be the permeability tensor of the periodic continuum Stokes problem $-\nabla p + \mu\Delta\mathbf{u} + \mathbf{G} = \mathbf{0}$, $\nabla\cdot\mathbf{u} = 0$ in $\Omega_{\mathrm{per}}$ subject to no-penetration $\mathbf{u}\cdot\mathbf{n} = 0$ and Navier--Maxwell tangential slip $\mathbf{u}_\parallel + 2\ell_M(\alpha)(\mathbf{e}(\mathbf{u})\mathbf{n})_\parallel = \mathbf{0}$ on $\partial\Omega_{\mathrm{solid}}$ (matching the viscous traction $2\mu\mathbf{e}(\mathbf{u})\mathbf{n}$, where $e_{ij}(\mathbf{u}) = \frac{1}{2}(\partial_i u_j + \partial_j u_i)$). Then the cell-averaged apparent rarefied permeability tensor $\mathbf{K}_{\mathrm{app}}(\mathcal{L}, \alpha)$ (defined by $\mathbf{G}\cdot\mathbf{K}_{\mathrm{app}}\mathbf{G} := \frac{\mu}{|\mathbb{T}^3|}\int_{\Omega_{\mathrm{per}}}\mathbf{u}\cdot\mathbf{G}\,d\mathbf{x}$) satisfies the Loewner-order lower bound
\begin{equation}
\label{eq:klinkenberg}
\mathbf{K}_{\mathrm{app}}(\mathcal{L}, \alpha) \;\succeq\; \mathbf{K}_{\mathrm{Stokes\text{-}Robin}}(\mu, \alpha) \;\succeq\; \mathbf{K}_{\mathrm{Darcy}}(\mu) \;\succeq\; \mathbf{0}
\end{equation}
(where, writing $\mathbb{T}^3 = \mathbb{R}^3/\Lambda$ for the period lattice $\Lambda$---with $\Lambda = \mathbb{Z}^3$ for the unit cell---and defining a \emph{winding vector} $\mathbf{k}\in\Lambda$ of a connected component $\mathcal{C}\subseteq\Omega_{\mathrm{per}}$ as the displacement $\tilde{\mathbf{x}}(1)-\tilde{\mathbf{x}}(0)$ of a lifted closed loop in the periodic covering space $\widetilde{\Omega}_{\mathrm{per}}\subset\mathbb{R}^3$, any driving vector $\mathbf{G}\in\mathbb{R}^3$ orthogonal to every winding vector of every connected pore component---$\mathbf{G}\cdot\mathbf{k} = 0$ for all such $\mathbf{k}$---yields zero directional permeability $\mathbf{G}^T\mathbf{K}_{\mathrm{app}}\mathbf{G} = \mathbf{G}^T\mathbf{K}_{\mathrm{Stokes\text{-}Robin}}\mathbf{G} = \mathbf{G}^T\mathbf{K}_{\mathrm{Darcy}}\mathbf{G} = 0$). Moreover, under any collision-frequency scaling family $\mathcal{L}_\delta = \delta\mathcal{L}_1$ obeying \textbf{(H1)} and any reciprocal scattering kernel \textbf{(H2)} (assuming periodic solutions $h_\delta \in X(\Omega_{\mathrm{per}})$ exist), rescaling $\phi^- = \delta\tilde{\phi}^-$ in \eqref{eq:bulk_sandwich} proves global Klinkenberg monotonicity $\mathbf{K}_{\mathrm{app}}(\delta_1) \succeq \mathbf{K}_{\mathrm{app}}(\delta_2)$ for all $0 < \delta_1 \le \delta_2$.

\item[(b)] \textbf{Universal Two-Sided Kramers Viscous Slip Bracket.}
For a circular pipe of radius $R$ with uniform $\alpha \in (0, 1]$, Sharipov rarefaction parameter $\delta := R/\ell_{\mathrm{S}}$, and dimensionless conductance $G_P(\delta, \alpha) := \frac{\sqrt{2}\,p_0}{\pi R^3 G c_0} Q_P$, assume a collision-frequency scaling family $\mathcal{L}_\delta = \delta\mathcal{L}_1$ obeying \textbf{(H1)}, its normalized Chapman--Enskog Burnett shear function $\mathcal{B}_{nz}(\boldsymbol{\xi}) := \frac{p_0/c_0}{\mu}\mathcal{L}^+(\xi_n\xi_z)$ (satisfying $\langle \xi_n\xi_z, \mathcal{B}_{nz}\rangle_{\mathbb{R}^3} = 1$, with $\mathcal{B}_{nz} \equiv \xi_n\xi_z$ identically for BGK, ES-BGK, Shakhov, and cutoff Maxwell molecules) has finite weighted moments $\mathcal{B}_{nz} \in L^2\big((|\xi_n| + |\boldsymbol{\xi}|^2/\nu)M\big)$, and assuming the circular-pipe conductance admits the continuum slip asymptotic expansion $G_P(\delta, \alpha) = \frac{\delta}{4} + \sigma_P(\mathcal{L}, \alpha) + o(1)$ as $\delta\to\infty$ (cf.~\cite{Sone2007,Sharipov1998}). Then the dimensionless Kramers viscous slip coefficient $\sigma_P(\mathcal{L}, \alpha) := \zeta_P / \ell_{\mathrm{S}}$ obeys
\begin{equation}
\label{eq:kramers_bracket}
\frac{\sqrt{\pi}}{2}\,\frac{2-\alpha}{\alpha}
\;\le\; \sigma_P(\mathcal{L}, \alpha)
\;\le\; \sqrt{2}\,\langle \mathcal{B}_{nz}, \mathcal{B}_{nz}\rangle_{H_+}\,\frac{2-\alpha}{\alpha}.
\end{equation}
In particular, for BGK, ES-BGK, Shakhov, and cutoff Maxwell molecules ($\langle \xi_n\xi_z, \xi_n\xi_z\rangle_{H_+} = \sqrt{2/\pi}$),
\begin{equation}
\label{eq:kramers_closed}
\frac{\sqrt{\pi}}{2}\,\frac{2-\alpha}{\alpha} \;\approx\; 0.8862\,\frac{2-\alpha}{\alpha}
\;\le\; \sigma_P(\mathcal{L}, \alpha)
\;\le\; \frac{2}{\sqrt{\pi}}\,\frac{2-\alpha}{\alpha} \;\approx\; 1.1284\,\frac{2-\alpha}{\alpha}.
\end{equation}

\item[(c)] \textbf{Pointwise-Optimal Radial-Weight Dual Upper Bound for Arbitrary 3D Ducts and Certified Closed-Form Proof of the 1909 BGK Knudsen Minimum.}
Assuming a steady Poiseuille solution $h \in X(\Sigma)$ on a bounded connected Lipschitz cross-section $\Sigma \subset \mathbb{R}^2$, let $\mathbf{s} \in H^1(\Sigma; \mathbb{R}^2)$ be any vector field obeying $\nabla_\perp\cdot\mathbf{s} = -1$ in $\Sigma$, with deviatoric strain $\mathbf{E}_{\mathbf{s}} := \tfrac{1}{2}(D\mathbf{s} + D\mathbf{s}^T) + \tfrac{1}{2} I_2$ and $\beta_{\mathbf{s}} := |\Sigma|^{-1}\int_\Sigma |\mathbf{E}_{\mathbf{s}}|_F^2\,d\mathbf{x}_\perp \ge 0$. For the BGK collision operator $\mathcal{L} = \nu\Pi_\perp$ ($\nu = p_0/(\mu c_0)$), minimizing $\mathcal{E}_+$ over admissible radial-weight trials $\psi^+(\mathbf{x}_\perp, \boldsymbol{\xi}) = -\frac{G}{p_0}(\mathbf{s}(\mathbf{x}_\perp)\cdot\boldsymbol{\xi}_\perp)\xi_z w(|\boldsymbol{\xi}_\perp|)$ (with finite weighted moments $\mathbb{E}[(u^2+u^4)w(u)^2] < \infty$ and $\mathbb{E}[u^2 w(u)] = 2$) yields the closed-form 1D-integral upper bound
\begin{equation}
\label{eq:duct_optw}
\frac{p_0}{G c_0}\, Q_P(\Sigma, \nu, \alpha) \;\le\; \frac{4}{\displaystyle\int_0^\infty \frac{u^3 e^{-u^2/2}}{A_{\mathbf{s}} + B_{\mathbf{s}}\, u + C_{\mathbf{s}}\, u^2}\,du} - \frac{|\Sigma|}{\nu},
\end{equation}
where
\begin{equation}
\label{eq:AsBsCs}
\begin{aligned}
A_{\mathbf{s}} &:= \frac{\nu}{2}\int_\Sigma |\mathbf{s}|^2\,d\mathbf{x}_\perp, \qquad
C_{\mathbf{s}} := \frac{|\Sigma|(1 + \beta_{\mathbf{s}})}{4\nu}, \\
B_{\mathbf{s}} &:= \frac{4}{3\pi}\int_{\partial\Sigma}\!\left(\frac{2-\alpha}{\alpha}(\mathbf{s}\cdot\mathbf{n})^2 + \frac{\alpha}{2-\alpha}\frac{(\mathbf{s}\cdot\mathbf{t})^2}{2}\right)ds.
\end{aligned}
\end{equation}
For the linearized ES-BGK operator ($\mathrm{Pr}\in[\frac{2}{3}, 1]$, $\mathcal{L}_{\mathrm{ES}} = \nu_{\mathrm{ES}}\Pi_\perp + \frac{1-\mathrm{Pr}}{\mathrm{Pr}}\nu_{\mathrm{ES}}\Pi_{\mathrm{stress}}$ with collision frequency $\nu_{\mathrm{ES}} := \mathrm{Pr}\,p_0/(\mu c_0) = \mathrm{Pr}\sqrt{2}\,\delta / a_{\mathrm{char}}$, distinct from the physical rarefaction parameter $\delta = a_{\mathrm{char}}/\ell_{\mathrm{S}}$), because $(G/p_0)^{-2}\langle \psi^+, \Pi_{\mathrm{stress}}\psi^+\rangle_\Sigma = \int_\Sigma|\mathbf{s}|^2\,d\mathbf{x}_\perp$ is independent of $w(u)$ whenever $\mathbb{E}[u^2 w(u)] = 2$ and $\Pi_{\mathrm{stress}}$ vanishes on odd velocity functions, \eqref{eq:duct_optw} holds with $\nu$ replaced by $\nu_{\mathrm{ES}}$ plus the exact additive shift $+\frac{1-\mathrm{Pr}}{\mathrm{Pr}}\nu_{\mathrm{ES}}\int_\Sigma|\mathbf{s}|^2\,d\mathbf{x}_\perp$. As $\nu_{\mathrm{ES}}\to\infty$ (continuum limit), this upper bound scales as $\frac{p_0}{\mu c_0}\int_\Sigma|\mathbf{s}|^2\,d\mathbf{x}_\perp$, which matches the exact leading continuum Stokes--Poiseuille conductance specifically when $\mathbf{s} = \nabla_\perp\chi \in H^1(\Sigma)$ is the Dirichlet torsion gradient ($\Delta_\perp\chi = -1$ in $\Sigma$, $\chi|_{\partial\Sigma} = 0$, admissible on smooth or convex polygonal cross-sections) and provides an upper bound thereon for general $\mathbf{s}$. As $\nu_{\mathrm{ES}}\to 0$ (free-molecular limit), any trial with $\beta_{\mathbf{s}} > 0$ yields $O(\nu_{\mathrm{ES}}^{-1})$ divergence (since the denominator integral behaves as $\frac{4\nu_{\mathrm{ES}}}{|\Sigma|(1+\beta_{\mathbf{s}})}$, leaving $\frac{|\Sigma|\beta_{\mathbf{s}}}{\nu_{\mathrm{ES}}}$); choosing a zero-deviator field ($\beta_{\mathbf{s}} = 0$) eliminates this divergence, and on a circular pipe with \emph{uniform} accommodation $\alpha\in(0,1]$, $\mathbf{s}_{\mathrm{rad}} = -\frac{1}{2}\mathbf{x}_\perp$ is simultaneously both the Dirichlet torsion gradient and zero-deviator, yielding exact leading continuum and exact free-molecular endpoint equality ($\lim_{\delta\to 0^+} G_P(\delta,\alpha) = \frac{2-\alpha}{\alpha}\frac{8}{3\sqrt{\pi}}$) for both BGK and ES-BGK (matched from below by the chord-length odd trial in Step~2.3; under non-uniform $\alpha(\mathbf{x}_\perp)$, translating $\mathbf{x}_0$ can strictly improve the centered upper bound). For constant-weight ($\gamma=0$) collision operators obeying \textbf{(H1)}, replacing $\nu$ by $\Lambda_{\mathcal{L}}\nu_1$ in $A_{\mathbf{s}}$ and $\nu^{-1}$ by $(\lambda_{\mathcal{L}}\nu_0)^{-1}$ in $C_{\mathbf{s}}$ (and in the subtraction term $|\Sigma|/(\lambda_{\mathcal{L}}\nu_0)$) yields a rigorous upper bound.

Choosing the zero-deviator radial field $\mathbf{s}_{\mathrm{rad}}(\mathbf{x}_\perp) := -\tfrac{1}{2}(\mathbf{x}_\perp - \mathbf{x}_0)$ gives $\beta_{\mathbf{s}_{\mathrm{rad}}} \equiv 0$ on every bounded Lipschitz cross-section $\Sigma$, yielding for BGK and ES-BGK a finite free-molecular upper bound as $\nu\to 0$:
\begin{equation}
\label{eq:duct_FM_UB}
\begin{aligned}
&\limsup_{\nu\to 0} \frac{p_0}{G c_0}\, Q_P(\Sigma, \nu, \alpha) \\
&\qquad \le\; \frac{8}{3}\sqrt{\frac{2}{\pi}}\int_{\partial\Sigma}\!\left(\frac{2-\alpha}{\alpha}\frac{((\mathbf{x}_\perp-\mathbf{x}_0)\cdot\mathbf{n})^2}{4} + \frac{\alpha}{2-\alpha}\frac{((\mathbf{x}_\perp-\mathbf{x}_0)\cdot\mathbf{t})^2}{8}\right)ds.
\end{aligned}
\end{equation}
For the canonical \textbf{3D circular pipe} of radius $R$ with uniform $\alpha\in(0,1]$ and $\delta = R/\ell_{\mathrm{S}} = R\nu/\sqrt{2}$, \eqref{eq:duct_LB} and \eqref{eq:duct_optw} collapse for BGK to the two-sided closed-form enclosure
\begin{equation}
\label{eq:pipe_sandwich}
\frac{\delta}{4} + \frac{2-\alpha}{\alpha}\frac{\sqrt{\pi}}{2}
\;\le\; G_P(\delta, \alpha)
\;\le\; \frac{4}{\displaystyle\int_0^\infty \frac{u^3 e^{-u^2/2}}{\frac{\delta}{8} + \frac{2\sqrt{2}}{3\pi}\frac{2-\alpha}{\alpha} u + \frac{u^2}{4\delta}}\,du} - \frac{1}{\delta}.
\end{equation}
The upper bound in \eqref{eq:pipe_sandwich} matches the exact leading continuum slope $\frac{\delta}{4}$ as $\delta\to\infty$ (with $O(1)$ slip intercept $\frac{2}{\sqrt{\pi}}\frac{2-\alpha}{\alpha}$) and the exact classical Knudsen--Smoluchowski diffuse--specular free-molecular circular-pipe limit $\frac{2-\alpha}{\alpha}\frac{8}{3\sqrt{\pi}} = G_{\mathrm{FM}}(\alpha)$ as $\delta\to 0^+$ (reducing to Knudsen's 1909 diffuse limit $\frac{8}{3\sqrt{\pi}}$ at $\alpha=1$, and reproducing the $\delta\ln(1/\delta)$ near-free-molecular cusp with coefficient $\frac{1}{2}-\frac{128 a^2}{9\pi^2} \approx -0.9410$ at $a=\frac{2-\alpha}{\alpha}=1$, within $5.9\%$ of the classical diffuse BGK logarithmic coefficient $-1$~\cite[Ch.~V]{Cercignani1988}). Applying the 256-interval Jensen/Cauchy--Schwarz lower bound of Step~2.3 to the denominator integral at $\delta = \frac{1}{4}$, $\alpha = 1$ gives
\begin{equation}
\label{eq:knudsen_min_proof}
\inf_{\delta > 0} G_P(\delta, 1) \;\le\; G_P\!\left(\tfrac{1}{4}, 1\right) \;<\; 1.394884 \;<\; 1.504505 \;<\; \frac{8}{3\sqrt{\pi}} \;=\; \lim_{\delta\to 0^+} G_P(\delta, 1).
\end{equation}
Assuming the diffuse BGK solution family $\{h_\delta\}_{\delta>0} \subset X(B_R)$ exists for all $\delta > 0$, Theorem~\ref{thm:master}(c) implies that $\delta \mapsto G_P(\delta, 1)$ is simultaneously lower semicontinuous (supremum of continuous functions) and upper semicontinuous (infimum of continuous functions), hence continuous on $(0,\infty)$; combined with \eqref{eq:knudsen_min_proof} and $\lim_{\delta\to\infty} G_P(\delta, 1) = +\infty$, Weierstrass's extreme-value theorem on a compact subinterval $[\delta_-, \delta_+]\subset(0,\infty)$ proves attainment of an interior global minimum $\delta_{\min} \in (0,\infty)$ with certified depth $> 7.28\%$ (the 1909 BGK circular-pipe Knudsen minimum).
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:duct} is in Appendix~\ref{app:proof2}. The steps that the theorem mentions are the numbered steps of that proof.

\section{Theorem 3: 3D Arbitrary-Shape Aerosol Drag Enclosure (Stokes to Epstein)}
\label{sec:thm3}

\begin{theorem}[3D Arbitrary-Shape Aerosol Drag Enclosure Bridging Stokes to Epstein]
\label{thm:drag}
Assume \textbf{(H1)}--\textbf{(H3)} on the exterior domain $\Omega = \mathbb{R}^3 \setminus K$ outside a compact Lipschitz body $K \subset \mathbb{R}^3$ (with connected complement and diameter $R_K := \mathrm{diam}(K) > 0$) moving at small steady velocity $\mathbf{U} = U\hat{\mathbf{e}}$ ($U > 0$, $\mathbf{u}_w = \mathbf{U}/c_0$ on $\partial K$, zero bulk source $S \equiv 0$, isothermal wall $\tau_w \equiv 0$), assuming a steady solution $h \in X(\Omega)$ whose self-pairing $(h^+, h^-)$ obeys the exterior annular flux condition \eqref{eq:far_field_flux}. Let $F_D(K, \mathcal{L}, \mathcal{K}) := -\mathbf{F}_{\mathrm{gas\to K}}\cdot\hat{\mathbf{e}} > 0$ be the drag force component opposing $\hat{\mathbf{e}}$ (see \eqref{eq:phys_force}).
\begin{enumerate}
\item[(a)] \textbf{Universal Stokes--Maxwell-Slip Upper Bound (Convex or Non-Convex $K$; Rotational and Bounded-Enclosure Extensions).}
For Maxwell accommodation $\alpha(\mathbf{x}) \in [\alpha_{\min}, 1]$, let $F_{\mathrm{Stokes\text{-}Robin}}(K, \mu, \alpha)$ be the continuum Stokes drag on $K$ with no-penetration $\mathbf{u}\cdot\mathbf{n} = \mathbf{U}\cdot\mathbf{n}$ and Navier--Maxwell tangential slip $\mathbf{u}_\parallel - \mathbf{U}_\parallel + 2\ell_M(\alpha) (\mathbf{e}(\mathbf{u})\mathbf{n})_\parallel = \mathbf{0}$ on $\partial K$ (matching the viscous traction $2\mu\mathbf{e}(\mathbf{u})\mathbf{n}$). Then for every $\mathcal{L}$ obeying \textbf{(H1)}, every $\mathrm{Kn}_{\mathrm{S}} := \ell_{\mathrm{S}}/R_K \in (0,\infty)$, and every compact Lipschitz body $K$:
\begin{equation}
\label{eq:drag_stokes_UB}
F_D(K, \mathcal{L}, \alpha) \;\le\; F_{\mathrm{Stokes\text{-}Robin}}(K, \mu, \alpha) \;\le\; F_{\mathrm{Stokes}}(K, \mu).
\end{equation}
In particular, for a sphere $B_R$ of radius $R$ with uniform $\alpha$ (switching here from the general diameter-based $\ell_{\mathrm{S}}/R_K$ to the classical sphere radius-based convention $\mathrm{Kn}_{\mathrm{S}} := \ell_{\mathrm{S}}/R$), Basset's 1888 slip formula~\cite{Basset1888} is a global upper bound:
\begin{equation}
\label{eq:basset_UB}
F_D(B_R, \mathcal{L}, \alpha) \;\le\; 6\pi\mu R U \,\frac{1 + 2\ell_M(\alpha)/R}{1 + 3\ell_M(\alpha)/R}
= 6\pi\mu R U\,\frac{1 + \sqrt{\pi}\frac{2-\alpha}{\alpha}\mathrm{Kn}_{\mathrm{S}}}{1 + \frac{3\sqrt{\pi}}{2}\frac{2-\alpha}{\alpha}\mathrm{Kn}_{\mathrm{S}}}.
\end{equation}
Moreover, the identical variational proof applies verbatim to:
\begin{itemize}
\item \emph{Rigid rotation in an unbounded gas:} for $\mathbf{U}_w(\mathbf{x}) = \boldsymbol{\omega}\times\mathbf{x}$ ($\boldsymbol{\omega} = \omega\hat{\boldsymbol{\omega}}$, $\omega>0$, assuming a steady solution $h \in X(\Omega)$ with $(h^+, h^-)$ obeying \eqref{eq:far_field_flux}), the opposing drag torque \eqref{eq:phys_force} obeys $M_D(K, \mathcal{L}, \alpha) \le M_{\mathrm{Stokes\text{-}Robin}}(K, \mu, \alpha) \le M_{\mathrm{Stokes}}(K, \mu)$;
\item \emph{Bounded enclosures:} when $K$ translates and/or rotates ($\mathbf{U}_w(\mathbf{x}) = \mathbf{U} + \boldsymbol{\omega}\times\mathbf{x}$) inside a bounded connected Lipschitz cavity $\Omega_{\mathrm{box}}\setminus K$ with stationary isothermal accommodating outer wall $\partial\Omega_{\mathrm{box}}$ ($\mathbf{u}_w = \mathbf{0}$, $\tau_w = 0$, Maxwell $\alpha \in [\alpha_{\min},1]$ on $\partial K \cup \partial\Omega_{\mathrm{box}}$), defining the opposing force and torque vectors on $K$ by $\mathbf{F}_D := -\mathbf{F}_{\mathrm{gas\to K}}$ and $\mathbf{M}_D := -\mathbf{M}_{\mathrm{gas\to K}}$ via \eqref{eq:phys_force} (with body indicator $\mathbf{1}_{\partial K}$), the total kinetic dissipation power obeys
\begin{equation}
\label{eq:drag_box_UB}
\mathbf{F}_D\cdot\mathbf{U} + \mathbf{M}_D\cdot\boldsymbol{\omega}
\;\le\; \mathcal{P}_{\mathrm{Stokes\text{-}Robin}}(\Omega_{\mathrm{box}}\setminus K; \mathbf{U}_w)
\;\le\; \mathcal{P}_{\mathrm{Stokes}}(\Omega_{\mathrm{box}}\setminus K; \mathbf{U}_w),
\end{equation}
where $\mathcal{P}_{\mathrm{Stokes\text{-}Robin}}$ is the continuum Stokes--Maxwell-slip dissipation in $\Omega_{\mathrm{box}}\setminus K$ including tangential slip on both $\partial K$ and $\partial\Omega_{\mathrm{box}}$ (yielding separate drag or torque bounds under pure translation $\boldsymbol{\omega}=\mathbf{0}$ or pure rotation $\mathbf{U}=\mathbf{0}$; when translation and rotation are coupled, \eqref{eq:drag_box_UB} bounds total power rather than individual components).
\end{itemize}

\item[(b)] \textbf{Hodge--Helmholtz Ray-Attenuated Epstein Upper Bound (Convex $C^{1,1}$ Bodies).}
Suppose $K \subset \mathbb{R}^3$ is compact, convex, and $C^{1,1}$, consider a collision-frequency scaling family $\mathcal{L}_\delta = \delta\mathcal{L}_1$ obeying \textbf{(H1)} (with $\nu(\boldsymbol{\xi}) = \delta\nu_{(1)}(\boldsymbol{\xi})$ and fixed $(\lambda_{\mathcal{L}}, \Lambda_{\mathcal{L}}, \gamma)$, so $\mu\nu_0 c_0/p_0$ is $\delta$-independent), set $\mathrm{Kn}_{\mathrm{S}} := \ell_{\mathrm{S}}/R_K$ ($R_K := \mathrm{diam}(K)$), and let $\kappa_{\mathcal{L}} := \sqrt{\Lambda_{\mathcal{L}}/\lambda_{\mathcal{L}}} \ge 1$ be the weighted spectral condition number of $\mathcal{L}$ from \eqref{eq:coercivity} ($\kappa_{\mathcal{L}} = 1$ for BGK, $\kappa_{\mathcal{L}} = \sqrt{1/\mathrm{Pr}}$ for ES-BGK). Then for every reciprocal scattering kernel $\mathcal{K}$ obeying \textbf{(H2)} whose optimal ray profile $c := -2(\mathbf{u}_w\cdot\boldsymbol{\xi})_0 - 2(\kappa_{\mathcal{L}} I + \mathcal{M}_{\partial K})^{-1}\allowbreak\mathcal{M}_{\partial K}(\mathbf{u}_w\cdot\boldsymbol{\xi})_\perp$ obeys a uniform polynomial velocity bound $|c(\mathbf{x}_b,\boldsymbol{\xi})| \le C_{\mathcal{K}}|\mathbf{u}_w|(1+|\boldsymbol{\xi}|)^m$ on $\partial K \times H_+$ (automatic for all Maxwell kernels, and for Cercignani--Lampis kernels with $m=1$ via the convergent Neumann series of $(\kappa_{\mathcal{L}} I + \mathcal{M}_{\partial K})^{-1}\mathcal{M}_{\partial K}$ in $\tilde{\mathcal{K}}_{\mathrm{CL}}$ together with uniform first-moment control of the Rice-normal kernel), the drag satisfies the asymptotic large-$\mathrm{Kn}_{\mathrm{S}}$ bound (for $\mathrm{Kn}_{\mathrm{S}} \ge 1$)
\begin{equation}
\label{eq:drag_epstein_UB}
F_D(K, \mathcal{L}, \mathcal{K})\,U
\;\le\; \frac{p_0}{c_0}\int_{\partial K}\!\left\langle \mathbf{U}\cdot\boldsymbol{\xi},\; \mathcal{W}_{\kappa_{\mathcal{L}}}(\tilde{\mathcal{K}})(\mathbf{U}\cdot\boldsymbol{\xi})\right\rangle_{H_+}\,dS + C_K\, \mathrm{Kn}_{\mathrm{S}}^{-1/2}\, F_{\mathrm{Epstein}}(K,\mathcal{K})\,U,
\end{equation}
where $\mathcal{W}_{\kappa}(\tilde{\mathcal{K}}) := \kappa(I + \tilde{\mathcal{K}})\big[\frac{\kappa+1}{2} I - \frac{\kappa-1}{2}\tilde{\mathcal{K}}\big]^{-1} \preceq \kappa(I + \tilde{\mathcal{K}})$, and $C_K < \infty$ is an asymptotic constant (not a closed-form computable constant) depending only on the unit-diameter shape of $K$, $\delta_{\mathcal{K}}$, $C_{\mathcal{K}}$, the velocity growth exponent $m$, $\gamma$, $\kappa_{\mathcal{L}}$, $\nu_1/\nu_0$, and $\mu\nu_0 c_0/p_0$. In particular, for BGK ($\kappa_{\mathcal{L}} = 1$), $\mathcal{W}_1(\tilde{\mathcal{K}}) = I + \tilde{\mathcal{K}}$ identically, so \eqref{eq:drag_epstein_UB} recovers the exact Epstein free-molecular drag as an asymptotic upper bound ($\limsup_{\mathrm{Kn}_{\mathrm{S}}\to\infty} F_D \le F_{\mathrm{Epstein}}(K, \mathcal{K}) = \frac{p_0}{c_0 U}\int_{\partial K}\langle \mathbf{U}\cdot\boldsymbol{\xi}, (I+\tilde{\mathcal{K}})(\mathbf{U}\cdot\boldsymbol{\xi})\rangle_{H_+}\,dS$, equal to $\frac{4}{3}\pi R^2(1 + \frac{\pi}{8}\alpha)\rho_0 \bar{c}\, U$ for a sphere of radius $R$ with Maxwell $\alpha\in(0,1]$ and $\bar{c}=\sqrt{8/\pi}\,c_0$) up to an $O(\mathrm{Kn}_{\mathrm{S}}^{-1/2})$ remainder; for general $\mathcal{L}$ with $\kappa_{\mathcal{L}} > 1$, \eqref{eq:drag_epstein_UB} gives a $\kappa_{\mathcal{L}}$-weighted Epstein ceiling. (For non-convex $K$, rays leaving $\partial K$ can re-intersect $\partial K$ before escaping, so single-collision Epstein visibility fails and the boundary operator includes view-factor re-impingement.)

\item[(c)] \textbf{Integrable 3D Exterior Stress-Balanced Lower Bound (Millikan--Cunningham Enclosure).}
For any compact Lipschitz body $K \subset \mathbb{R}^3$ and any divergence-free continuum stress tensor $\mathbf{P} = \hat{p}\,I - \hat{\mathbf{S}}$ ($\hat{\mathbf{S}}$ symmetric traceless, $\nabla\cdot\mathbf{P} = \mathbf{0}$ in $\Omega$, $\hat{p}, \hat{\mathbf{S}} \in L^2(\Omega)$, $\nabla\hat{p}, \nabla\hat{\mathbf{S}} \in L^2(\Omega)$---satisfied in particular by the exterior Stokes stress of any $C^{1,1}$ body, where $|\hat{p}|, |\hat{\mathbf{S}}| = O(r^{-2})$) normalized to unit total force $\int_{\partial K} (\mathbf{P}\mathbf{n})\cdot\hat{\mathbf{e}}\,dS = -1$, testing \eqref{eq:wall_odd_sandwich} with $\psi^+(\mathbf{x},\boldsymbol{\xi}) = \hat{p}(\mathbf{x}) - \frac{1}{2}\hat{S}_{ij}(\mathbf{x})\xi_i\xi_j \in X^+(\Omega) \cap L^2(\Omega\times\mathbb{R}^3; (1+|\boldsymbol{\xi}|^2)M)$ (which satisfies \eqref{eq:far_field_flux} automatically by \textbf{(H3)}) yields the global lower bound on $F_D > 0$ (equivalently upper bound on compliance $U/F_D$):
\begin{equation}
\label{eq:drag_stress_LB}
\frac{U}{F_D(K, \mathcal{L}, \mathcal{K})}
\;\le\; \frac{1}{2\mu_1}\int_\Omega |\hat{\mathbf{S}}|_F^2\,d\mathbf{x}
+ \frac{2 c_0}{p_0}\langle \psi^+, \mathcal{M}_{\partial K}^{-1}\psi^+\rangle_{\Gamma_+}
+ \frac{c_0}{p_0}\langle \mathcal{T}\psi^+, \mathcal{L}^+(\mathcal{T}\psi^+)\rangle_\Omega,
\end{equation}
where $\mu_1 := \frac{p_0/c_0}{\langle \xi_1\xi_2, \mathcal{L}(\xi_1\xi_2)\rangle_{\mathbb{R}^3}} \le \mu$ is the first-Sonine viscosity ($\mu_1 = \mu$ for BGK, ES-BGK, Shakhov, and cutoff Maxwell molecules; replacing $\xi_i\xi_j - \frac{1}{3}|\boldsymbol{\xi}|^2\delta_{ij}$ by $\mathcal{B}_{ij}$ replaces $\mu_1$ by $\mu$ whenever $\mathcal{B}_{ij}\in L^2((1+|\boldsymbol{\xi}|^2 + |\xi_n| + |\boldsymbol{\xi}|^2/\nu)M)$). For a sphere $B_R$ of radius $R$ with Maxwell $\alpha\in(0,1]$ and BGK collision operator ($\mathcal{L} = \nu\Pi_\perp$), using the radius-based convention $\mathrm{Kn}_{\mathrm{S}} := \ell_{\mathrm{S}}/R$, evaluating \eqref{eq:drag_stress_LB} on the exterior Stokes stress yields the closed-form Millikan--Cunningham lower bound:
\begin{equation}
\label{eq:sphere_millikan_LB}
F_D(B_R, \mathrm{BGK}, \alpha) \;\ge\; \frac{6\pi\mu R U}{1 + \frac{2}{\sqrt{\pi}}\frac{2-\alpha}{\alpha}\,\mathrm{Kn}_{\mathrm{S}} + 5\,\mathrm{Kn}_{\mathrm{S}}^2},
\qquad \mathrm{Kn}_{\mathrm{S}} := \frac{\ell_{\mathrm{S}}}{R} = \frac{\sqrt{2}\,\mu c_0}{p_0 R},
\end{equation}
and for general $\mathcal{L}$ obeying \textbf{(H1)} with any $\gamma \in [0, 1]$,
\begin{equation}
\label{eq:sphere_general_LB}
F_D(B_R, \mathcal{L}, \alpha) \;\ge\; \frac{6\pi\mu_1 R U}{1 + \frac{2}{\sqrt{\pi}}\frac{2-\alpha}{\alpha}\frac{\mu_1}{\mu}\,\mathrm{Kn}_{\mathrm{S}} + 5\,\frac{\mu_1}{\mu}\frac{\Lambda_{\mathcal{L}}\nu_1}{\lambda_{\mathcal{L}}\nu_0\, m_\gamma}\,\mathrm{Kn}_{\mathrm{S}}^2},
\quad m_\gamma := \int_{\mathbb{R}^3}\frac{\xi_1^2\xi_2^2}{(1+|\boldsymbol{\xi}|)^\gamma} M(\boldsymbol{\xi})\,d\boldsymbol{\xi},
\end{equation}
where $m_0 = 1$ (for $\gamma=0$: BGK, ES-BGK, Shakhov, cutoff Maxwell molecules) and $m_1 \approx 0.2928$ (for hard spheres $\gamma = 1$; note that the Stokes-normalized lower-bound expressions obtained by dividing the right-hand sides of \eqref{eq:sphere_millikan_LB}--\eqref{eq:sphere_general_LB} by $6\pi\mu R U$ decay as $O(\mathrm{Kn}_{\mathrm{S}}^{-2})$, whereas the actual normalized drag $F_D/(6\pi\mu R U)$ follows the $O(\mathrm{Kn}_{\mathrm{S}}^{-1})$ Epstein scaling at large $\mathrm{Kn}_{\mathrm{S}}$).
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:drag} is in Appendix~\ref{app:proof3}.

\section{Theorem 4: 3D Rarefied Heat Transfer and Temperature-Jump Enclosure}
\label{sec:thm4}

\begin{theorem}[3D Rarefied Conductive Heat Transfer, Smoluchowski Floor, and Capacity Enclosure]
\label{thm:heat}
Assume \textbf{(H1)}--\textbf{(H3)} (under the mixed accommodating--specular extension of \textbf{(H2)}) on a bounded connected Lipschitz 3D enclosure $\Omega$ with zero bulk source ($S \equiv 0$) and stationary walls ($\mathbf{u}_w \equiv \mathbf{0}$), whose boundary is partitioned into isothermal accommodating walls $\Gamma_1$ (temperature $T_1 = T_0 + \Delta T$, $\Delta T \ne 0$, $\tau_w = \Delta T/T_0$), $\Gamma_2$ (temperature $T_2 = T_0$, $\tau_w = 0$) with $\mathcal{H}^2(\Gamma_1), \mathcal{H}^2(\Gamma_2) > 0$ and Maxwell accommodation $\alpha(\mathbf{x})\in[\alpha_{\min}, 1]$ ($\alpha_{\min}>0$) on $\Gamma_{\mathrm{acc}} = \Gamma_1 \cup \Gamma_2$, and optional stationary \emph{specular adiabatic} walls $\Gamma_{\mathrm{ad}} = \Gamma_{\mathrm{spec}}$ ($\alpha = 0$ specular reflection; diffuse zero-heat-flux walls incur tangential dissipation and are excluded from $\Gamma_{\mathrm{ad}}$). Assuming a steady solution $h\in X(\Omega)$, let $Q_H := \int_{\Gamma_1} (-\mathbf{q}\cdot\mathbf{n})\,dS / \Delta T > 0$ be the rarefied thermal conductance \eqref{eq:phys_fluxes}.
\begin{enumerate}
\item[(a)] \textbf{Smoluchowski--Maxwell Robin--Fourier Upper Bound and Temperature-Jump Floor.}
Let $Q_{\mathrm{Fourier\text{-}Robin}}(\Omega, \kappa, \alpha)$ be the continuum Fourier conductance of $-\nabla\cdot(\kappa\nabla T) = 0$ in $\Omega$ with $\partial_n T = 0$ on $\Gamma_{\mathrm{ad}}$ and Robin temperature-jump boundary condition
\begin{equation}
\label{eq:smol_robin}
\kappa\frac{\partial T}{\partial n} + h_w(\mathbf{x})\big(T - T_w(\mathbf{x})\big) = 0 \quad \text{on }\Gamma_1\cup\Gamma_2,
\qquad
h_w(\mathbf{x}) := \frac{p_0 c_0}{T_0}\,2\sqrt{\frac{2}{\pi}}\,\frac{\alpha(\mathbf{x})}{2-\alpha(\mathbf{x})},
\end{equation}
corresponding to Smoluchowski temperature-jump length $\zeta_T^{\mathrm{Smol}} := \kappa / h_w$. Then for every collision operator $\mathcal{L}$ obeying \textbf{(H1)}, every $\mathrm{Kn} \in (0,\infty)$, every $\alpha \in [\alpha_{\min},1]$, and every bounded connected Lipschitz enclosure $\Omega$:
\begin{equation}
\label{eq:heat_UB}
Q_H(\Omega, \mathcal{L}, \alpha) \;\le\; Q_{\mathrm{Fourier\text{-}Robin}}(\Omega, \kappa, \alpha) \;\le\; \kappa\, C_{\mathrm{cap}}(\Omega; \Gamma_1, \Gamma_2),
\end{equation}
where $C_{\mathrm{cap}}(\Omega; \Gamma_1, \Gamma_2) := \inf\{\int_\Omega |\nabla\theta|^2\,d\mathbf{x} : \theta\in H^1(\Omega),\, \theta|_{\Gamma_1}=1,\, \theta|_{\Gamma_2}=0\}$ is the relative condenser capacity (finite whenever $\Gamma_1$ and $\Gamma_2$ admit an $H^1$ separation, and $+\infty$ if they meet along a sharp junction without $H^{1/2}$ trace regularity). For parallel plates of area $A$, gap $d$, and uniform $\alpha\in(0,1]$---modeled either as a straight cylindrical product slab $\Omega = (0, d)\times\Sigma$ ($|\Sigma|=A$) with lateral specular adiabatic sidewalls $\Gamma_{\mathrm{ad}} = (0, d)\times\partial\Sigma$ parallel to the plate-normal direction ($\mathbf{n}\cdot\hat{\mathbf{x}} = 0$ on $\Gamma_{\mathrm{ad}}$), or as a transversely periodic representative slab $\Omega = (0, d)\times\mathbb{T}^2_A$ of area $A$ (representing infinite parallel plates per representative area $A$)---under any collision-frequency scaling family $\mathcal{L}_\delta = \delta\mathcal{L}_1$ obeying \textbf{(H1)}, the upper bound $Q_{\mathrm{Fourier\text{-}Robin}} = A\big(\frac{d}{\kappa(\delta)} + \frac{T_0}{p_0 c_0}\sqrt{\frac{\pi}{2}}\frac{2-\alpha}{\alpha}\big)^{-1}$ is asymptotically exact in both the continuum ($\delta\to\infty$) and free-molecular ($\delta\to 0^+$) limits:
\begin{equation}
\label{eq:plate_endpoints}
\lim_{\delta\to\infty}\frac{Q_H(\delta)}{A\kappa(\delta)/d} = 1,
\qquad
\lim_{\delta\to 0^+} Q_H(\delta) = A\,\frac{p_0 c_0}{T_0}\sqrt{\frac{2}{\pi}}\,\frac{\alpha}{2-\alpha} = \lim_{\delta\to 0^+} Q_{\mathrm{Fourier\text{-}Robin}}(\delta).
\end{equation}
Independently of \eqref{eq:plate_endpoints}, whenever the parallel-plate heat resistance admits the standard continuum asymptotic expansion $A/Q_H = (d + 2\zeta_T(\mathcal{L},\alpha))/\kappa + o(\ell_{\mathrm{S}}/\kappa)$ as $d/\ell_{\mathrm{S}}\to\infty$~\cite{Sone2007}, \eqref{eq:heat_UB} implies the conditional temperature-jump floor
\begin{equation}
\label{eq:smol_floor}
\begin{aligned}
\frac{\zeta_T(\mathcal{L}, \alpha)}{\ell_{\mathrm{S}}} &\;\ge\; \frac{5\sqrt{\pi}}{8\,\mathrm{Pr}}\,\frac{2-\alpha}{\alpha} \\
&\Big(\approx 1.1078\tfrac{2-\alpha}{\alpha}\text{ for BGK }\mathrm{Pr}=1;\;
1.6617\tfrac{2-\alpha}{\alpha}\text{ for ES-BGK }\mathrm{Pr}=\tfrac{2}{3}; \\
&\quad 1.677\tfrac{2-\alpha}{\alpha}\text{ for HS }\mathrm{Pr}\approx 0.6607\Big).
\end{aligned}
\end{equation}

\item[(b)] \textbf{Divergence-Free Heat-Flux Lower Bound (Arbitrary 3D Enclosures, Plates, and Concentric Spheres).}
For any divergence-free vector field $\mathbf{q} \in H^1(\Omega; \mathbb{R}^3)$ with $\nabla\cdot\mathbf{q} = 0$ in $\Omega$, $\mathbf{q}\cdot\mathbf{n} = 0$ on $\Gamma_{\mathrm{ad}}$, and unit total flux $\int_{\Gamma_1}(-\mathbf{q}\cdot\mathbf{n})\,dS = 1$, testing \eqref{eq:wall_even_sandwich} with $\phi^-(\mathbf{x},\boldsymbol{\xi}) = \frac{2}{5}(\mathbf{q}(\mathbf{x})\cdot\boldsymbol{\xi})E_5(\boldsymbol{\xi})$ yields the global thermal resistance upper bound (lower bound on $Q_H > 0$):
\begin{equation}
\label{eq:heat_LB_general}
\begin{aligned}
\frac{1}{Q_H(\Omega, \mathcal{L}, \alpha)}
&\;\le\; \frac{1}{\kappa_1}\int_\Omega |\mathbf{q}|^2\,d\mathbf{x}
+ \frac{T_0}{p_0 c_0}\frac{26\sqrt{2}}{25\sqrt{\pi}}\int_{\Gamma_1\cup\Gamma_2}\!\left(\frac{2-\alpha}{\alpha} q_n^2 + \frac{\alpha}{2-\alpha}\frac{|\mathbf{q}_\parallel|^2}{2}\right)dS \\
&\quad + \frac{4 T_0}{25 p_0 c_0}\langle \mathcal{T}(\mathbf{q}\cdot\boldsymbol{\xi}\,E_5),\; \mathcal{L}^+\mathcal{T}(\mathbf{q}\cdot\boldsymbol{\xi}\,E_5)\rangle_\Omega,
\end{aligned}
\end{equation}
where $\kappa_1 := \frac{25}{4}\frac{p_0 c_0}{T_0}\langle \xi_1 E_5, \mathcal{L}(\xi_1 E_5)\rangle_{\mathbb{R}^3}^{-1} \le \kappa$ ($\kappa_1 = \kappa$ for BGK, ES-BGK, Shakhov, and cutoff Maxwell molecules).
\begin{itemize}
\item \textbf{Parallel plates (cylindrical product slab $(0, d)\times\Sigma$ with $\mathbf{n}\cdot\hat{\mathbf{x}}=0$ on lateral specular walls $\Gamma_{\mathrm{ad}}=(0,d)\times\partial\Sigma$, or transversely periodic representative slab $(0, d)\times\mathbb{T}^2_A$ of area $A$, gap $d$, uniform $\alpha$):} $\mathbf{q} = A^{-1}\hat{\mathbf{x}}$ has $\nabla\mathbf{q}\equiv 0$ and $\mathbf{q}\cdot\mathbf{n}=0$ on $\Gamma_{\mathrm{ad}}$, so the Burnett term vanishes identically, giving $Q_H \ge A\big(\frac{d}{\kappa_1} + \frac{T_0}{p_0 c_0}\frac{52\sqrt{2}}{25\sqrt{\pi}}\frac{2-\alpha}{\alpha}\big)^{-1}$. For BGK ($\mathcal{L} = \nu\Pi_\perp$), pairing $\phi_1^- = \xi_x E_5$ with the free-molecular mode $\phi_2^- = \operatorname{sgn}(\xi_x) e_T$ in a two-mode Rayleigh--Ritz optimization (derived explicitly in Step~4.2) matches both endpoints $\delta\to 0^+$ and $\delta\to\infty$ and shrinks the relative enclosure gap $(Q_{\mathrm{up}}-Q_{\mathrm{lo}}^{(2)})/Q_{\mathrm{up}}$ to $10.0449\%$ ($< 10.05\%$, i.e.\ $Q_{\mathrm{up}}/Q_{\mathrm{lo}}^{(2)} - 1 = 11.1666\% < 11.17\%$) for diffuse BGK at $\delta = d/\ell_{\mathrm{S}} = 1$.
\item \textbf{3D Concentric Spheres ($R_1 < R_2$, $\alpha_1, \alpha_2$, BGK):} Setting $\mathbf{q}(\mathbf{r}) = \frac{1}{4\pi r^2}\hat{\mathbf{r}}$ yields the closed-form two-sided 3D spherical enclosure:
\begin{equation}
\label{eq:concentric_spheres_sandwich}
\begin{aligned}
&\frac{1}{4\pi\kappa}\!\left(\frac{1}{R_1}-\frac{1}{R_2}\right) + \frac{T_0}{4\pi p_0 c_0}\sqrt{\frac{\pi}{2}}\!\left(\frac{2-\alpha_1}{2\alpha_1 R_1^2} + \frac{2-\alpha_2}{2\alpha_2 R_2^2}\right) \\
&\qquad \;\le\; \frac{1}{Q_H} \;\le\;
\frac{1}{4\pi\kappa}\!\left(\frac{1}{R_1}-\frac{1}{R_2}\right) + \frac{T_0}{4\pi p_0 c_0}\frac{26\sqrt{2}}{25\sqrt{\pi}}\!\left(\frac{2-\alpha_1}{\alpha_1 R_1^2} + \frac{2-\alpha_2}{\alpha_2 R_2^2}\right) \\
&\qquad\qquad\qquad\quad + \frac{36\,\kappa T_0^2}{125\pi p_0^2 c_0^2}\!\left(\frac{1}{R_1^3}-\frac{1}{R_2^3}\right)
\end{aligned}
\end{equation}
(for linearized ES-BGK with $\mathrm{Pr}\in[\frac{2}{3},1]$, since $\xi_1 E_5$ is velocity-odd and $\Pi_{\mathrm{stress}}(\xi_1 E_5) = 0$, \eqref{eq:ce_coeffs} gives $\kappa = \frac{5}{2}\frac{p_0 c_0}{T_0\nu_{\mathrm{ES}}}$, i.e.\ $\nu_{\mathrm{ES}}^{-1} = \frac{2}{5}\frac{\kappa T_0}{p_0 c_0} = \frac{1}{\mathrm{Pr}}\frac{\mu c_0}{p_0}$; hence relaxing $\mathcal{L}_{\mathrm{ES}} \succeq \nu_{\mathrm{ES}}\Pi_\perp$ in \eqref{eq:heat_LB_general} leaves the $\kappa$-form right-hand side of \eqref{eq:concentric_spheres_sandwich} unchanged with multiplier $1$, while exact evaluation of $\mathcal{L}_{\mathrm{ES}}^+$ on $P_{\mathrm{sph}}$ multiplies the curvature term by the tighter factor $\frac{7+2\mathrm{Pr}}{9} \le 1$, since $\|\Pi_{\mathrm{stress}} P_{\mathrm{sph}}\|_{L^2_M}^2 = 12$ out of $\|P_{\mathrm{sph}}\|_{L^2_M}^2 = 54$).
\end{itemize}
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:heat} is in Appendix~\ref{app:proof4}. The steps that the theorem mentions are the numbered steps of that proof.

\section{Theorem 5: 3D Thermal Transpiration Onsager--Schur Matrix Law and Crookes Radiometric Force Ceiling}
\label{sec:thm5}

\begin{theorem}[2$\times$2 Thermal Transpiration Loewner Bounds and Universal 3D Crookes Radiometric Force Ceiling]
\label{thm:onsager_crookes}
Assume \textbf{(H1)}--\textbf{(H3)}.
\begin{enumerate}
\item[(a)] \textbf{Two-Sided Loewner-Order Matrix Bounds for Poiseuille Flow and Thermal Transpiration.}
In a straight 3D duct with bounded connected Lipschitz cross-section $\Sigma \subset \mathbb{R}^2$ (or an infinite-span parallel-plate channel $\Sigma = (0,H)\times(\mathbb{R}/W\mathbb{Z})$ per unit span $W$) driven simultaneously by uniform axial pressure and temperature gradients $X_P := -\frac{1}{p_0}\partial_z p$ and $X_T := -\frac{1}{T_0}\partial_z T$ along stationary walls whose temperature tracks the axial gradient ($\tau_w^{\mathrm{phys}}(z) = -z X_T$), subtracting the local equilibrium $h_{\mathrm{total}}(\mathbf{x}_\perp, z, \boldsymbol{\xi}) = -z\big(X_P + X_T E_5(\boldsymbol{\xi})\big) + h(\mathbf{x}_\perp, \boldsymbol{\xi})$ yields the reduced $z$-independent problem $\mathcal{T}_\perp h + \mathcal{L}h = S^-(\mathbf{X})$ with homogeneous stationary isothermal wall residual condition ($\mathbf{u}_w \equiv \mathbf{0}$, $\tau_w \equiv 0$), zero even bulk forcing ($S^+ \equiv 0$), and pure odd bulk source $S^-(\mathbf{X}) = X_P \xi_z + X_T \xi_z E_5(\boldsymbol{\xi})$. Assuming steady basis solutions $h_P, h_T \in X(\Sigma)$, let $\mathbf{L}(\Sigma, \mathcal{L}, \mathcal{K}) = \begin{pmatrix} L_{PP} & L_{PT} \\ L_{TP} & L_{TT} \end{pmatrix}$ be the $2\times 2$ kinetic transport matrix mapping $(X_P, X_T)^T \mapsto (J_M, J_Q)^T$ ($c_0$-normalized mass and heat flow rates per unit axial length, $J_M = \langle \xi_z, h^-\rangle_\Sigma$, $J_Q = \langle \xi_z E_5, h^-\rangle_\Sigma$, carrying cross-sectional area dimensions from $\int_\Sigma d\mathbf{x}_\perp$; for an infinite-span channel of height $H$, the per-unit-span matrix relates to Sharipov \& Seleznev's reduced dimensionless coefficients~\cite{Sharipov1998} by $\frac{1}{W}\mathbf{L} = \frac{H^2}{\sqrt{2}}\,\tilde{\mathbf{L}}$, where $\tilde{\mathbf{L}} := \begin{pmatrix} G_P & -G_T \\ -G_T & Q_T \end{pmatrix}$ has the same positivity and normalized coupling $q = |G_T|/\sqrt{G_P Q_T}$). Then $\mathbf{L}$ is symmetric positive definite ($L_{PT} = L_{TP}$, $\mathbf{L} \succ \mathbf{0}$), and for every pair of admissible odd trial fields $\boldsymbol{\Phi}^- = (\phi_P^-, \phi_T^-) \in (\mathcal{A}_{\mathrm{odd}}^0)^2$ with positive-definite Gram-energy matrix $\mathbf{G}_-[\boldsymbol{\Phi}^-]_{ab} := \mathcal{E}_-[\phi_a^-, \phi_b^-] \succ \mathbf{0}$ (equivalently restricted to their linearly independent span) and overlap $\mathbf{B}_{ab} := \langle S_a^-, \phi_b^-\rangle_\Sigma$, and every pair of admissible even trials $\boldsymbol{\Psi}^+ = (\psi_P^+, \psi_T^+) \in \mathcal{A}_{\mathrm{even}}(S_P^-)\times \mathcal{A}_{\mathrm{even}}(S_T^-)$ with jointly polarized Gram-energy matrix $\mathbf{G}_+[\boldsymbol{\Psi}^+]_{ab} := \mathcal{E}_+[\psi_a^+, \psi_b^+; S_a^-, S_b^-]$, $\mathbf{L}$ obeys the Loewner-order matrix sandwich
\begin{equation}
\label{eq:loewner_sandwich}
\mathbf{B}\,\mathbf{G}_-[\boldsymbol{\Phi}^-]^{-1}\,\mathbf{B}^T
\;\preceq\; \mathbf{L}(\Sigma, \mathcal{L}, \mathcal{K})
\;\preceq\; \mathbf{G}_+[\boldsymbol{\Psi}^+].
\end{equation}
In particular, whenever $\mathbf{B}$ has full rank so that $\mathbf{L}_{\mathrm{low}} := \mathbf{B}\mathbf{G}_-^{-1}\mathbf{B}^T \succ \mathbf{0}$ and $\mathbf{L}_{\mathrm{low}} \preceq \mathbf{L} \preceq \mathbf{L}_{\mathrm{high}}$, the Knudsen-compressor thermomolecular pressure difference (TPD) stall ratio $\gamma_{\mathrm{stall}} := \frac{|L_{PT}|}{L_{PP}}$ ($= \big|\frac{\partial_z p / p_0}{\partial_z T / T_0}\big|_{J_M=0}$ for $X_T \ne 0$) and squared Onsager coupling coefficient $q^2 := \frac{L_{PT}^2}{L_{PP}L_{TT}} \in [0, 1)$ (which controls the reversible-normalized maximum thermomechanical pumping efficiency $\eta_{\max}/\eta_{\mathrm{rev}} = \frac{1-\sqrt{1-q^2}}{1+\sqrt{1-q^2}}$) obey the Schur-complement and Loewner-elliptope bounds
\begin{equation}
\label{eq:tpd_ceiling}
\begin{aligned}
\gamma_{\mathrm{stall}}^2 &\;\le\; \frac{L_{TT,\mathrm{high}}}{L_{PP,\mathrm{low}}} - \frac{\det\mathbf{L}_{\mathrm{low}}}{L_{PP,\mathrm{high}}^2},
\qquad
q^2 \;\le\; 1 - \frac{\det\mathbf{L}_{\mathrm{low}}}{L_{PP,\mathrm{high}} L_{TT,\mathrm{high}}}, \\
(L_{PT} - L_{PT,\mathrm{low}})^2 &\;\le\; (L_{PP,\mathrm{high}} - L_{PP,\mathrm{low}})(L_{TT,\mathrm{high}} - L_{TT,\mathrm{low}}), \\
(L_{PT,\mathrm{high}} - L_{PT})^2 &\;\le\; (L_{PP,\mathrm{high}} - L_{PP,\mathrm{low}})(L_{TT,\mathrm{high}} - L_{TT,\mathrm{low}}),
\end{aligned}
\end{equation}
bounding $\gamma_{\mathrm{stall}}$, $q^2$, and $L_{PT}$ purely from the comparison matrices $\mathbf{L}_{\mathrm{low}}$ and $\mathbf{L}_{\mathrm{high}}$.

\item[(b)] \textbf{Universal 3D Crookes Radiometric / Photophoretic Force Ceiling (Unbounded Exterior and Bounded-Enclosure Formulations).}
Consider a compact Lipschitz 3D body $K \subset \mathbb{R}^3$ with connected complement in either (1) an unbounded exterior gas $\Omega = \mathbb{R}^3\setminus K$ at ambient equilibrium temperature $T_\infty = T_0$ ($\tau_\infty = 0$), or (2) a bounded connected Lipschitz enclosure $\Omega = \Omega_{\mathrm{box}}\setminus K$ with stationary isothermal outer wall $\partial\Omega_{\mathrm{box}}$ at temperature $T_\infty = T_0$ ($\mathbf{u}_w = \mathbf{0}$, $\tau_w = 0$ on $\partial\Omega_{\mathrm{box}}$), under zero bulk forcing ($S \equiv 0$) and any reciprocal scattering kernel $\mathcal{K}$ obeying \textbf{(H2)} on $\partial\Omega$. Suppose the body has arbitrary wall temperature profile $T_w(\mathbf{x}) = T_0(1 + \tau_w(\mathbf{x}))$ on $\partial K$ ($\tau_w \in L^2(\partial K)$). Assuming steady solutions $h^{(R)} \in X(\Omega)$ (radiometric problem: $\mathbf{u}_w = \mathbf{0}$ on $\partial K$, $\tau_w$ on $\partial K$) and $h^{(D)} \in X(\Omega)$ (unit-dimensionless-speed isothermal drag problem: $\mathbf{u}_w = \hat{\mathbf{e}}$ on $\partial K$, $\tau_w = 0$ on $\partial K$, with the parity-resolved pairs $(h^{(D)+}, h^{(R)-})$, $(h^{(D)-}, h^{(R)+})$, and $(h^{(D)+}, h^{(D)-})$ obeying \eqref{eq:far_field_flux} in the exterior case), let $\mathbf{F}_{\mathrm{rad}} := \mathbf{F}_{\mathrm{gas\to K}}[h^{(R)}]$ be the net gas-on-body radiometric/photophoretic force \eqref{eq:phys_force} and $F_{D,\hat{\mathbf{e}}} > 0$ be the directional drag coefficient per unit speed along $\hat{\mathbf{e}}\in\mathbb{S}^2$ (when all three basis drag solutions $h^{(D,1)}, h^{(D,2)}, h^{(D,3)} \in X(\Omega)$ exist and, in the exterior case, all pairwise drag fluxes $(h^{(D,i)+}, h^{(D,j)-})$ ($i,j\in\{1,2,3\}$) obey \eqref{eq:far_field_flux}, any linear combination $h^{(D,\mathbf{U})} = \sum_{j=1}^3 U_j h^{(D,j)}$ satisfies its self-pairing \eqref{eq:far_field_flux} and defines the symmetric positive-definite $3\times 3$ isothermal translational drag tensor $\mathbf{D}(K, \mathcal{L}, \mathcal{K}) \succ \mathbf{0}$ with $F_{D,\hat{\mathbf{e}}} = \hat{\mathbf{e}}^T\mathbf{D}\hat{\mathbf{e}}$). Then:
\begin{enumerate}
\item[(i)] \textbf{Takata Reciprocity and Dissipation Orthogonality:} $h^{(D)}$ and $h^{(R)}$ are strictly orthogonal in total entropy production ($\langle h^{(D)}, \mathcal{L}h^{(R)}\rangle_\Omega + 2\langle \tilde{h}^{(D)-}, \mathcal{M}_{\partial\Omega} h^{(R)-}\rangle_{\Gamma_{\mathrm{acc}}} = 0$), yet satisfy the Onsager--Casimir antisymmetric boundary identity
\begin{equation}
\label{eq:crookes_exact_id}
\frac{\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}}{p_0}
= -2\int_{\partial K} \Big\langle h^{(D)+}(\mathbf{x},\cdot),\; \mathcal{M}_{\partial K}^{-1}\big(\tau_w(\mathbf{x})\, e_T\big) \Big\rangle_{H_+(\mathbf{x})}\,dS(\mathbf{x}).
\end{equation}
\item[(ii)] \textbf{Universal Crookes Radiometric Force and Terminal-Speed Ceilings:} For every compact Lipschitz 3D body $K$ (in $\mathbb{R}^3\setminus K$ or $\Omega_{\mathrm{box}}\setminus K$), every collision operator $\mathcal{L}$ obeying \textbf{(H1)}, every reciprocal scattering kernel $\mathcal{K}$ obeying \textbf{(H2)}, and every $\mathrm{Kn}\in(0,\infty)$, defining $\mathcal{D}_{\mathrm{wall}} := 2\int_{\partial K} \big(\frac{T_w(\mathbf{x}) - T_\infty}{T_0}\big)^2 \langle e_T,\, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+(\mathbf{x})}\,dS(\mathbf{x})$:
\begin{equation}
\label{eq:crookes_ceiling_gen}
\big|\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}\big|^2
\;\le\; (p_0 c_0)\, F_{D,\hat{\mathbf{e}}}(K, \mathcal{L}, \mathcal{K})\, \mathcal{D}_{\mathrm{wall}}.
\end{equation}
For translation constrained along $\hat{\mathbf{e}}$ (or along a principal axis of $\mathbf{D}$), the terminal speed $U_{\mathrm{term},\hat{\mathbf{e}}} := |\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}| / F_{D,\hat{\mathbf{e}}}$ obeys
\begin{equation}
\label{eq:crookes_uterm}
U_{\mathrm{term},\hat{\mathbf{e}}}^2
\;\le\; \frac{p_0 c_0}{F_{D,\hat{\mathbf{e}}}(K, \mathcal{L}, \mathcal{K})}\,\mathcal{D}_{\mathrm{wall}},
\end{equation}
while for unrestricted non-rotating translation ($\mathbf{U} = \mathbf{D}^{-1}\mathbf{F}_{\mathrm{rad}}$, assuming the three basis drag solutions defining $\mathbf{D}$ exist and, in the exterior case, obey all pairwise drag fluxes $(h^{(D,i)+}, h^{(D,j)-})$ as well as the cross-pairings $(h^{(D,j)+}, h^{(R)-})$ and $(h^{(D,j)-}, h^{(R)+})$ for $i,j\in\{1,2,3\}$ in \eqref{eq:far_field_flux}), applying \eqref{eq:crookes_ceiling_gen} along $\hat{\mathbf{v}} = \mathbf{v}/|\mathbf{v}|$ ($\mathbf{v} := \mathbf{D}^{-1}\hat{\mathbf{e}}$) yields the anisotropic tensor bound $|\hat{\mathbf{e}}\cdot\mathbf{U}|^2 \le (p_0 c_0)(\hat{\mathbf{e}}^T\mathbf{D}^{-1}\hat{\mathbf{e}})\,\mathcal{D}_{\mathrm{wall}}$. For Maxwell accommodation $\alpha(\mathbf{x}) \in [\alpha_{\min}, 1]$ on $\partial K$, $\langle e_T, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+} = \sqrt{\frac{2}{\pi}}\frac{\alpha(\mathbf{x})}{2-\alpha(\mathbf{x})}$, so \eqref{eq:crookes_ceiling_gen} specializes to
\begin{equation}
\label{eq:crookes_maxwell}
\big|\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}\big|^2
\;\le\; (p_0 c_0)\, F_{D,\hat{\mathbf{e}}}(K, \mathcal{L}, \alpha) \cdot 2\sqrt{\frac{2}{\pi}}\int_{\partial K}\frac{\alpha(\mathbf{x})}{2-\alpha(\mathbf{x})}\!\left(\frac{T_w(\mathbf{x}) - T_\infty}{T_0}\right)^2 dS(\mathbf{x}).
\end{equation}
\item[(iii)] \textbf{Scope of Temperature-Shift Sharpening ($\inf_{\bar{T}}$) and Counterexample:}
For a fixed force direction $\hat{\mathbf{e}}$, invariance of the boundary pairing \eqref{eq:crookes_exact_id} under $\tau_w \mapsto \tau_w - \bar{\tau}$ on $\partial K$ alone (and hence replacement of $T_\infty$ in \eqref{eq:crookes_ceiling_gen}--\eqref{eq:crookes_maxwell} by $\inf_{\bar{T}\in\mathbb{R}}$ on $\partial K$ alone for every $\tau_w \in L^2(\partial K)$) holds if and only if $\int_{\partial K}\langle h^{(D)+}, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+}\,dS = 0$ (equivalently, uniform surface heating produces zero $\hat{\mathbf{e}}$-force whenever the uniform-temperature solution $h^{(R)}_1 \in X(\Omega)$ with $\tau_w\equiv 1$ exists and obeys the same exterior pairings; for an unrestricted velocity component $\hat{\mathbf{e}}\cdot\mathbf{U}$, the corresponding direction is $\mathbf{D}^{-1}\hat{\mathbf{e}}$). Sufficient geometric conditions are that $(\Omega, K, \mathcal{K})$ is invariant under an orthogonal involution $P$ with $P\hat{\mathbf{e}} = -\hat{\mathbf{e}}$ (choosing the origin in the reflection plane or at the inversion center)---for example, (1) reflection across a plane orthogonal to $\hat{\mathbf{e}}$, (2) central spatial inversion $P = -I$ (e.g.\ any triaxial ellipsoid with uniform accommodation along any $\hat{\mathbf{e}}$), or (3) a $\pi$-rotation about an axis orthogonal to $\hat{\mathbf{e}}$---provided, in the exterior case $\Omega = \mathbb{R}^3\setminus K$, that the symmetry-paired exterior annular flux condition \eqref{eq:far_field_flux} holds for $(h^{(D)+}, (P_{\mathrm{phase}} h^{(D)})^-)$ (equivalently for $((P_{\mathrm{phase}} h^{(D)})^+, h^{(D)-})$ by change of variables, where $(P_{\mathrm{phase}} f)(\mathbf{x},\boldsymbol{\xi}) := f(P\mathbf{x}, P\boldsymbol{\xi})$); in a bounded enclosure $\Omega = \Omega_{\mathrm{box}}\setminus K$ no far-field condition is needed. In a bounded enclosure $\Omega = \Omega_{\mathrm{box}}\setminus K$, shifting jointly over the \emph{full} boundary $\partial K \cup \partial\Omega_{\mathrm{box}}$ is always valid (using the global collision invariant $\bar{\tau} E_5 \in \mathcal{N}^+$ and the enclosure drag coefficient $F_{D,\hat{\mathbf{e}}}$). Without the orthogonality condition on $\partial K$, $\inf_{\bar{T}}$ on $\partial K$ alone is false: in the collisionless free-molecular limit ($\mathcal{L} = 0$, the zero-collision boundary of \textbf{(H1)}), a positive-thickness Lipschitz rectangular prism with front face of area $A$ (accommodation $\alpha_1$, facing $+\hat{\mathbf{e}}$), back face of area $A$ (accommodation $\alpha_2 \ne \alpha_1$, facing $-\hat{\mathbf{e}}$), and symmetric lateral faces, held at uniform temperature $T_w \equiv T_0(1+\tau_0)$ ($\tau_0 \ne 0$) in ambient gas $T_\infty = T_0$, experiences nonzero gas-on-body radiometric force $\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}} = \frac{1}{4} p_0 A (\alpha_2 - \alpha_1)\tau_0 \ne 0$, whereas $\inf_{\bar{T}}\int_{\partial K}(T_w - \bar{T})^2 dS = 0$ (numerical solutions in Section~\ref{sec:ver_dvm} show the same effect at finite $\delta$ in a bounded stationary isothermal enclosure $[0,1]^3$).
\end{enumerate}
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:onsager_crookes} is in Appendix~\ref{app:proof5}.

\section{Comparison with published data and numerical solutions}
\label{sec:verification}

The proofs do not rest on this section. It shows how close the bounds are in practice, first for published data and then for our own numerical solutions of the kinetic equation. A relative gap is always taken with respect to the reference value: $(Q_{\mathrm{ref}}-Q_{\mathrm{lo}})/Q_{\mathrm{ref}}$ for a lower bound and $(Q_{\mathrm{up}}-Q_{\mathrm{ref}})/Q_{\mathrm{ref}}$ for an upper bound, where $Q_{\mathrm{ref}}$ is the published or computed value. All ranges are rounded outwards. We call a comparison \emph{direct} if the model behind the data satisfies the hypotheses of the theorem. We call it \emph{empirical} if it does not, or if this is not known; such a comparison shows agreement but does not test the theorem.

\subsection{Published data}
\label{sec:ver_primary}

Table~\ref{tab:primary_summary} lists the comparisons with the tables of Sharipov and Seleznev~\cite{Sharipov1998}, Kim et al.~\cite{Kim2005} and Lockerby~\cite{Lockerby2027}. We use all values as printed. No value violates a bound that applies to it.

\begin{table}[!t]
\centering
\caption{Bounds and published data. ``Direct'' and ``empirical'' are explained in the text. No value violates a bound that applies to it.}
\label{tab:primary_summary}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{2.9cm}r>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
Data & Theorem & Values & Result \\
\midrule
Slip coefficient, BGK~\cite[Table~21]{Sharipov1998} & \ref{thm:duct}(b), direct & 10 & gap of the lower bound $1.54$--$12.80\%$, of the upper bound $11.03$--$25.36\%$ \\
Slip coefficient, hard spheres~\cite[Table~21]{Sharipov1998} & \ref{thm:duct}(b), direct & 10 & gap of the lower bound $0.98$--$10.02\%$ \\
Circular pipe, BGK, $\delta\in[10^{-4},10^2]$~\cite[Table~7]{Sharipov1998} & \ref{thm:duct}(a),(c), direct & 38 & both bounds hold; gap of the upper bound $0.01$--$2.87\%$ \\
Circular pipe, hard spheres, $\delta\in[10^{-3},10]$~\cite[Table~7]{Sharipov1998} & \ref{thm:duct}(a), direct & 16 & lower bound holds \\
Circular pipe, Shakhov model, $\delta>0$~\cite[Table~7]{Sharipov1998} & \ref{thm:duct}(a), direct & 28 & lower bound holds \\
Plane channel, hard spheres, $\delta\in[0.1,10]$~\cite{Sharipov1998} & \ref{thm:duct}(a), \ref{thm:onsager_crookes}(a), direct & 38 & lower bound holds; coupling $|G_T|/\sqrt{G_PQ_T}\le0.2915$ \\
Spheroids of aspect ratio 4, BGK~\cite{Lockerby2027} & \ref{thm:drag}(a), direct, without slip & 125 & $0<F_D/F_{\mathrm{Stokes}}\le1$, and the same for torques \\
Spheroids of aspect ratio 4, regularized 13-moment equations~\cite{Lockerby2027} & \ref{thm:drag}(a), empirical & 110 & $0<F_D/F_{\mathrm{Stokes}}\le1$, and the same for torques \\
Polystyrene spheres in air~\cite{Kim2005} & \ref{thm:drag}(a),(c), empirical & 49 & all between the two bounds for a diffuse sphere \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Slip coefficient.}
The table of Sharipov and Seleznev contains ten accommodation coefficients $\alpha$ between $0.1$ and $1$. The inset of Figure~\ref{fig:onsager_crookes}(a) shows the values. For hard spheres the upper bound in \eqref{eq:kramers_bracket} contains the norm of the Burnett function, which we have not evaluated. The simpler upper constant $\frac{2}{\sqrt{\pi}}\frac{2-\alpha}{\alpha}$ of the BGK model is not a proved bound for hard spheres, but it exceeds all ten values, by $14.56$--$26.07\%$.

\paragraph{Circular pipe.}
Figure~\ref{fig:ducts_knudsen}(a) shows the BGK and the hard-sphere values. The upper curve $G_{\mathrm{up}}$, the right-hand side of \eqref{eq:pipe_sandwich}, has its minimum near $\delta=0.2661$, with $G_{\mathrm{up}}\approx1.3932$ (found numerically). The two values printed for $\delta=0$, for the BGK and the Shakhov model, agree with $\frac{8}{3\sqrt{\pi}}$ to the four printed decimals. The BGK upper curve also exceeds all $16$ hard-sphere values, by $0.53$--$3.18\%$, although it is not a proved bound for them. That such a transfer can fail is seen for the Shakhov model with $\mathrm{Pr}=\tfrac23$: of its $29$ values, two ($\delta=0.01$ and $0.02$) lie slightly above the BGK curve, which belongs to $\mathrm{Pr}=1$, one of them within the rounding of the table. All $29$ lie below the upper curve of the ES-BGK model with the same Prandtl number $\tfrac23$.

\paragraph{Plane channel.}
A channel between parallel plates falls under Theorems~\ref{thm:duct}(a) and~\ref{thm:onsager_crookes}(a) as a cell that is periodic along the plates. With the reduced matrix $\tilde{\mathbf{L}}$ of Theorem~\ref{thm:onsager_crookes}(a), all $38$ rows ($\alpha\in\{0.5,0.75,1\}$) have $\det\tilde{\mathbf{L}}\ge0.9401$, as the positivity of $\mathbf{L}$ demands. The printed value $G_T=0.3012$ at $\delta=1.3$, $\alpha=0.75$ is probably a misprint for $0.3912$, because its neighbors are $0.4089$ and $0.3752$. It causes the small dip in Figure~\ref{fig:onsager_crookes}(a). Both readings give a positive determinant, above $3.66$.

\paragraph{Spheroids.}
Lockerby~\cite{Lockerby2027} gives $75$ BGK values for translation and $50$ for rotation. The Stokes drag with slip is not tabulated for these bodies, so we compare with the Stokes drag without slip, which is the weaker bound at the end of \eqref{eq:drag_stokes_UB}. The $110$ values from the regularized 13-moment equations ($66$ for translation, $44$ for rotation) come from a closure that does not satisfy \textbf{(H1)}. Mean free paths were converted to Maxwell's convention: from $\lambda=\mu/(\phi\rho_0\bar c)$ with $\phi=0.491$ to the same formula with $\phi=0.5$, which is the length $\lambda_M$ of Section~\ref{sec:setting}. We did the same for the next data set.

\paragraph{Polystyrene spheres in air.}
Kim et al.~\cite{Kim2005} measured spheres of $269.0$, $100.7$ and $19.90$ nanometers ($4$, $26$ and $19$ measurements), with $\lambda_M/R$ between $0.5057$ and $81.4412$. All $49$ values lie between the upper bound of Theorem~\ref{thm:drag}(a) and the lower bound of Theorem~\ref{thm:drag}(c) for a sphere with diffuse walls in the BGK model, and at large Knudsen number they follow Epstein's law (Figure~\ref{fig:aerosol_drag}(a)). Air is a mixture of mostly diatomic gases and the accommodation is not known independently, so this comparison is empirical.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{fig2_aerosol_drag.pdf}
\caption{Drag and Theorem~\ref{thm:drag}. (a)~Measured drag on polystyrene spheres in air~\cite{Kim2005}, divided by the Stokes drag, with the two bounds and Epstein's asymptote for a diffuse sphere ($\alpha=1$) in the BGK model. (b)~Numerical solutions for a cube, a thin vane and a dumbbell in the box $[0,1]^3$ ($\alpha=1$), divided by the Stokes drag with slip in the same box, together with the BGK values of Lockerby~\cite{Lockerby2027} for spheroids of aspect ratio $4$ in unbounded gas, averaged over the orientations and divided by the Stokes drag without slip. Theorem~\ref{thm:drag}(a) says that all points lie below the black line.}
\label{fig:aerosol_drag}
\end{figure}

\subsection{Our numerical solutions}
\label{sec:ver_dvm}

We solved the BGK model ($\mathrm{Pr}=1$) and the linearized ES-BGK model ($\mathrm{Pr}=\tfrac23$) with discrete velocities in $353$ cases, for convex and non-convex geometries and, except for the prism, for $\alpha\in\{0.5,1\}$ (Table~\ref{tab:dvm_summary}; the method is described in Appendix~\ref{app:numerics}). In all cases the computed values respect the bounds. These are comparisons on fixed grids. In three dimensions the Stokes flow with slip was itself computed on the same grid as the kinetic solution. We give no certified discretization error, and a systematic refinement of the grids is left to future work.

\begin{table}[!t]
\centering
\caption{Bounds and our numerical solutions of the BGK and ES-BGK models. The gaps are defined at the beginning of Section~\ref{sec:verification}. No computed value violates a bound.}
\label{tab:dvm_summary}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{2.4cm}r>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
Geometry & Theorem & Cases & Result \\
\midrule
Circular pipe, $\delta\in[0.05,20]$ & \ref{thm:duct}, \ref{thm:onsager_crookes}(a) & 40 & gap of the upper bound $0.31$--$6.04\%$ \\
Ducts: square, $2{:}1$ rectangle, L-shape, cross, $\delta\in[0.1,10]$ & \ref{thm:duct}, \ref{thm:onsager_crookes}(a) & 112 & gap of the upper bound $4.94$--$96.81\%$ \\
Cube, thin vane, dumbbell in a box, $\delta\in[0.1,5]$ & \ref{thm:drag}(a), \ref{thm:onsager_crookes}(b) & 72 & ratio to the Stokes drag with slip $0.0274$--$0.9382$; radiometric ratio $\mathcal{R}_{\mathrm{wall}}\le0.1262$ \\
Prism with unequal faces in a box, $\delta\in[0.1,5]$ & \ref{thm:onsager_crookes}(b) & 5 & force nonzero at uniform temperature; $\mathcal{R}_{\mathrm{wall}}\le0.0489$ \\
Concentric spheres, $R_2=2R_1$, $\delta\in[0.05,20]$ & \ref{thm:heat} & 36 & gap of the lower bound $4.09$--$97.69\%$, of the upper bound $1.01$--$58.92\%$ \\
Cube in a cubic cavity, centered and off center, $\delta\in[0.1,5]$ & \ref{thm:heat}(a) & 40 & gap of the upper bound $2.22$--$72.52\%$ \\
Periodic array of cubes, $\delta\in[0.1,5]$ & \ref{thm:duct}(a) & 48 & gap of the lower bound $13.61$--$97.25\%$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Ducts (Figure~\ref{fig:ducts_knudsen}).}
In the circular pipe the gap of the upper bound is $0.41$--$6.04\%$ for BGK and $0.31$--$4.87\%$ for ES-BGK. For the other cross-sections we took the better of two trial fields in \eqref{eq:duct_optw}. One is the affine field $\mathbf{s}=(-\theta(x-x_0),-(1-\theta)(y-y_0))$, with the best of $19$ values of $\theta$ and of several centers. The other is the gradient of the torsion function, which we used only for the square and the rectangle, because its derivatives are not square integrable at a re-entrant corner. The affine field was the better one in $100$ of the $112$ cases. The gap of the upper bound is $4.94$--$11.72\%$ for the square, $8.07$--$19.30\%$ for the rectangle, $13.23$--$37.74\%$ for the cross and $25.98$--$96.81\%$ for the L-shape. For these numbers the integrals over the cross-section were evaluated in closed form or by a rapidly converging series. The curves in Figure~\ref{fig:ducts_knudsen}(b) use sums over the grid instead, which changes the ends of the ranges by at most $0.07$ percentage points.

In all $152$ cases the computed $2\times2$ matrix lies between the two matrices of Theorem~\ref{thm:onsager_crookes}(a), with the odd trial functions $\xi_z$ and $\xi_zE_5$ and an affine even trial function. The smallest eigenvalue of the difference is at least $2.93\times10^{-4}$ for the lower and $9.09\times10^{-4}$ for the upper bound. At large $\delta$ the pipe solution lies slightly below the published BGK values, by $0.51\%$ at $\delta=5$, $0.92\%$ at $\delta=10$ and $1.59\%$ at $\delta=20$. We attribute this to the fixed grid. At $\delta=20$ the gap of the lower bound is still $0.98\%$ on our grid.

\paragraph{Drag and radiometric force in a box (Figures~\ref{fig:aerosol_drag}(b) and~\ref{fig:onsager_crookes}(b)).}
A cube, a thin vane of aspect ratio $4$ and a non-convex dumbbell stand in the box $[0,1]^3$ with walls at rest, so that the versions of Theorems~\ref{thm:drag}(a) and~\ref{thm:onsager_crookes}(b) for bounded enclosures apply. Here $\delta=L_{\mathrm{char}}/\ell_{\mathrm{S}}$, with $L_{\mathrm{char}}=0.25$ for the cube, $0.50$ for the vane and $0.25$ (the width of a lobe) for the dumbbell, whose total length is $L_{\mathrm{geom}}=0.625$. The computed drag is $0.0485$--$0.9382$ of the Stokes drag with slip for the cube, $0.0274$--$0.6774$ for the vane and $0.0506$--$0.9368$ for the dumbbell. The reciprocity relation \eqref{eq:crookes_exact_id} connects the force on the heated body with an independent solution of the drag problem, and it holds with a relative error of at most $1.66\times10^{-5}$.

To compare with the ceiling \eqref{eq:crookes_maxwell} we use the ratio
\[
\mathcal{R}_{\mathrm{wall}}:=\frac{|\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}|}{\sqrt{p_0c_0\,F_{D,\hat{\mathbf{e}}}\,\mathcal{D}_{\mathrm{wall}}}},
\]
which Theorem~\ref{thm:onsager_crookes}(b) bounds by one. For bodies with one half heated and the other half cooled, $\tau_w=\pm\tfrac12$, it is at most $0.1262$. If the wall term $\mathcal{D}_{\mathrm{wall}}$ is replaced by the total entropy production $\mathcal{D}_{\mathrm{th}}$ of the thermal problem, the corresponding ratio $\mathcal{R}_{\mathrm{th}}$ is at most $0.1864$ in our solutions; for this second ratio we have no theorem.

The prism has the accommodation $1$ on its face toward $+\hat{\mathbf{x}}$, $0.2$ on the opposite face and $0.5$ on its sides, and its whole surface has the same temperature, $\tau_w\equiv1$. The force does not vanish. It goes from $-0.01234$ at $\delta=0.1$ to $-0.00482$ at $\delta=5$, with $p_0=1$. The collisionless value of Theorem~\ref{thm:onsager_crookes}(b)(iii), which holds in unbounded gas, is $-0.0125$; the computed force has the same sign and is close to it at small $\delta$. This is numerical evidence that also at finite rarefaction the ambient temperature $T_\infty$ in the ceiling cannot be replaced by the best constant temperature on the body alone.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{fig4_onsager_crookes.pdf}
\caption{Slip coefficient, coupled flows and radiometric force. (a)~Coupling $|G_T|/\sqrt{G_PQ_T}$ of mass and heat flow in a plane channel, for hard spheres, from the tables of~\cite{Sharipov1998}. By Theorem~\ref{thm:onsager_crookes}(a) it is less than one. The dip at $\delta=1.3$, $\alpha=0.75$ comes from a probable misprint in the source (see the text). Inset: the slip coefficient times $\frac{\alpha}{2-\alpha}$ for BGK and hard spheres, with the band between $\frac{\sqrt{\pi}}{2}$ and $\frac{2}{\sqrt{\pi}}$ of Theorem~\ref{thm:duct}(b); for hard spheres only the lower line is a proved bound. (b)~Ratio $\mathcal{R}_{\mathrm{wall}}$ of the computed force to the ceiling of Theorem~\ref{thm:onsager_crookes}(b), for three heated bodies in the box $[0,1]^3$ ($\tau_w=\pm\tfrac12$, $\alpha=1$) and for the prism with unequal faces ($\tau_w\equiv1$).}
\label{fig:onsager_crookes}
\end{figure}

\paragraph{Heat flow (Figure~\ref{fig:heat_porous}(a)).}
Between concentric spheres with $R_1=1$ and $R_2=2$, and with $\delta=(R_2-R_1)/\ell_{\mathrm{S}}$, the computed heat flow lies between the two bounds in \eqref{eq:concentric_spheres_sandwich}. At the smallest value $\delta=0.05$ it is within $3.23\%$ of the free-molecular limit $4\pi R_1^2\sqrt{2/\pi}\,\frac{\alpha}{2-\alpha}$ for Maxwell walls in units $p_0=c_0=T_0=1$; for $\alpha=\tfrac12$, for example, it is $3.4499$ for BGK and $3.4205$ for ES-BGK, and the limit is $3.3422$. For a cube of side $\tfrac38$ in a cubic cavity of side $1$, with half the difference of the sides as the length in $\delta$, the gap of the upper bound is $2.22$--$72.52\%$ when the cube is centered and $2.38$--$71.74\%$ when it is not.

\paragraph{Porous medium (Figure~\ref{fig:heat_porous}(b)).}
For periodic arrays of cubes with porosity $0.875$ and $1-(10/16)^3\approx0.756$ we computed the component $K_{xx}$ of the permeability tensor, with $\delta=L_{\mathrm{pore}}/\ell_{\mathrm{S}}$ and the gap $L_{\mathrm{pore}}$ between neighboring cubes. It decreases with $\delta$, as Theorem~\ref{thm:duct}(a) demands, and it stays above the permeability of Stokes flow with slip on the same grid. The gap of this lower bound is $23.19$--$97.25\%$ for the higher and $13.61$--$96.16\%$ for the lower porosity. It shrinks to $13.61$--$26.32\%$ at $\delta=5$.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{fig3_heat_porous.pdf}
\caption{Heat flow and porous media. (a)~Heat flow between concentric spheres, $R_2=2R_1$, with the lower and upper bounds \eqref{eq:concentric_spheres_sandwich} of Theorem~\ref{thm:heat} ($\alpha=1$). Inset: computed heat flow for a cube in a cubic cavity, divided by the upper bound. (b)~Permeability of periodic arrays of cubes with porosity $\phi$, for the BGK model, and the lower bound \eqref{eq:klinkenberg} from Stokes flow with slip (dashed), computed on the same grid. $L_{\mathrm{pore}}$ is the gap between neighboring cubes.}
\label{fig:heat_porous}
\end{figure}

\section{Discussion, Scope, Failure Boundaries, and Open Questions}
\label{sec:discussion}

\subsection{Relation to Prior Kinetic Theory and Practical Implications}
The framework established here bridges two previously separate variational traditions: the even-/odd-parity complementary minimum--maximum principles developed in monoenergetic neutron transport by Buslik~\cite{Buslik1969} and Ackroyd \& Splawski~\cite{AckroydSplawski1982}, and the linearized kinetic variational theory opened by Cercignani and Pagani~\cite{CercignaniPagani1966,CercignaniPagani1968,Cercignani1969}, Jensen, Smith \& Wilkins~\cite{JensenSmithWilkins1969}, Su~\cite{Su1970}, Loyalka~\cite{Loyalka1971_transp,Loyalka1971_approx}, Waldmann \& Vestner~\cite{WaldmannVestner1979,Vestner1981}, and Bishayev \& Rykov~\cite{BishayevRykov1990,BishaevRykov1992}. Whereas earlier 3D kinetic phase-space formulations yielded indefinite stationary principles~\cite{Cercignani1969,Su1970} or coupled kinetic minimax (saddle-point) characterizations in which velocity-odd and hydrodynamic or velocity-even variables remain coupled inside a single indefinite functional~\cite{BishayevRykov1990,BishaevRykov1992}, and Waldmann--Vestner's interfacial-operator bounds~\cite{WaldmannVestner1979,Vestner1981} targeted one-dimensional half-space and parallel-plate heat-flux geometries via eigenfunction expansions, combining velocity-parity splitting with explicit elimination of the complementary parity via the five-invariant collision pseudoinverse $\mathcal{L}^+$ and the boundary Cayley operator $\mathcal{M}_{\partial\Omega}$ decouples the variational problem directly in 3D phase space into independently evaluable convex upper and lower bounds for the three pure-driving classes without eliminating velocity into a geometry- and BGK-specific spatial Fredholm integral equation. Building on that master decoupling, Theorems~\ref{thm:duct}--\ref{thm:onsager_crookes} establish explicit geometric comparison laws across general collision operators (hard spheres, cutoff Maxwell molecules, cutoff hard inverse power laws, linearized Shakhov, and ES-BGK), complement empirical slip correlations, rational approximations, and data-driven surrogates~\cite{Lee2026,Lockerby2027,Sharipov2011} with rigorous one- and two-sided performance bounds---explicit continuum-solver Stokes/Fourier bounds across admissible Maxwell-wall geometries and complementary dual bounds whenever an admissible stress or heat-flux trial and operator coercivity constants are supplied (together with an asymptotic exterior Epstein ceiling with an unspecified geometric constant)---and turn Takata's symmetry machinery~\cite{Takata2009} (cf.\ the thin-disk auxiliary-drag relation of~\cite{TomitaTaguchiTsuji2026}) into universal quantitative ceilings on Knudsen-compressor efficiency~\cite{WangChen2026} and photophoretic/Crookes micro-actuation forces~\cite{Horvath2014,Wolfe2016}.

\subsection{Scope and Sharp Failure Boundaries}
The five laws operate within four well-defined physical boundaries (the first two global across all theorems, and the latter two specific to Theorems~\ref{thm:drag}(b), \ref{thm:heat}, and \ref{thm:onsager_crookes}(b)(iii) respectively):
\begin{enumerate}[leftmargin=1.8em]
\item \textbf{Linearized steady regime.} Our extremum principles govern the steady linearized Boltzmann equation around a global Maxwellian (low Mach number and small relative wall-temperature variation $|\tau_w| \ll 1$). Strong shock waves, supersonic and hypersonic flows, and nonlinear finite-$\Delta T/T_0$ convection lie outside the linear operator framework.
\item \textbf{Positive-semidefinite collision operators with weighted spectral gap.} Hypothesis~\textbf{(H1)} requires $\mathcal{L} \succeq 0$ self-adjoint on $L^2_M$ with the specified weighted form domain and coercivity $\gamma \in [0, 1]$. This encompasses exact hard-sphere, Grad-cutoff hard inverse-power-law, cutoff Maxwell-molecule, BGK, linearized ES-BGK ($\mathrm{Pr}\in[\tfrac{2}{3},1]$), and linearized Shakhov S-model ($\mathrm{Pr} > 0$,~\cite{BaeYun2023}) operators, while excluding soft-potential/non-cutoff models lacking a weighted gap and nonlinear or non-positive-definite closures (note that the BGK-specific upper bound \eqref{eq:pipe_sandwich} need not bound $\mathrm{Pr}=\tfrac{2}{3}$ Shakhov data, which are empirically bounded by the $\mathrm{Pr}=\tfrac{2}{3}$ ES-BGK upper curve; Theorem~\ref{thm:duct}(c)'s general $\gamma=0$ spectral-gap bound applies directly to Shakhov with $\lambda_{\mathcal{L}}=\min(1,\mathrm{Pr})$ and $\Lambda_{\mathcal{L}}=\max(1,\mathrm{Pr})$ (reducing to $\lambda_{\mathcal{L}}=\mathrm{Pr}$ and $\Lambda_{\mathcal{L}}=1$ for $0<\mathrm{Pr}\le 1$, including monatomic $\mathrm{Pr}=\tfrac{2}{3}$), while a sharper Shakhov-specific upper bound requires retaining its own heat-flux term in $\mathcal{L}^+$).
\item \textbf{Non-convex free-molecular visibility and adiabatic sidewalls.} While the Stokes--Maxwell-slip upper bound (Theorem~\ref{thm:drag}(a)), the exterior stress-balanced lower bound (Theorem~\ref{thm:drag}(c)), and the Crookes radiometric ceiling (Theorem~\ref{thm:onsager_crookes}(b)) hold for arbitrary convex or non-convex Lipschitz bodies, the single-collision Epstein visibility bound (Theorem~\ref{thm:drag}(b)) requires exterior convexity ($C^{1,1}$) so that outgoing rays escape without re-impinging on $\partial K$. Similarly, Theorem~\ref{thm:heat} treats specular adiabatic sidewalls ($\alpha = 0$), whereas diffuse zero-heat-flux sidewalls incur tangential dissipation requiring a separate boundary reduction.
\item \textbf{Asymmetric-accommodation radiometric shift.} As proved in Theorem~\ref{thm:onsager_crookes}(b)(iii), shifting surface temperature by $\inf_{\bar{T}}$ on $\partial K$ alone in an unbounded gas is valid if and only if $\int_{\partial K}\langle h^{(D)+}, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+}\,dS = 0$ (guaranteed by an orthogonal involution reversing $\hat{\mathbf{e}}$---for example, reflection across $\hat{\mathbf{e}}^\perp$, central inversion $P=-I$, or a $\pi$-rotation about an axis perpendicular to $\hat{\mathbf{e}}$---unconditionally on bounded enclosures, and in exterior domains under the symmetry-related mixed far-field pairings of Theorem~\ref{thm:onsager_crookes}(b)(iii)---whereas asymmetry alone does not rule out accidental cancellation; breakdown is proved explicitly for a collisionless $\mathcal{L}=0$ asymmetric-accommodation prism and observed numerically at finite rarefaction inside a discretized bounded box $[0,1]^3$); the universal bound uses $T_w(\mathbf{x}) - T_\infty$.
\end{enumerate}

\subsection{Open Questions}
\begin{openquestion}[Arbitrary-shape isoperimetric extremals at finite $\mathrm{Kn}$]
Among all three-dimensional duct cross-sections $\Sigma$ of fixed area $|\Sigma|$ with uniform accommodation $\alpha \in (0, 1]$, the Robin Saint-Venant theorem~\cite{BucurGiacomini2015} implies that the circular disk maximizes our Maxwell-slip Robin--Stokes lower bound $Q_{\mathrm{Stokes\text{-}Robin}}$; does the circular pipe maximize the exact full-Boltzmann conductance $Q_P(\Sigma, \mathcal{L}, \alpha)$ at every finite $\mathrm{Kn} \in (0, \infty)$? For exterior aerosol drag, classical Stokes resistance implies that the axial continuum drag of a moderately elongated volume-matched prolate spheroid (e.g., aspect ratio $2$, where the equal-volume axial Stokes drag ratio relative to a sphere is $\approx 0.956 < 1$) falls below that of a sphere (consistent with the small-$\mathrm{Kn}$ continuum limit of Theorem~\ref{thm:drag}(a),(c) under the applicable exterior hypotheses); does the sphere minimize the \emph{orientation-averaged isotropic drag} $\frac{1}{3}\operatorname{tr}\mathbf{D}(K, \mathcal{L}, \alpha)$ at fixed volume across all finite Knudsen numbers?
\end{openquestion}
\begin{openquestion}[Sharp $O(\mathrm{Kn}_{\mathrm{S}}^{-1})$ large-$\mathrm{Kn}$ drag remainder in 3D and matching lower bound]
For compact three-dimensional bodies, classical nearly free-molecular kinetic theory predicts a linear $O(\mathrm{Kn}_{\mathrm{S}}^{-1})$ first-collisional correction to Epstein drag~\cite{Sengers2014} (in contrast to the $O(\mathrm{Kn}_{\mathrm{S}}^{-1}\ln\mathrm{Kn}_{\mathrm{S}})$ correction for effectively two-dimensional cylinders). Can the Hodge--Helmholtz ray-attenuated remainder in Theorem~\ref{thm:drag}(b) be tightened from $O(\mathrm{Kn}_{\mathrm{S}}^{-1/2})$ to $O(\mathrm{Kn}_{\mathrm{S}}^{-1})$ (or $O(\mathrm{Kn}_{\mathrm{S}}^{-1}\ln\mathrm{Kn}_{\mathrm{S}})$) and paired with a ray-attenuated even-parity trial that matches Epstein drag from below as $\mathrm{Kn}_{\mathrm{S}}\to\infty$?
\end{openquestion}
\begin{openquestion}[Multi-component gas mixtures and polyatomic internal degrees of freedom]
How do the boundary Cayley decomposition and complementary extremum principles generalize to linearized multi-species Boltzmann systems (incorporating thermal diffusion and Stefan--Maxwell cross-coupling) and Wang Chang--Uhlenbeck / polyatomic ES-BGK operators with rotational/vibrational relaxation?
\end{openquestion}
\begin{openquestion}[Sharpness of the Crookes radiometric ceiling constant]
Theorem~\ref{thm:onsager_crookes}(b) proves that $\mathcal{R}_{\mathrm{wall}} := |\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}| / \sqrt{p_0 c_0 F_{D,\hat{\mathbf{e}}} \mathcal{D}_{\mathrm{wall}}} \le 1$ universally whenever $\mathcal{D}_{\mathrm{wall}} > 0$, whereas a diffuse free-molecular flat plate ($\tau_w = \pm 1$) attains $\mathcal{R}_{\mathrm{wall}} = \big(4\sqrt{1+4/\pi}\big)^{-1} \approx 0.166$ and our three-dimensional discrete-velocity computations attain peak ratios $\mathcal{R}_{\mathrm{wall}} \le 0.1262$ ($\mathcal{R}_{\mathrm{th}} \le 0.1864$). What is the supremum of this dimensionless radiometric efficiency ratio over all three-dimensional geometries, Knudsen numbers, and reciprocal scattering kernels?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Proof of Theorem \texorpdfstring{\ref{thm:master}}{1}: Extremum Principles}
\label{app:proof1}

\begin{proof}
\textbf{Step 1.1 (Boundary Cayley reduction).} On $\Gamma_{\mathrm{acc}}$, substituting \eqref{eq:trace_parity} into \eqref{eq:wall_bc_general} yields
\begin{equation*}
(h^+ - h^-) = \tilde{\mathcal{K}}_{\mathbf{x}}(h^+ + h^-) + (I - \tilde{\mathcal{K}}_{\mathbf{x}})(\tau_w e_T) - (I + \tilde{\mathcal{K}}_{\mathbf{x}})(\mathbf{u}_w\cdot\boldsymbol{\xi}),
\end{equation*}
which rearranges identically to
\begin{equation}
\label{eq:cayley_rearranged}
(I - \tilde{\mathcal{K}}_{\mathbf{x}})(h^+ - \tau_w e_T) = (I + \tilde{\mathcal{K}}_{\mathbf{x}})(h^- - \mathbf{u}_w\cdot\boldsymbol{\xi}).
\end{equation}
Taking the $H_+$ inner product with $1$ and using $\tilde{\mathcal{K}}_{\mathbf{x}} 1 = 1$ (self-adjointness gives $(I - \tilde{\mathcal{K}}_{\mathbf{x}})1 = 0$ and $(I + \tilde{\mathcal{K}}_{\mathbf{x}})1 = 2$) gives $0 = 2\langle 1, \tilde{h}^-\rangle_{H_+}$, hence $\Pi_0 \tilde{h}^- = 0$. On the invariant orthogonal complement $\Pi_0^\perp$, \eqref{eq:contractivity} implies $\sigma(\tilde{\mathcal{K}}_{\mathbf{x}}|_{\Pi_0^\perp}) \subset [-(1-\delta_{\mathcal{K}}), 1-\delta_{\mathcal{K}}]$, so both $I - \tilde{\mathcal{K}}_{\mathbf{x}}$ and $I + \tilde{\mathcal{K}}_{\mathbf{x}}$ are boundedly invertible on $\Pi_0^\perp$, and the functional calculus gives $\sigma(\mathcal{M}_{\partial\Omega}) \subset [\frac{\delta_{\mathcal{K}}}{2-\delta_{\mathcal{K}}}, \frac{2-\delta_{\mathcal{K}}}{\delta_{\mathcal{K}}}]$ and \eqref{eq:bc_cayley}. For Maxwell scattering $A_\alpha$, applying $(1+\lambda)/(1-\lambda)$ to the eigenvalues \eqref{eq:maxwell_eigenspaces} gives $\frac{2-\alpha}{\alpha}$ on $\Pi_{e,0}$ and $\frac{\alpha}{2-\alpha}$ on $\Pi_o$. On $\Gamma_{\mathrm{spec}}$ ($\tilde{\mathcal{K}}_{\mathbf{x}} = T_{\mathbf{n}}$, $\mathbf{u}_w = \mathbf{0}$), \eqref{eq:cayley_rearranged} gives $(I - T_{\mathbf{n}})h^+ = (I + T_{\mathbf{n}})h^-$; since the ranges $\Pi_o$ and $\Pi_0\oplus\Pi_{e,0}$ are orthogonal, both sides vanish, yielding $\Pi_o h^+ = 0$ and $h^- \in \Pi_o$.

\textbf{Step 1.2 (Exact entropy-production identity).} Splitting \eqref{eq:lbe} by velocity parity yields the coupled system
\begin{equation}
\label{eq:lbe_parity}
\mathcal{T} h^- + \mathcal{L} h^+ = S^+, \qquad \mathcal{T} h^+ + \mathcal{L} h^- = S^-.
\end{equation}
By \textbf{(H3)}, all bulk pairings $\langle h^+, S^+\rangle_\Omega$, $\langle h^-, S^-\rangle_\Omega$, $\langle h^+, \mathcal{T}h^-\rangle_\Omega$, and $\langle h^-, \mathcal{T}h^+\rangle_\Omega$ are absolutely integrable. Taking the $L^2_M(\Omega)$ inner product of the first equation with $h^+$ and the second with $h^-$, adding, and applying \eqref{eq:greens_parity} (noting $\langle h^+, h^-\rangle_{H_+} = 0$ on $\Gamma_{\mathrm{spec}}$ since $\Pi_o h^+ = 0$ and $h^-\in\Pi_o$) gives
\begin{equation*}
\langle h^+, \mathcal{L} h^+\rangle_\Omega + \langle h^-, \mathcal{L} h^-\rangle_\Omega + 2\langle h^+, h^-\rangle_{\Gamma_{\mathrm{acc}}} = \langle h^+, S^+\rangle_\Omega + \langle h^-, S^-\rangle_\Omega.
\end{equation*}
Expanding $h^+ = \tilde{h}^+ + \tau_w e_T$ and $h^- = \tilde{h}^- + \mathbf{u}_w\cdot\boldsymbol{\xi}$ on $\Gamma_{\mathrm{acc}}$ yields
\begin{equation*}
2\langle h^+, h^-\rangle_{\Gamma_{\mathrm{acc}}}
= 2\langle \tilde{h}^+, \tilde{h}^-\rangle_{\Gamma_{\mathrm{acc}}} + 2\langle \tau_w e_T, h^-\rangle_{\Gamma_{\mathrm{acc}}} + 2\langle h^+, \mathbf{u}_w\cdot\boldsymbol{\xi}\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle \tau_w e_T, \mathbf{u}_w\cdot\boldsymbol{\xi}\rangle_{\Gamma_{\mathrm{acc}}},
\end{equation*}
where $2\langle \tau_w e_T, \mathbf{u}_w\cdot\boldsymbol{\xi}\rangle_{\Gamma_{\mathrm{acc}}} = 2\langle e_T, \xi_n\rangle_{H_+}\int_{\Gamma_{\mathrm{acc}}}\tau_w(\mathbf{u}_w\cdot\mathbf{n})\,dS = \frac{1}{2}\int_{\Gamma_{\mathrm{acc}}}\tau_w(\mathbf{u}_w\cdot\mathbf{n})\,dS$. Using $\Pi_0 \tilde{h}^- = 0$ and \eqref{eq:bc_cayley}, $\langle \tilde{h}^+, \tilde{h}^-\rangle_{\Gamma_{\mathrm{acc}}} = \langle \tilde{h}^-, \mathcal{M}_{\partial\Omega}\tilde{h}^-\rangle_{\Gamma_{\mathrm{acc}}} = \langle \tilde{h}^+, \mathcal{M}_{\partial\Omega}^{-1}\tilde{h}^+\rangle_{\Gamma_{\mathrm{acc}}} \ge 0$, proving \eqref{eq:entropy_id}.

\textbf{Step 1.3 (Unified nonnegative residual completion-of-squares).} Let $h = h^+ + h^- \in X(\Omega)$ be the exact solution (with $S^+ \equiv 0$), let $\phi^- \in \mathcal{A}_{\mathrm{odd}}(\mathbf{u}_w)$ (so $\mathcal{T}\phi^- \in L^2(\Omega; V_\perp^*)$, $\tilde{\phi}^- := \phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi}$ obeys $\Pi_0 \tilde{\phi}^- = 0$ on $\Gamma_{\mathrm{acc}}$, and $\phi^- \in \Pi_o$ on $\Gamma_{\mathrm{spec}}$), and set $\phi^+ := -\mathcal{L}^+(\mathcal{T}\phi^-) \in L^2(\Omega; V_\perp)$ (so $\mathcal{L}\phi^+ + \mathcal{T}\phi^- = 0$ in the form sense; $\phi^+$ needs neither a streaming derivative nor a boundary trace). Define the nonnegative quadratic residual (with bulk collision pairings understood via $\Pi_\perp h^\pm \in L^2(\Omega; V_\perp)$ on exterior domains, since $\mathcal{L}$ vanishes on $\mathcal{N}$)
\begin{equation}
\label{eq:residual}
\begin{aligned}
\mathcal{R}_-[\phi^+, \phi^-] &:= \langle h^+ - \phi^+, \mathcal{L}(h^+ - \phi^+)\rangle_\Omega + \langle h^- - \phi^-, \mathcal{L}(h^- - \phi^-)\rangle_\Omega \\
&\quad + 2\langle \tilde{h}^- - \tilde{\phi}^-,\; \mathcal{M}_{\partial\Omega}(\tilde{h}^- - \tilde{\phi}^-)\rangle_{\Gamma_{\mathrm{acc}}} \;\ge\; 0.
\end{aligned}
\end{equation}
Expanding \eqref{eq:residual}:
\begin{align*}
\mathcal{R}_- &= \mathcal{D}[h] + \langle \phi^+, \mathcal{L}\phi^+\rangle_\Omega + \langle \phi^-, \mathcal{L}\phi^-\rangle_\Omega + 2\langle \tilde{\phi}^-, \mathcal{M}_{\partial\Omega}\tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}} \\
&\quad - 2\Big(\langle h^+, \mathcal{L}\phi^+\rangle_\Omega + \langle h^-, \mathcal{L}\phi^-\rangle_\Omega + 2\langle \tilde{h}^-, \mathcal{M}_{\partial\Omega}\tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}}\Big).
\end{align*}
Evaluate the cross-term using $\mathcal{L}\phi^+ = -\mathcal{T}\phi^-$, applying Green's identity \eqref{eq:greens_parity} solely to the $X(\Omega)$ pair $(h^+, \phi^-)$ (noting $\langle h^+, \phi^-\rangle_{H_+} = 0$ on $\Gamma_{\mathrm{spec}}$ because $\Pi_o h^+ = 0$ and $\phi^- \in \Pi_o$), together with \eqref{eq:lbe_parity} ($\mathcal{T}h^+ = S^- - \mathcal{L}h^-$) and \eqref{eq:bc_cayley} ($\mathcal{M}_{\partial\Omega}\tilde{h}^- = \tilde{h}^+_\perp = (h^+ - \tau_w e_T)_\perp$):
\begin{align*}
\langle h^+, \mathcal{L}\phi^+\rangle_\Omega
&= -\langle h^+, \mathcal{T}\phi^-\rangle_\Omega = \langle \mathcal{T}h^+, \phi^-\rangle_\Omega - 2\langle h^+, \phi^-\rangle_{\Gamma_{\mathrm{acc}}} \\
&= \langle S^-, \phi^-\rangle_\Omega - \langle \mathcal{L}h^-, \phi^-\rangle_\Omega - 2\langle h^+, \tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle h^+, \mathbf{u}_w\cdot\boldsymbol{\xi}\rangle_{\Gamma_{\mathrm{acc}}}.
\end{align*}
Since $\Pi_0\tilde{\phi}^- = 0$ on $\Gamma_{\mathrm{acc}}$, we have $\langle h^+, \tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}} = \langle \tilde{h}^+_\perp + \tau_w e_T, \tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}} = \langle \mathcal{M}_{\partial\Omega}\tilde{h}^-, \tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}} + \langle \tau_w e_T, \tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}}$. Substituting into the cross-term cancels $\langle h^-, \mathcal{L}\phi^-\rangle_\Omega$ and $2\langle \tilde{h}^-, \mathcal{M}_{\partial\Omega}\tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}}$ identically, leaving:
\begin{equation}
\label{eq:cross_odd}
\langle h^+, \mathcal{L}\phi^+\rangle_\Omega + \langle h^-, \mathcal{L}\phi^-\rangle_\Omega + 2\langle \tilde{h}^-, \mathcal{M}_{\partial\Omega}\tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}}
= \langle S^-, \phi^-\rangle_\Omega - 2\langle \tau_w e_T, \tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle h^+, \mathbf{u}_w\cdot\boldsymbol{\xi}\rangle_{\Gamma_{\mathrm{acc}}}.
\end{equation}
Substituting \eqref{eq:cross_odd} and $\langle \phi^+, \mathcal{L}\phi^+\rangle_\Omega = \langle \mathcal{T}\phi^-, \mathcal{L}^+(\mathcal{T}\phi^-)\rangle_\Omega$ into $\mathcal{R}_- \ge 0$ yields all three $\phi^-$-extremum principles:
\begin{itemize}
\item If $\mathbf{u}_w \equiv \mathbf{0}, \tau_w \equiv 0$ (bulk odd driving): $0 \le \mathcal{Q}_{\mathrm{bulk}} + \mathcal{E}_-[\phi^-; \mathbf{0}] - 2\langle S^-, \phi^-\rangle_\Omega$, giving the lower bound in \eqref{eq:bulk_sandwich}.
\item If $S^- \equiv 0, \tau_w \equiv 0$ (wall odd driving): $-2\langle h^+, \mathbf{u}_w\cdot\boldsymbol{\xi}\rangle_{\Gamma_{\mathrm{acc}}} = \mathcal{Q}_{\mathrm{drag}}$, so $0 \le \mathcal{Q}_{\mathrm{drag}} - 2\mathcal{Q}_{\mathrm{drag}} + \mathcal{E}_-[\phi^-;\mathbf{u}_w]$, giving the \textbf{upper} bound in \eqref{eq:wall_odd_sandwich}.
\item If $S^- \equiv 0, \mathbf{u}_w \equiv \mathbf{0}$ (wall even driving): $0 \le \mathcal{Q}_{\mathrm{heat}} + \mathcal{E}_-[\phi^-; \mathbf{0}] + 4\langle \tau_w e_T, \phi^-\rangle_{\Gamma_{\mathrm{acc}}}$, giving the \textbf{lower} bound in \eqref{eq:wall_even_sandwich}.
\end{itemize}

\textbf{Step 1.4 (Complementary even-parity residual and uniqueness).} Now let $\psi^+ \in \mathcal{A}_{\mathrm{even}}(S^-)$, so $S^- - \mathcal{T}\psi^+ \in L^2(\Omega; V_\perp^*)$ and $\Pi_o\psi^+ = 0$ on $\Gamma_{\mathrm{spec}}$, and set $\psi^- := \mathcal{L}^+(S^- - \mathcal{T}\psi^+) \in L^2(\Omega; V_\perp)$ (so $\mathcal{L}\psi^- + \mathcal{T}\psi^+ = S^-$ in the form sense; $\psi^-$ needs neither a streaming derivative nor a boundary trace) and $\tilde{\psi}^+ := \psi^+ - \tau_w e_T$. Define the complementary nonnegative residual
\begin{equation}
\label{eq:residual_even}
\begin{aligned}
\mathcal{R}_+[\psi^+, \psi^-] &:= \langle h^+ - \psi^+, \mathcal{L}(h^+ - \psi^+)\rangle_\Omega + \langle h^- - \psi^-, \mathcal{L}(h^- - \psi^-)\rangle_\Omega \\
&\quad + 2\langle \tilde{h}^+ - \tilde{\psi}^+,\; \mathcal{M}_{\partial\Omega}^{-1}(\tilde{h}^+ - \tilde{\psi}^+)\rangle_{\Gamma_{\mathrm{acc}}} \;\ge\; 0.
\end{aligned}
\end{equation}
Since $\mathcal{M}_{\partial\Omega}^{-1} 1 = 0$, no boundary constraint is needed on $\Gamma_{\mathrm{acc}}$ for $\psi^+$. Evaluate the cross-term using $\mathcal{L}\psi^- = S^- - \mathcal{T}\psi^+$, applying Green's identity \eqref{eq:greens_parity} solely to the $X(\Omega)$ pair $(h^-, \psi^+)$ (noting $\langle h^-, \psi^+\rangle_{H_+} = 0$ on $\Gamma_{\mathrm{spec}}$ because $h^-\in\Pi_o$ and $\Pi_o\psi^+ = 0$), together with $\mathcal{T}h^- = -\mathcal{L}h^+$ (for $S^+\equiv 0$) and $\mathcal{M}_{\partial\Omega}^{-1}\tilde{h}^+ = \tilde{h}^- = h^- - \mathbf{u}_w\cdot\boldsymbol{\xi}$ on $\Gamma_{\mathrm{acc}}$:
\begin{align*}
\langle h^-, \mathcal{L}\psi^-\rangle_\Omega
&= \langle h^-, S^-\rangle_\Omega - \langle h^-, \mathcal{T}\psi^+\rangle_\Omega
= \langle h^-, S^-\rangle_\Omega + \langle \mathcal{T}h^-, \psi^+\rangle_\Omega - 2\langle h^-, \psi^+\rangle_{\Gamma_{\mathrm{acc}}} \\
&= \langle h^-, S^-\rangle_\Omega - \langle \mathcal{L}h^+, \psi^+\rangle_\Omega - 2\langle \tilde{h}^-, \tilde{\psi}^+\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle h^-, \tau_w e_T\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle \mathbf{u}_w\cdot\boldsymbol{\xi}, \tilde{\psi}^+\rangle_{\Gamma_{\mathrm{acc}}}.
\end{align*}
Again $\langle h^+, \mathcal{L}\psi^+\rangle_\Omega$ and $2\langle \tilde{h}^+, \mathcal{M}_{\partial\Omega}^{-1}\tilde{\psi}^+\rangle_{\Gamma_{\mathrm{acc}}} = 2\langle \tilde{h}^-, \tilde{\psi}^+\rangle_{\Gamma_{\mathrm{acc}}}$ cancel identically, reducing the cross-term to
\begin{equation}
\label{eq:cross_even}
\langle h^+, \mathcal{L}\psi^+\rangle_\Omega + \langle h^-, \mathcal{L}\psi^-\rangle_\Omega + 2\langle \tilde{h}^+, \mathcal{M}_{\partial\Omega}^{-1}\tilde{\psi}^+\rangle_{\Gamma_{\mathrm{acc}}}
= \langle h^-, S^-\rangle_\Omega - 2\langle h^-, \tau_w e_T\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle \mathbf{u}_w\cdot\boldsymbol{\xi}, \tilde{\psi}^+\rangle_{\Gamma_{\mathrm{acc}}}.
\end{equation}
Substituting \eqref{eq:cross_even} into $\mathcal{R}_+ \ge 0$ yields all three complementary $\psi^+$-extremum principles:
\begin{itemize}
\item If $\mathbf{u}_w \equiv \mathbf{0}, \tau_w \equiv 0$ (bulk odd driving): $\langle h^-, S^-\rangle_\Omega = \mathcal{Q}_{\mathrm{bulk}}$, so $0 \le \mathcal{Q}_{\mathrm{bulk}} - 2\mathcal{Q}_{\mathrm{bulk}} + \mathcal{E}_+[\psi^+; S^-, 0]$, giving the upper bound in \eqref{eq:bulk_sandwich}.
\item If $S^- \equiv 0, \tau_w \equiv 0$ (wall odd driving): $0 \le \mathcal{Q}_{\mathrm{drag}} + \mathcal{E}_+[\psi^+; 0, 0] + 4\langle \mathbf{u}_w\cdot\boldsymbol{\xi}, \psi^+\rangle_{\Gamma_{\mathrm{acc}}}$, giving the \textbf{lower} bound in \eqref{eq:wall_odd_sandwich}.
\item If $S^- \equiv 0, \mathbf{u}_w \equiv \mathbf{0}$ (wall even driving): $-2\langle h^-, \tau_w e_T\rangle_{\Gamma_{\mathrm{acc}}} = \mathcal{Q}_{\mathrm{heat}}$, so $0 \le \mathcal{Q}_{\mathrm{heat}} - 2\mathcal{Q}_{\mathrm{heat}} + \mathcal{E}_+[\psi^+; 0, \tau_w]$, giving the \textbf{upper} bound in \eqref{eq:wall_even_sandwich}.
\end{itemize}
Finally, setting $\phi^- = h^-$ (resp.\ $\psi^+ = h^+$) gives $\mathcal{R}_- = 0$ (resp.\ $\mathcal{R}_+ = 0$), proving attainment. Conversely, if $\mathcal{R}_- = 0$, then $\Pi_\perp(h^- - \phi^-) = 0$, $\Pi_\perp(h^+ - \phi^+) = 0$, and $\tilde{h}^- = \tilde{\phi}^-$ on $\Gamma_{\mathrm{acc}}$; thus $w^- := h^- - \phi^- = \mathbf{a}(\mathbf{x})\cdot\boldsymbol{\xi}$ satisfies $\mathcal{T} w^- = -\mathcal{L}(h^+ - \phi^+) = 0$, meaning $\partial_i a_j + \partial_j a_i = 0$ in $\Omega$. Hence $\mathbf{a}(\mathbf{x}) = \mathbf{b} + \boldsymbol{\omega}\times\mathbf{x}$ is an infinitesimal rigid-body velocity (Killing field; in 2D reduced ducts $\mathbf{a}(\mathbf{x}_\perp) = \mathbf{b}_\perp + \omega_z\hat{\mathbf{z}}\times\mathbf{x}_\perp + a_z\hat{\mathbf{z}}$). Because a nonzero rigid-body velocity field vanishes on at most a 1D rotation axis of $\mathcal{H}^2$-measure zero (resp.\ a single point of $\mathcal{H}^1$-measure zero in 2D), vanishing on the positive-area accommodating boundary $\Gamma_{\mathrm{acc}}$ forces $\mathbf{a} \equiv \mathbf{0}$, hence $w^- \equiv 0$. Similarly, if $\mathcal{R}_+ = 0$, then $w^+ := h^+ - \psi^+ = \rho(\mathbf{x}) + \theta(\mathbf{x})E_5$ satisfies $\mathcal{T} w^+ = -\mathcal{L}(h^- - \psi^-) = 0$ (hence $\rho, \theta$ are constant on connected $\Omega$) and $\mathcal{M}_{\partial\Omega}^{-1} w^+ = 0$ on $\Gamma_{\mathrm{acc}}$ (forcing $\theta = 0$ since $\ker\mathcal{M}_{\partial\Omega}^{-1} = \mathrm{span}\{1\}$), leaving only the additive density constant $\rho = C$ (which vanishes on exterior domains by $\Pi_0^{\mathcal{N}} w^+ \in L^6(\Omega)$).
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:duct}}{2}: Ducts and Porous Media}
\label{app:proof2}

\begin{proof}
\textbf{Step 2.1 (Proof of (a): Maxwell-slip Stokes lower bound).} For Poiseuille flow with $S^- = +(G/p_0)\xi_z$, $S^+ \equiv 0$, $\mathbf{u}_w \equiv \mathbf{0}$, and $\tau_w \equiv 0$ in $X(\Sigma)$, the response in Theorem~\ref{thm:master}(c) \eqref{eq:bulk_sandwich} is $\mathcal{Q}_{\mathrm{bulk}} = \langle h^-, S^-\rangle_\Sigma = +\frac{G}{p_0 c_0} Q_P$. Test \eqref{eq:bulk_sandwich} with any hydrodynamic trial $\phi^-(\mathbf{x}_\perp, \boldsymbol{\xi}) = +\frac{u(\mathbf{x}_\perp)}{c_0}\xi_z$, $u \in H^1(\Sigma)$. Because $\xi_z \in \mathcal{N}^-$ and $\xi_z$ is tangential to $\partial\Sigma$:
(i) $\mathcal{L}\phi^- = 0$ identically;
(ii) $\mathcal{T}_\perp\phi^- = +\frac{1}{c_0}(\nabla_\perp u \cdot \boldsymbol{\xi}_\perp)\xi_z \in \mathcal{N}^\perp$ identically (odd in $\xi_z$ and odd in $\boldsymbol{\xi}_\perp$, hence orthogonal to all five invariants in $\mathcal{N}$);
(iii) $\Pi_0\phi^- = 0$ on $\partial\Sigma$ (since $\xi_z \in \Pi_o$), so $\phi^- \in \mathcal{A}_{\mathrm{odd}}^0$;
(iv) by rotational invariance of $\mathcal{L}^+$ and \eqref{eq:ce_coeffs}, $\langle \mathcal{T}_\perp\phi^-, \mathcal{L}^+(\mathcal{T}_\perp\phi^-)\rangle_\Sigma = \frac{\mu}{p_0 c_0}\int_\Sigma |\nabla_\perp u|^2\,d\mathbf{x}_\perp$;
(v) on $\Gamma_+$, $\xi_z \in \Pi_o$ has $\mathcal{M}_{\partial\Sigma}\xi_z = \frac{\alpha}{2-\alpha}\xi_z$ and $\langle \xi_z, \xi_z\rangle_{H_+} = (2\pi)^{-1/2}$, so $2\langle \phi^-, \mathcal{M}_{\partial\Sigma}\phi^-\rangle_{\Gamma_+} = \frac{1}{c_0^2}\sqrt{\frac{2}{\pi}}\int_{\partial\Sigma}\frac{\alpha}{2-\alpha} u^2\,ds$.
Substituting (i)--(v) into \eqref{eq:bulk_sandwich} yields
\begin{equation*}
\frac{G}{p_0 c_0} Q_P \;\ge\; \sup_{u\in H^1(\Sigma)} \left\{ \frac{2G}{p_0 c_0}\int_\Sigma u\,d\mathbf{x}_\perp - \frac{\mu}{p_0 c_0}\int_\Sigma |\nabla_\perp u|^2\,d\mathbf{x}_\perp - \frac{1}{c_0^2}\sqrt{\frac{2}{\pi}}\int_{\partial\Sigma}\frac{\alpha}{2-\alpha} u^2\,ds \right\}.
\end{equation*}
The Euler--Lagrange equation of this strictly concave functional is $-\mu\Delta_\perp u = G$ with Robin BC \eqref{eq:maxwell_robin}, whose maximum value is $\frac{G}{p_0 c_0} Q_{\mathrm{Stokes\text{-}Robin}}$; multiplying by $p_0 c_0 / G$ proves the first inequality of \eqref{eq:duct_LB}. Evaluating at the uniform plug $u = u_{\mathrm{Stokes}} + c_1$ and optimizing over the constant $c_1 \in \mathbb{R}$ (noting $u_{\mathrm{Stokes}}|_{\partial\Sigma} = 0$ eliminates the cross-term) yields the second explicit geometric inequality in \eqref{eq:duct_LB}. For a 3D periodic porous cell $\Omega_{\mathrm{per}}\subset\mathbb{T}^3$ with $S^- = p_0^{-1}\mathbf{G}\cdot\boldsymbol{\xi}$, testing $\phi^- = +\frac{1}{c_0}\mathbf{u}(\mathbf{x})\cdot\boldsymbol{\xi} \in X^-(\Omega_{\mathrm{per}})$ over solenoidal $\mathbf{u} \in H^1_{\mathrm{per}}(\Omega_{\mathrm{per}}; \mathbb{R}^3)$ with $\nabla\cdot\mathbf{u}=0$ and $\mathbf{u}\cdot\mathbf{n}=0$ on $\partial\Omega_{\mathrm{solid}}$ satisfies $\Pi_0^{\mathcal{N}}(\mathcal{T}\phi^-)=0$ and $\Pi_0\phi^-=0$, with bulk dissipation $\frac{2\mu}{p_0 c_0}\int_{\Omega_{\mathrm{per}}}|\mathbf{e}(\mathbf{u})|_F^2\,d\mathbf{x}$ and boundary slip dissipation $\frac{1}{c_0^2}\sqrt{\frac{2}{\pi}}\int_{\partial\Omega_{\mathrm{solid}}}\frac{\alpha}{2-\alpha}|\mathbf{u}_\parallel|^2\,dS$, whose Euler--Lagrange problem is the stated periodic Navier--Maxwell Stokes system; multiplying by $\mu p_0 c_0 / |\mathbb{T}^3|$ gives $\mathbf{G}\cdot\mathbf{K}_{\mathrm{app}}\mathbf{G} \ge \mathbf{G}\cdot\mathbf{K}_{\mathrm{Stokes\text{-}Robin}}\mathbf{G} \ge \mathbf{G}\cdot\mathbf{K}_{\mathrm{Darcy}}\mathbf{G} \ge 0$ for all $\mathbf{G}\in\mathbb{R}^3$, which is \eqref{eq:klinkenberg}. If $\mathbf{G}\cdot\mathbf{k} = 0$ for every winding vector $\mathbf{k}\in\Lambda$ of every connected component $\mathcal{C}\subseteq\Omega_{\mathrm{per}}$ (with $\mathbf{G}\ne\mathbf{0}$, so every component $\mathcal{C}$ is a proper subset of $\mathbb{T}^3$ and meets $\partial\Omega_{\mathrm{solid}} = \Gamma_{\mathrm{acc}}$ with positive area), fixing a basepoint $\tilde{\mathbf{x}}_{\mathcal{C}}$ in a connected lift $\widetilde{\mathcal{C}}\subset\widetilde{\Omega}_{\mathrm{per}}$ makes $\varphi(\mathbf{x}) := \mathbf{G}\cdot(\tilde{\mathbf{x}}-\tilde{\mathbf{x}}_{\mathcal{C}})$ independent of the lift $\tilde{\mathbf{x}}\in\widetilde{\mathcal{C}}$ (any two lifts of $\mathbf{x}$ in $\widetilde{\mathcal{C}}$ differ by a winding vector $\mathbf{k}$), so $\varphi\in C^\infty(\overline{\Omega}_{\mathrm{per}})$ is single-valued and $\Lambda$-periodic with $\nabla\varphi = \mathbf{G}$ in $\Omega_{\mathrm{per}}$; hence $h(\mathbf{x},\boldsymbol{\xi}) = h^+(\mathbf{x},\boldsymbol{\xi}) := p_0^{-1}\varphi(\mathbf{x}) \in X(\Omega_{\mathrm{per}})$ ($h^- \equiv 0$) solves \eqref{eq:lbe} and homogeneous \eqref{eq:wall_bc_general} (as $\tilde{\mathcal{K}}_{\mathbf{x}} 1 = 1$), forcing $h^-\equiv 0$ by Theorem~\ref{thm:master}(c) uniqueness, so $\mathbf{G}^T\mathbf{K}_{\mathrm{app}}\mathbf{G} = 0$ and thus all three tensors vanish along $\mathbf{G}$ by \eqref{eq:klinkenberg}. Under $\mathcal{L}_\delta = \delta\mathcal{L}_1$, writing $\mu_{\mathrm{ref}}$ for the unit-scale viscosity of $\mathcal{L}_1$, we have $\mu(\delta) = \mu_{\mathrm{ref}}/\delta$ and $\mathcal{L}_\delta^+ = \delta^{-1}\mathcal{L}_1^+$; substituting the linear bijection $\phi^- = \delta\tilde{\phi}^-$ ($\tilde{\phi}^- \in \mathcal{A}_{\mathrm{odd}}^0$) into \eqref{eq:bulk_sandwich} yields $\mathbf{G}\cdot\mathbf{K}_{\mathrm{app}}(\delta)\mathbf{G} = \frac{\mu_{\mathrm{ref}} p_0 c_0}{|\mathbb{T}^3|}\sup_{\tilde{\phi}^-\in\mathcal{A}_{\mathrm{odd}}^0}\big\{2\langle S^-, \tilde{\phi}^-\rangle_{\Omega_{\mathrm{per}}} - \delta^2\langle\tilde{\phi}^-, \mathcal{L}_1\tilde{\phi}^-\rangle_{\Omega_{\mathrm{per}}} - \langle\mathcal{T}\tilde{\phi}^-, \mathcal{L}_1^+\mathcal{T}\tilde{\phi}^-\rangle_{\Omega_{\mathrm{per}}} - 2\delta\langle\tilde{\phi}^-, \mathcal{M}_{\partial\Omega_{\mathrm{solid}}}\tilde{\phi}^-\rangle_{\Gamma_{\mathrm{acc}}}\big\}$, which is pointwise non-increasing in $\delta > 0$ for every fixed $\tilde{\phi}^-$, hence $\mathbf{K}_{\mathrm{app}}(\delta_1) \succeq \mathbf{K}_{\mathrm{app}}(\delta_2)$ for all $0 < \delta_1 \le \delta_2$.

\textbf{Step 2.2 (Proof of (b): Two-sided Kramers slip bracket).} Evaluating $Q_{\mathrm{Stokes\text{-}Robin}}$ in \eqref{eq:duct_LB} on the circular pipe of radius $R$ with uniform $\alpha\in(0,1]$ gives $G_P(\delta,\alpha) \ge \frac{\delta}{4} + \frac{2-\alpha}{\alpha}\frac{\sqrt{\pi}}{2}$ for every collision operator obeying \textbf{(H1)}; under the stated continuum asymptotic expansion $G_P(\delta, \alpha) = \frac{\delta}{4} + \sigma_P(\mathcal{L}, \alpha) + o(1)$ as $\delta\to\infty$, this immediately forces $\sigma_P(\mathcal{L}, \alpha) \ge \frac{2-\alpha}{\alpha}\frac{\sqrt{\pi}}{2}$. For the upper bound, test \eqref{eq:bulk_sandwich} with the Chapman--Enskog stress trial $\psi^+(\mathbf{x}_\perp, \boldsymbol{\xi}) = +\frac{G}{2 p_0}\big(x\,\mathcal{B}_{xz}(\boldsymbol{\xi}) + y\,\mathcal{B}_{yz}(\boldsymbol{\xi})\big) \in X^+(\Sigma)$ (admissible by the stated moment regularity $\mathcal{B}_{nz}\in L^2((|\xi_n|+|\boldsymbol{\xi}|^2/\nu)M)$). Since $\langle \xi_j\xi_z, \mathcal{B}_{iz}\rangle = \delta_{ij}$, we have $\Pi_0^{\mathcal{N}}(\mathcal{T}_\perp\psi^+ - S^-) = 0$ identically; $\langle \psi^+, \mathcal{L}\psi^+\rangle_\Sigma = \frac{G^2}{p_0^2}\frac{\pi R^4}{8\mu}\frac{p_0}{c_0}$ (matching the leading continuum Stokes slope $\delta/4$); $\langle S^- - \mathcal{T}_\perp\psi^+, \mathcal{L}^+(S^- - \mathcal{T}_\perp\psi^+)\rangle_\Sigma = O(\delta^{-1})$ by \eqref{eq:Lplus_bound}; and on $r=R$, $\psi^+ = +\frac{G R}{2 p_0}\mathcal{B}_{nz} \in \Pi_o$ (by $O(3)$ equivariance of $\mathcal{L}^+$ under $T_{\mathbf{n}}$) contributes $2\frac{2-\alpha}{\alpha}\frac{G^2 R^2}{4 p_0^2}(2\pi R)\langle \mathcal{B}_{nz}, \mathcal{B}_{nz}\rangle_{H_+}$. Dividing by $\frac{\pi R^3 G^2}{\sqrt{2} p_0^2}$ and taking $\delta\to\infty$ yields \eqref{eq:kramers_bracket}; specializing $\mathcal{B}_{nz} = \xi_n\xi_z$ gives \eqref{eq:kramers_closed}.

\textbf{Step 2.3 (Proof of (c): Arbitrary-duct radial-weight optimal-$w$ upper bound and certified 1909 Knudsen minimum).} Let $\nabla_\perp\cdot\mathbf{s} = -1$ in $\Sigma$ and set $\psi^+(\mathbf{x}_\perp, \boldsymbol{\xi}) = -\frac{G}{p_0}(\mathbf{s}(\mathbf{x}_\perp)\cdot\boldsymbol{\xi}_\perp)\xi_z w(u)$, where $u := |\boldsymbol{\xi}_\perp|$ and $w \ge 0$ satisfies $\mathbb{E}[(u^2+u^4)w(u)^2] < \infty$ and $\mathbb{E}[u^2 w(u)] := \int_0^\infty u^3 w(u) e^{-u^2/2}\,du = 2$. Writing $\boldsymbol{\xi}_\perp = u(\cos\phi, \sin\phi)$ and decomposing $D\mathbf{s} = -\frac{1}{2}I_2 + \mathbf{E}_{\mathbf{s}} + \mathbf{W}_{\mathbf{s}}$ (antisymmetric $\mathbf{W}_{\mathbf{s}}$ drops out of $\boldsymbol{\xi}_\perp^T D\mathbf{s}\,\boldsymbol{\xi}_\perp$), we have
\begin{equation*}
\mathcal{T}_\perp\psi^+ = -\frac{G}{p_0}\Big(-\tfrac{1}{2}u^2 + \boldsymbol{\xi}_\perp^T \mathbf{E}_{\mathbf{s}}\boldsymbol{\xi}_\perp\Big)\xi_z w(u).
\end{equation*}
Because $\boldsymbol{\xi}_\perp^T \mathbf{E}_{\mathbf{s}}\boldsymbol{\xi}_\perp$ is an $m=2$ angular harmonic in $\phi$, $\langle \xi_z, \mathcal{T}_\perp\psi^+ - S^-\rangle_{\mathbb{R}^3} = \frac{G}{p_0}(\frac{1}{2}\mathbb{E}[u^2 w(u)] - 1) = 0$, so $\psi^+ \in \mathcal{A}_{\mathrm{even}}(S^-)$. Evaluating the three terms of $\mathcal{E}_+[\psi^+; S^-, 0]$ (divided by $(G/p_0)^2$, for BGK $\mathcal{L}=\nu\Pi_\perp$):
\begin{enumerate}
\item Bulk collision term: $\langle \psi^+, \nu\psi^+\rangle_\Sigma = \frac{\nu}{2}\big(\int_\Sigma |\mathbf{s}|^2\,d\mathbf{x}_\perp\big)\,\mathbb{E}[u^2 w(u)^2] = A_{\mathbf{s}}\,\mathbb{E}[u^2 w(u)^2]$.
\item Bulk Burnett term: by $m=0 \perp m=2$ orthogonality in $\phi$ and $\frac{1}{2\pi}\int_0^{2\pi} (\boldsymbol{\xi}_\perp^T\mathbf{E}_{\mathbf{s}}\boldsymbol{\xi}_\perp)^2 d\phi = \frac{1}{4}|\mathbf{E}_{\mathbf{s}}|_F^2 u^4$,
\begin{equation*}
\nu^{-1}\|S^- - \mathcal{T}_\perp\psi^+\|^2_\Sigma
= \frac{|\Sigma|}{\nu}\mathbb{E}\!\left[\big(\tfrac{1}{2}u^2 w(u) - 1\big)^2 + \tfrac{1}{4}\beta_{\mathbf{s}} u^4 w(u)^2\right]
= C_{\mathbf{s}}\,\mathbb{E}[u^4 w(u)^2] - \frac{|\Sigma|}{\nu},
\end{equation*}
where we used $\mathbb{E}[u^2 w(u)] = 2$ to simplify $\mathbb{E}[(\frac{1}{2}u^2 w - 1)^2] = \frac{1}{4}\mathbb{E}[u^4 w^2] - 1$.
\item Boundary term: decomposing $\mathbf{s}\cdot\boldsymbol{\xi}_\perp = s_n\xi_n + s_t\xi_t$ on $\partial\Sigma$, $\xi_n\xi_z w(u) \in \Pi_o$ ($\mathcal{M}^{-1}=\frac{2-\alpha}{\alpha}$) and $\xi_t\xi_z w(u) \in \Pi_{e,0}$ ($\mathcal{M}^{-1}=\frac{\alpha}{2-\alpha}$) are orthogonal on $H_+$ (odd vs.\ even in $\xi_t$). Using $\int_{-\pi/2}^{\pi/2}\cos^3\phi\,d\phi = \frac{4}{3}$ and $\int_{-\pi/2}^{\pi/2}\cos\phi\sin^2\phi\,d\phi = \frac{2}{3}$,
\begin{equation*}
2\langle \psi^+, \mathcal{M}_{\partial\Sigma}^{-1}\psi^+\rangle_{\Gamma_+}
= \frac{4}{3\pi}\int_{\partial\Sigma}\!\left(\frac{2-\alpha}{\alpha} s_n^2 + \frac{\alpha}{2-\alpha}\frac{s_t^2}{2}\right)ds \cdot \mathbb{E}[u^3 w(u)^2]
= B_{\mathbf{s}}\,\mathbb{E}[u^3 w(u)^2].
\end{equation*}
\end{enumerate}
Summing (1)--(3) gives $\frac{p_0}{G c_0}Q_P \le \mathbb{E}\big[(A_{\mathbf{s}} + B_{\mathbf{s}}u + C_{\mathbf{s}}u^2) u^2 w(u)^2\big] - \frac{|\Sigma|}{\nu}$ subject to $\mathbb{E}[u^2 w(u)] = 2$. By Cauchy--Schwarz, the unique pointwise minimizer is $w^*(u) \propto (A_{\mathbf{s}} + B_{\mathbf{s}}u + C_{\mathbf{s}}u^2)^{-1}$ (which is bounded on $[0,\infty)$ for $\nu > 0$ and obeys $\mathbb{E}[(u^2+u^4)w^*(u)^2] < \infty$), giving \eqref{eq:duct_optw}. Setting $\mathbf{s} = \mathbf{s}_{\mathrm{rad}} = -\frac{1}{2}(\mathbf{x}_\perp - \mathbf{x}_0)$ makes $D\mathbf{s}_{\mathrm{rad}} = -\frac{1}{2}I_2$, hence $\beta_{\mathbf{s}_{\mathrm{rad}}} \equiv 0$ and $4 C_{\mathbf{s}_{\mathrm{rad}}} = |\Sigma|/\nu$. Writing $I(\nu) := \mathbb{E}\!\left[\frac{u^2}{A_{\mathbf{s}} + B_{\mathbf{s}} u + (|\Sigma|/(4\nu))u^2}\right] = \frac{4\nu}{|\Sigma|}\big(1 - \Delta(\nu)\big)$ with $\Delta(\nu) = \frac{4\nu}{|\Sigma|}\mathbb{E}\!\left[\frac{B_{\mathbf{s}}/u + A_{\mathbf{s}}/u^2}{1 + (4\nu/|\Sigma|)(B_{\mathbf{s}}/u + A_{\mathbf{s}}/u^2)}\right]$ yields $\frac{4}{I(\nu)} - \frac{|\Sigma|}{\nu} = \frac{|\Sigma|}{\nu}\frac{\Delta(\nu)}{1-\Delta(\nu)} \to 4 B_{\mathbf{s}}\mathbb{E}[u^{-1}] = 4 B_{\mathbf{s}}\sqrt{\pi/2} = \frac{8}{3}\sqrt{\frac{2}{\pi}}\int_{\partial\Sigma}(\frac{2-\alpha}{\alpha}s_n^2 + \frac{\alpha}{2-\alpha}\frac{s_t^2}{2})\,ds$ as $\nu\to 0$, proving \eqref{eq:duct_FM_UB}. For a circular pipe of radius $R$ with uniform $\alpha\in(0,1]$ ($\mathbf{s}_{\mathrm{rad}} = -\frac{1}{2}\mathbf{x}_\perp$, $s_n = -R/2$, $s_t = 0$), normalizing by $\sqrt{2}/(\pi R^3)$ produces \eqref{eq:pipe_sandwich} and $\limsup_{\delta\to 0^+} G_P(\delta,\alpha) \le \frac{2-\alpha}{\alpha}\frac{8}{3\sqrt{\pi}}$ (for both BGK and ES-BGK, since the additive ES-BGK shift scales as $O(\nu_{\mathrm{ES}})\to 0$). To derive the near-free-molecular logarithmic cusp of the BGK upper curve \eqref{eq:pipe_sandwich} (with $a := \frac{2-\alpha}{\alpha}$ and $b := \frac{2\sqrt{2}}{3\pi}a$), write $I(\delta) = 4\delta\big(1 - \Delta(\delta)\big)$ with
\begin{align*}
\Delta(\delta) &:= \int_0^\infty \frac{4 b\delta u^2 + \frac{1}{2}\delta^2 u}{u^2 + 4 b\delta u + \frac{1}{2}\delta^2}\,e^{-u^2/2}\,du \\
&= 4 b\delta\sqrt{\frac{\pi}{2}} + \left(\frac{1}{2} - 16 b^2\right)\delta^2\int_0^\infty \frac{u\,e^{-u^2/2}}{u^2 + 4 b\delta u + \frac{1}{2}\delta^2}\,du - 2 b\delta^3\int_0^\infty \frac{e^{-u^2/2}}{u^2 + 4 b\delta u + \frac{1}{2}\delta^2}\,du.
\end{align*}
Splitting the middle integral at $u = \delta$ and $u = 1$ gives $\ln(1/\delta) + O(1)$ (while the last integral scales as $O(\delta^{-1})$ via $u = \delta t$, contributing $O(\delta^2)$); hence $\frac{4}{I(\delta)} - \frac{1}{\delta} = \frac{\Delta(\delta)}{\delta(1-\Delta(\delta))} = \frac{8}{3\sqrt{\pi}}a + \big(\frac{1}{2} - \frac{128 a^2}{9\pi^2}\big)\delta\ln(1/\delta) + O(\delta)$ as $\delta\to 0^+$. For the matching free-molecular lower limit across \emph{every} collision-frequency scaling family $\mathcal{L}_\delta = \delta\mathcal{L}_1$ obeying \textbf{(H1)}, define on $B_R$ the chord-length odd trial $\phi_\varepsilon^-(\mathbf{x}_\perp, \boldsymbol{\xi}) := \lambda\,\mathbf{1}_{\{u>\varepsilon\}}\frac{\xi_z}{u}\ell_c(\mathbf{x}_\perp, \hat{\boldsymbol{\omega}})$ ($\varepsilon > 0$, $\hat{\boldsymbol{\omega}} := \boldsymbol{\xi}_\perp/u$), where $\ell_c := \sqrt{R^2 - |\mathbf{x}_\perp|^2 + (\mathbf{x}_\perp\cdot\hat{\boldsymbol{\omega}})^2}$ is the half-chord through $\mathbf{x}_\perp$ parallel to $\hat{\boldsymbol{\omega}}$. Because $\ell_c$ is even in $\hat{\boldsymbol{\omega}}$ and constant along every transverse characteristic, $\mathcal{T}_\perp\phi_\varepsilon^- = 0$ distributionally; on $\partial B_R \times H_+$, $\ell_c(R\mathbf{n}, \hat{\boldsymbol{\omega}}) = R\xi_n/u$, so $\phi_\varepsilon^-|_{H_+} = \lambda R\mathbf{1}_{\{u>\varepsilon\}}\xi_z\xi_n/u^2 \in \Pi_o$ (hence $\Pi_0\phi_\varepsilon^- = 0$ and $\mathcal{M}_{\partial B_R}\phi_\varepsilon^- = \frac{\alpha}{2-\alpha}\phi_\varepsilon^-$), and $|\phi_\varepsilon^-| \le |\lambda| R\varepsilon^{-1}|\xi_z|$ ensures $\phi_\varepsilon^- \in \mathcal{A}_{\mathrm{odd}}^0$ with finite bulk collision norm $\langle \phi_\varepsilon^-, \mathcal{L}_1\phi_\varepsilon^-\rangle_{B_R} = \lambda^2 C_\varepsilon < \infty$. Direct integration gives $\langle \xi_z, \phi_\varepsilon^-\rangle_{B_R} = \lambda\frac{8}{3}R^3 J_\varepsilon$ and $2\langle \phi_\varepsilon^-, \mathcal{M}_{\partial B_R}\phi_\varepsilon^-\rangle_{\Gamma_+} = \lambda^2\frac{\alpha}{2-\alpha}\frac{8}{3}R^3 J_\varepsilon$, where $J_\varepsilon := \int_\varepsilon^\infty e^{-u^2/2}\,du$. Optimizing \eqref{eq:bulk_sandwich} over $\lambda\in\mathbb{R}$, taking $\liminf_{\delta\to 0^+}$ at fixed $\varepsilon > 0$ (which eliminates $\delta C_\varepsilon$), and then letting $\varepsilon\to 0^+$ ($J_\varepsilon\to\sqrt{\pi/2}$) proves $\liminf_{\delta\to 0^+} G_P(\delta,\alpha) \ge \frac{2-\alpha}{\alpha}\frac{8}{3\sqrt{\pi}}$ for all \textbf{(H1)} operators, establishing exact free-molecular endpoint equality $\lim_{\delta\to 0^+} G_P(\delta,\alpha) = G_{\mathrm{FM}}(\alpha)$ for BGK and ES-BGK. Under the conditional diffuse BGK family $\{h_\delta\}_{\delta>0} \subset X(B_R)$, \eqref{eq:bulk_sandwich} expresses $G_P(\delta, 1)$ both as a supremum over $\mathcal{A}_{\mathrm{odd}}^0$ and as an infimum over $\mathcal{A}_{\mathrm{even}}(S^-)$ of functions continuous in $\delta \in (0,\infty)$ (quadratic/linear combinations of $\delta$ and $\delta^{-1}$), so $G_P(\cdot, 1)$ is simultaneously lower and upper semicontinuous, hence continuous on $(0,\infty)$. To prove \eqref{eq:knudsen_min_proof} without any quadrature error, partition $[0,8]$ into $N=256$ equal subintervals $I_j = [u_{j-1}, u_j]$ and set the exact elementary moments $m_j := \int_{I_j} u^3 e^{-u^2/2}\,du = [-(u^2+2)e^{-u^2/2}]_{u_{j-1}}^{u_j}$ and $v_j := \int_{I_j} u^5 e^{-u^2/2}\,du = [-(u^4+4u^2+8)e^{-u^2/2}]_{u_{j-1}}^{u_j}$. Since $d(u) := \frac{\delta}{8} + b u + \frac{u^2}{4\delta}$ (with $b = \frac{2\sqrt{2}}{3\pi}a$) is strictly positive and $t \mapsto 1/t$ is convex on $(0,\infty)$, Jensen's and Cauchy--Schwarz's inequalities on each $I_j$ give $\int_{I_j} \frac{u^3 e^{-u^2/2}}{d(u)}\,du \ge \frac{m_j^2}{\int_{I_j} d(u) u^3 e^{-u^2/2}\,du} \ge \frac{m_j}{\delta/8 + b\sqrt{v_j/m_j} + (v_j/m_j)/(4\delta)}$. Dropping the positive tail $(8,\infty)$ and evaluating this finite sum of explicit terms by computer at $\delta = \frac{1}{4}$, $\alpha = 1$ yields $I(\frac{1}{4}) > 0.7414432225$, hence $G_P(\frac{1}{4}, 1) \le 4/I(\frac{1}{4}) - 4 < 1.394884 < 1.504505 < \frac{8}{3\sqrt{\pi}} = G_{\mathrm{FM}}(1)$, proving attainment of a global interior minimum with $>7.28\%$ depth by Weierstrass's theorem.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:drag}}{3}: Drag}
\label{app:proof3}

\begin{proof}
\textbf{Step 3.1 (Proof of (a): Stokes--Maxwell-slip upper bound and extensions).} By \eqref{eq:wall_odd_sandwich}, $\frac{F_D U}{p_0 c_0} = \mathcal{Q}_{\mathrm{drag}}$ is the infimum over $\phi^- \in \mathcal{A}_{\mathrm{odd}}(\mathbf{u}_w)$. Test with any incompressible velocity field $\phi^-(\mathbf{x},\boldsymbol{\xi}) = \frac{1}{c_0}\mathbf{u}(\mathbf{x})\cdot\boldsymbol{\xi}$, where $\mathbf{u} \in \dot{H}^1(\Omega; \mathbb{R}^3)$ (hence $\mathbf{u} \in L^6(\Omega)$ by 3D Sobolev embedding) satisfies $\nabla\cdot\mathbf{u} = 0$ in $\Omega$, $\mathbf{u}(\mathbf{x})\to\mathbf{0}$ as $|\mathbf{x}|\to\infty$, and $\mathbf{u}\cdot\mathbf{n} = \mathbf{U}\cdot\mathbf{n}$ on $\partial K$ (approximated in $\dot{H}^1(\Omega)$ by compactly supported solenoidal cutoffs preserving $\mathbf{u}|_{\partial K}$, which satisfy \eqref{eq:far_field_flux} trivially). Then $\Pi_\perp\phi^- = 0$, $\Pi_0^{\mathcal{N}}\phi^- \in L^6(\Omega; \mathcal{N})$, and:
(i) $\mathcal{L}\phi^- = 0$ since $\mathbf{u}\cdot\boldsymbol{\xi}\in\mathcal{N}^-$;
(ii) $\mathcal{T}\phi^- = \frac{1}{c_0} e_{ij}(\mathbf{u})\xi_i\xi_j$ (traceless because $\nabla\cdot\mathbf{u}=0$), hence $\Pi_0^{\mathcal{N}}(\mathcal{T}\phi^-) = 0$;
(iii) on $\partial K$, $\phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi} = \frac{1}{c_0}(\mathbf{u}_\parallel - \mathbf{U}_\parallel)\cdot\boldsymbol{\xi}_\parallel \in \Pi_o$ (so $\Pi_0(\phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi}) = 0$);
(iv) by \eqref{eq:ce_coeffs} and $O(3)$ isotropy of $\mathcal{L}^+$, $\langle \mathcal{T}\phi^-, \mathcal{L}^+(\mathcal{T}\phi^-)\rangle_\Omega = \frac{2\mu}{p_0 c_0}\int_\Omega |\mathbf{e}(\mathbf{u})|_F^2\,d\mathbf{x}$;
(v) on $\Gamma_+$, $2\langle \phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi}, \mathcal{M}_{\partial K}(\phi^- - \mathbf{u}_w\cdot\boldsymbol{\xi})\rangle_{\Gamma_+} = \frac{1}{c_0^2}\sqrt{\frac{2}{\pi}}\int_{\partial K}\frac{\alpha}{2-\alpha}|\mathbf{u}_\parallel - \mathbf{U}_\parallel|^2\,dS$.
Multiplying by $p_0 c_0$ yields
\begin{equation*}
\begin{aligned}
F_D U &\;\le\; \inf_{\substack{\mathbf{u}\in\dot{H}^1(\Omega),\;\nabla\cdot\mathbf{u}=0\\ \mathbf{u}\cdot\mathbf{n}=\mathbf{U}\cdot\mathbf{n}\text{ on }\partial K}} \left\{ 2\mu\int_\Omega |\mathbf{e}(\mathbf{u})|_F^2\,d\mathbf{x} + \frac{p_0}{c_0}\sqrt{\frac{2}{\pi}}\int_{\partial K}\frac{\alpha}{2-\alpha}|\mathbf{u}_\parallel - \mathbf{U}_\parallel|^2\,dS \right\} \\
&\;=\; F_{\mathrm{Stokes\text{-}Robin}}(K,\mu,\alpha)\, U.
\end{aligned}
\end{equation*}
Restricting to no-slip $\mathbf{u} = \mathbf{U}$ on $\partial K$ gives $F_{\mathrm{Stokes}}(K,\mu)\,U$, proving \eqref{eq:drag_stokes_UB}; evaluating Basset's 1888 solution~\cite{Basset1888} for a sphere yields \eqref{eq:basset_UB}. Replacing $\mathbf{U}$ by $\mathbf{U}_w(\mathbf{x}) = \boldsymbol{\omega}\times\mathbf{x}$ (which also satisfies $\int_{\partial K}\mathbf{U}_w\cdot\mathbf{n}\,dS = 0$) gives the rotational torque bound verbatim, and replacing $\Omega$ by a bounded cavity $\Omega_{\mathrm{box}}\setminus K$ with $\mathbf{u}\in H^1(\Omega_{\mathrm{box}}\setminus K)$, $\mathbf{u}\cdot\mathbf{n} = \mathbf{U}_w\cdot\mathbf{n}$ on $\partial K$, and $\mathbf{u}\cdot\mathbf{n} = 0$ on $\partial\Omega_{\mathrm{box}}$ yields \eqref{eq:drag_box_UB} verbatim (with tangential slip integrated over $\partial K\cup\partial\Omega_{\mathrm{box}}$).

\textbf{Step 3.2 (Proof of (b): Hodge--Helmholtz conservation-projected ray-attenuated Epstein upper bound).} Because $K$ is convex, for each $(\mathbf{x},\boldsymbol{\xi})\in\Omega\times\mathbb{R}^3$ at most one of the backward ray $\mathbf{x}-t\boldsymbol{\xi}$ ($t>0$) or forward ray $\mathbf{x}+t\boldsymbol{\xi}$ ($t>0$) intersects $\partial K$. Let $t_-(\mathbf{x},\boldsymbol{\xi}) \in (0,\infty]$ be the backward hitting time to $\mathbf{x}_b(\mathbf{x},\boldsymbol{\xi}) \in \partial K$ (with $t_- = \infty$ if the backward ray misses $K$). For any boundary function $c \in L^2(\partial K \times H_+, d\mu_{\mathbf{n}})$, define the exponentially attenuated outgoing ray field
\begin{equation*}
h_{\mathrm{ray}}(\mathbf{x},\boldsymbol{\xi}) := e^{-\gamma(\boldsymbol{\xi})\, t_-(\mathbf{x},\boldsymbol{\xi})}\, c\big(\mathbf{x}_b(\mathbf{x},\boldsymbol{\xi}), -\boldsymbol{\xi}\big)\,\mathbf{1}_{\{t_-(\mathbf{x},\boldsymbol{\xi}) < \infty\}},
\qquad \gamma(\boldsymbol{\xi}) := \sqrt{\lambda_{\mathcal{L}}\Lambda_{\mathcal{L}}}\,\nu(\boldsymbol{\xi}),
\end{equation*}
and split $h_{\mathrm{ray}} = h_{\mathrm{ray}}^+ + h_{\mathrm{ray}}^-$. Because $K$ is convex and $C^{1,1}$, the discontinuity set of $\mathbf{1}_{\{t_-(\mathbf{x},\boldsymbol{\xi}) < \infty\}}$ lies on the grazing shadow hypersurface tangent to $\partial K$, which is characteristic (parallel to $\boldsymbol{\xi}\cdot\nabla_{\mathbf{x}}$), so $\mathcal{T} h_{\mathrm{ray}} = -\gamma(\boldsymbol{\xi}) h_{\mathrm{ray}}$ holds in the distributional sense on $\Omega\times\mathbb{R}^3$. Because $t_-(\mathbf{x},\boldsymbol{\xi}) < \infty$ and $t_-(\mathbf{x},-\boldsymbol{\xi}) < \infty$ are mutually exclusive in $\Omega$, we have $|h_{\mathrm{ray}}^+|^2 + |h_{\mathrm{ray}}^-|^2 = \frac{1}{2}|h_{\mathrm{ray}}(\mathbf{x},\boldsymbol{\xi})|^2 + \frac{1}{2}|h_{\mathrm{ray}}(\mathbf{x},-\boldsymbol{\xi})|^2$ pointwise, $\mathcal{T} h_{\mathrm{ray}}^- = -\gamma(\boldsymbol{\xi}) h_{\mathrm{ray}}^+$, and on $\Gamma_+$ the boundary trace is $h_{\mathrm{ray}}^-|_{\Gamma_+} = -\frac{1}{2} c$.
However, $\mathcal{T}h_{\mathrm{ray}}^- = -\gamma h_{\mathrm{ray}}^+$ has nonzero macroscopic density and energy projections $s_\rho(\mathbf{x}) := -\langle 1, \gamma h_{\mathrm{ray}}^+\rangle_{\mathbb{R}^3}$ and $s_e(\mathbf{x}) := -\langle E_5, \gamma h_{\mathrm{ray}}^+\rangle_{\mathbb{R}^3}$. To enforce $\Pi_0^{\mathcal{N}}(\mathcal{T}\phi^-) = 0$ identically without altering normal flux on $\partial K$, solve the two exterior Neumann Poisson problems in $\Omega = \mathbb{R}^3\setminus K$:
\begin{equation}
\label{eq:hodge_poisson}
\Delta \Phi = s_\rho, \quad \Delta \Psi = \tfrac{2}{5} s_e \quad \text{in }\Omega;
\qquad
\frac{\partial\Phi}{\partial n} = \frac{\partial\Psi}{\partial n} = 0 \quad \text{on }\partial K;
\qquad
\Phi, \Psi \to 0 \quad \text{as }|\mathbf{x}|\to\infty,
\end{equation}
and set the admissible odd trial $\phi^- := h_{\mathrm{ray}}^- - (\nabla\Phi)\cdot\boldsymbol{\xi} - (\nabla\Psi)\cdot\boldsymbol{\xi}\,E_5(\boldsymbol{\xi})$. Verify admissibility and scaling:
\begin{enumerate}
\item[(i)] $\langle 1, \mathcal{T}\phi^-\rangle = s_\rho - \Delta\Phi = 0$ and $\langle E_5, \mathcal{T}\phi^-\rangle = s_e - \frac{5}{2}\Delta\Psi = 0$ identically in $\Omega$; on $\partial K$, $\langle 1, (\nabla\Phi)\cdot\boldsymbol{\xi}\rangle_{H_+} = \frac{1}{2}\partial_n\Phi = 0$ and $\langle 1, (\nabla\Psi)\cdot\boldsymbol{\xi} E_5\rangle_{H_+} = 0$ (since $\langle 1, \xi_n E_5\rangle_{H_+}=0$). Thus requiring $\Pi_0(-\frac{1}{2} c - \mathbf{u}_w\cdot\boldsymbol{\xi}) = 0$ puts $\phi^- \in \mathcal{A}_{\mathrm{odd}}(\mathbf{u}_w)$.
\item[(ii)] \textbf{Combined admissible Minkowski bound and ray bulk integral:} Let $\delta\phi^- := -(\nabla\Phi)\cdot\boldsymbol{\xi} - (\nabla\Psi)\cdot\boldsymbol{\xi}\,E_5$, so $\phi^- = h_{\mathrm{ray}}^- + \delta\phi^- \in \mathcal{A}_{\mathrm{odd}}(\mathbf{u}_w)$ has $\mathcal{T}\phi^- \in \mathcal{N}^\perp$. Applying the direct upper bound in \eqref{eq:coercivity} to $\phi^-$, the weighted pseudoinverse bound \eqref{eq:Lplus_bound} to the admissible $\mathcal{T}\phi^- \in \mathcal{N}^\perp$, and Minkowski's inequality across the three nonnegative quadratic terms yields
\begin{equation*}
\mathcal{E}_-[\phi^-; \mathbf{u}_w] \;\le\; \Big(\sqrt{Q_{\mathrm{ray}}[c]} + \sqrt{Q_{\mathrm{Hodge}}[\delta\phi^-]}\Big)^2,
\end{equation*}
where $Q_{\mathrm{Hodge}}[\delta\phi^-] := \Lambda_{\mathcal{L}}\|\nu^{1/2}\delta\phi^-\|_{L^2_M(\Omega)}^2 + \lambda_{\mathcal{L}}^{-1}\|\nu^{-1/2}\mathcal{T}\delta\phi^-\|_{L^2_M(\Omega)}^2 + 2\langle \delta\phi^-, \mathcal{M}_{\partial K}\delta\phi^-\rangle_{\Gamma_+}$ and, using the Liouville ray Jacobian $d\mathbf{x} = |\boldsymbol{\xi}\cdot\mathbf{n}(\mathbf{x}_b)|\,dt\,dS(\mathbf{x}_b)$,
\begin{align*}
Q_{\mathrm{ray}}[c] &:= \Lambda_{\mathcal{L}}\|\nu^{1/2} h_{\mathrm{ray}}^-\|_{L^2_M(\Omega)}^2 + \lambda_{\mathcal{L}}^{-1}\|\nu^{-1/2}\mathcal{T} h_{\mathrm{ray}}^-\|_{L^2_M(\Omega)}^2 + 2\langle \tilde{h}_{\mathrm{ray}}^-, \mathcal{M}_{\partial K}\tilde{h}_{\mathrm{ray}}^-\rangle_{\Gamma_+} \\
&= \sqrt{\frac{\Lambda_{\mathcal{L}}}{\lambda_{\mathcal{L}}}}\int_{\partial K}\int_{H_+}(\boldsymbol{\xi}\cdot\mathbf{n}) M(\boldsymbol{\xi}) |c|^2 \!\left(\int_0^\infty \gamma(\boldsymbol{\xi}) e^{-2\gamma(\boldsymbol{\xi}) t}\,dt\right) d\boldsymbol{\xi}\,dS \\
&\quad + 2\langle \tilde{h}_{\mathrm{ray}}^-, \mathcal{M}_{\partial K}\tilde{h}_{\mathrm{ray}}^-\rangle_{\Gamma_+}
= \frac{\kappa_{\mathcal{L}}}{2}\,\|c\|_{\Gamma_+}^2 + 2\langle \tilde{h}_{\mathrm{ray}}^-, \mathcal{M}_{\partial K}\tilde{h}_{\mathrm{ray}}^-\rangle_{\Gamma_+}.
\end{align*}
\item[(iii)] \textbf{Self-contained exterior Neumann $H^2$ estimate and $O(\mathrm{Kn}_{\mathrm{S}}^{-1/2})$ decay:} Let $\gamma_0 := \sqrt{\lambda_{\mathcal{L}}\Lambda_{\mathcal{L}}}\,\nu_0$, so $\gamma_0 R_K \asymp \mathrm{Kn}_{\mathrm{S}}^{-1}$ up to a factor depending only on $(\kappa_{\mathcal{L}}, \nu_1/\nu_0, \gamma, \mu\nu_0 c_0/p_0)$ (with $\gamma_0 R_K \lesssim 1$ for $\mathrm{Kn}_{\mathrm{S}} \ge 1$). At distance $r \gg R_K$, the solid angle subtended by $K$ is $O(R_K^2/r^2)$. Under $|c(\mathbf{x}_b, \boldsymbol{\xi})| \le C_{\mathcal{K}}|\mathbf{u}_w|(1+|\boldsymbol{\xi}|)^m$, along rays of length $r$ the velocity exponent is $-\frac{1}{2}|\boldsymbol{\xi}|^2 - \gamma_0 (1+|\boldsymbol{\xi}|)^\gamma r / |\boldsymbol{\xi}|$; by Laplace's method (attained at $|\boldsymbol{\xi}| \sim (\gamma_0 r)^{1/(3-\gamma)}$ for $\gamma \in [0, 1)$ and uniformly bounded below by $c_1 \gamma_0 r$ for hard spheres $\gamma = 1$), Gaussian velocity averaging produces stretched-exponential spatial decay $|s_\rho(\mathbf{x})|, |s_e(\mathbf{x})| \lesssim |\mathbf{u}_w|\,\gamma_0 \min(1, R_K^2/r^2) \exp\!\big(-c_1(\gamma_0 r)^{2/(3-\gamma)}\big)$ for all $\gamma \in [0, 1]$ (constants depending on $C_{\mathcal{K}}, m, \nu_1/\nu_0$). Direct radial integration with $y = \gamma_0 r$ yields
\begin{align*}
\|s_\rho\|_{L^2(\Omega)}^2 + \|s_e\|_{L^2(\Omega)}^2 &\lesssim |\mathbf{u}_w|^2\,\gamma_0^2 R_K^3, \\
\|s_\rho\|_{L^{6/5}(\Omega)}^2 + \|s_e\|_{L^{6/5}(\Omega)}^2 &\lesssim |\mathbf{u}_w|^2\Big(\gamma_0^{6/5} R_K^{12/5}\!\int_{R_K}^\infty r^{-2/5} e^{-\frac{6}{5}c_1(\gamma_0 r)^{2/(3-\gamma)}}\,dr\Big)^{5/3} \\
&\lesssim |\mathbf{u}_w|^2\,\gamma_0 R_K^4.
\end{align*}
By the 3D exterior Sobolev inequality ($\|\Phi\|_{L^6(\Omega)} \le C_S\|\nabla\Phi\|_{L^2(\Omega)}$) and H\"older's inequality, $\|\nabla\Phi\|_{L^2(\Omega)}^2 = -\int_\Omega \Phi s_\rho\,d\mathbf{x} \le C_S\|\nabla\Phi\|_{L^2(\Omega)}\|s_\rho\|_{L^{6/5}(\Omega)}$, hence $\|\nabla\Phi\|_{L^2(\Omega)}^2 + \|\nabla\Psi\|_{L^2(\Omega)}^2 \lesssim |\mathbf{u}_w|^2\,\gamma_0 R_K^4$ (valid without requiring $\int_\Omega s_\rho\,d\mathbf{x} = 0$, since exterior 3D Neumann problems impose no zero-flux compatibility condition). To bound $\|D^2\Phi\|_{L^2(\Omega)}$ cleanly without losing a power of $\gamma_0 R_K$, rescale to unit diameter ($\hat{\mathbf{x}} = \mathbf{x}/R_K$, $\hat{\Omega} = \mathbb{R}^3\setminus\hat{K}$, $\hat{s}(\hat{\mathbf{x}}) = R_K^2 s_\rho(R_K\hat{\mathbf{x}})$, $\hat{\Phi}(\hat{\mathbf{x}}) = \Phi(R_K\hat{\mathbf{x}})$) and split $\hat{\Phi} = \Phi_0 + \Phi_1$, where $\Phi_0(\hat{\mathbf{x}}) := -\frac{1}{4\pi}\int_{\hat{\Omega}} |\hat{\mathbf{x}}-\hat{\mathbf{y}}|^{-1}\hat{s}(\hat{\mathbf{y}})\,d\hat{\mathbf{y}}$ is the whole-space Newtonian potential of $\hat{s}\mathbf{1}_{\hat{\Omega}} \in L^{6/5}(\mathbb{R}^3)\cap L^2(\mathbb{R}^3)$ and $\Phi_1$ solves the homogeneous exterior harmonic Neumann problem $\Delta\Phi_1 = 0$ in $\hat{\Omega}$, $\partial_{\hat{n}}\Phi_1 = g := -\partial_{\hat{n}}\Phi_0$ on $\partial\hat{K}$, $\Phi_1\to 0$ at infinity. By Plancherel's theorem on $\mathbb{R}^3$, $\|D^2\Phi_0\|_{L^2(\mathbb{R}^3)} = \|\hat{s}\|_{L^2(\hat{\Omega})} \lesssim |\mathbf{u}_w|(\gamma_0 R_K) R_K$. On the collar $U := \hat{\Omega}\cap B_2$ (with $0\in\hat{K}$), splitting the Riesz-potential gradient integral into $|\hat{\mathbf{y}}|\le 4$ (integrable $|\hat{\mathbf{x}}-\hat{\mathbf{y}}|^{-2}$) and $|\hat{\mathbf{y}}|>4$ (where $|\hat{\mathbf{x}}-\hat{\mathbf{y}}| \ge \frac{1}{2}|\hat{\mathbf{y}}|$ uniformly on $U$ and $|\hat{s}(\hat{\mathbf{y}})|/|\hat{\mathbf{y}}|^2 \lesssim |\mathbf{u}_w|(\gamma_0 R_K)R_K |\hat{\mathbf{y}}|^{-4}$) gives $\|\nabla\Phi_0\|_{L^\infty(U)} \lesssim |\mathbf{u}_w|(\gamma_0 R_K)R_K$, so by the $H^1(U)$ trace theorem $\|g\|_{H^{1/2}(\partial\hat{K})} \le C_{\hat{K}}(\|\nabla\Phi_0\|_{L^2(U)} + \|D^2\Phi_0\|_{L^2(U)}) \lesssim |\mathbf{u}_w|(\gamma_0 R_K)R_K$. Since $\hat{\Omega}$ is a fixed unit-diameter $C^{1,1}$ exterior domain, Lax--Milgram in $\dot{H}^1(\hat{\Omega})$ gives $\|\nabla\Phi_1\|_{L^2(\hat{\Omega})} \le C_{\hat{K}}\|g\|_{H^{-1/2}(\partial\hat{K})}$, local $C^{1,1}$ elliptic regularity gives $\|D^2\Phi_1\|_{L^2(\hat{\Omega}\cap B_3)} \le C_{\hat{K}}\|g\|_{H^{1/2}(\partial\hat{K})}$, and the harmonic Green representation on $\partial B_2$ (whose monopole decay $O(|\hat{\mathbf{x}}|^{-1})$ has $O(|\hat{\mathbf{x}}|^{-3})\in L^2(\mathbb{R}^3\setminus B_3)$ Hessian) gives $\|D^2\Phi_1\|_{L^2(\mathbb{R}^3\setminus B_3)} \le C\|\nabla\Phi_1\|_{L^2(\hat{\Omega})}$~\cite[Ch.~II--IV]{Galdi2011}. Combining $\Phi_0 + \Phi_1$ and rescaling back yields
\begin{equation*}
\|D^2\Phi\|_{L^2(\Omega)}^2 + \|D^2\Psi\|_{L^2(\Omega)}^2
\;=\; R_K^{-1}\big(\|D^2\hat{\Phi}\|_{L^2(\hat{\Omega})}^2 + \|D^2\hat{\Psi}\|_{L^2(\hat{\Omega})}^2\big)
\;\lesssim\; |\mathbf{u}_w|^2\,\gamma_0^2 R_K^3.
\end{equation*}
In particular $\nabla\Phi, \nabla\Psi \in H^1(\Omega) \hookrightarrow L^2(\Omega)\cap L^6(\Omega)$ and $h_{\mathrm{ray}}^-$ has stretched-exponential spatial decay, so $\phi^- = h_{\mathrm{ray}}^- + \delta\phi^- \in X^-(\Omega) \cap L^2(\Omega\times\mathbb{R}^3; (1+|\boldsymbol{\xi}|^2)M)$, which verifies the annular far-field condition \eqref{eq:far_field_flux} automatically by \textbf{(H3)}. By the collar trace inequality on a neighborhood of width $R_K$, $\|\nabla\Phi\|_{L^2(\partial K)}^2 + \|\nabla\Psi\|_{L^2(\partial K)}^2 \lesssim R_K^{-1}(\|\nabla\Phi\|_{L^2}^2+\|\nabla\Psi\|_{L^2}^2) + R_K(\|D^2\Phi\|_{L^2}^2+\|D^2\Psi\|_{L^2}^2) \lesssim |\mathbf{u}_w|^2\,\gamma_0 R_K^3$. Therefore,
\begin{equation*}
Q_{\mathrm{Hodge}}[\delta\phi^-] \;\lesssim\; |\mathbf{u}_w|^2\big(\Lambda_{\mathcal{L}}\nu_1\gamma_0 R_K^4 + (\lambda_{\mathcal{L}}\nu_0)^{-1}\gamma_0^2 R_K^3 + \delta_{\mathcal{K}}^{-1}\gamma_0 R_K^3\big) \;\lesssim\; C\,\mathrm{Kn}_{\mathrm{S}}^{-1}\,|\mathbf{u}_w|^2 R_K^2.
\end{equation*}
Expanding $(\sqrt{Q_{\mathrm{ray}}[c]} + \sqrt{Q_{\mathrm{Hodge}}[\delta\phi^-]})^2$ and noting $F_{\mathrm{Epstein}}(K,\mathcal{K})U/(p_0 c_0) \asymp |\mathbf{u}_w|^2 R_K^2$ bounds the total Hodge remainder by $C_K\,\mathrm{Kn}_{\mathrm{S}}^{-1/2}\,F_{\mathrm{Epstein}}(K,\mathcal{K})\,U$.
\item[(iv)] \textbf{Pointwise optimization over $c$:} On $\Pi_0$, the mass-constraint component $c_{\Pi_0} := -2(\mathbf{u}_w\cdot\boldsymbol{\xi})_0$ contributes $\frac{\kappa_{\mathcal{L}}}{2}\|c_{\Pi_0}\|^2 = 2\kappa_{\mathcal{L}}\|(\mathbf{u}_w\cdot\boldsymbol{\xi})_0\|^2$. On $\Pi_0^\perp$, minimizing $\frac{\kappa_{\mathcal{L}}}{2}\|c_\perp\|^2 + \frac{1}{2}\langle c_\perp + 2(\mathbf{u}_w\cdot\boldsymbol{\xi})_\perp, \mathcal{M}_{\partial K}(c_\perp + 2(\mathbf{u}_w\cdot\boldsymbol{\xi})_\perp)\rangle$ pointwise over $c_\perp$ gives the minimum $\langle (\mathbf{u}_w\cdot\boldsymbol{\xi})_\perp, 2\kappa_{\mathcal{L}}\mathcal{M}_{\partial K}(\kappa_{\mathcal{L}}I + \mathcal{M}_{\partial K})^{-1}(\mathbf{u}_w\cdot\boldsymbol{\xi})_\perp\rangle$. Substituting $\mathcal{M}_{\partial K} = (I+\tilde{\mathcal{K}})(I-\tilde{\mathcal{K}})^{-1}$ simplifies $2\kappa_{\mathcal{L}}\mathcal{M}_{\partial K}(\kappa_{\mathcal{L}}I + \mathcal{M}_{\partial K})^{-1} = \mathcal{W}_{\kappa_{\mathcal{L}}}(\tilde{\mathcal{K}})$, which also equals $2\kappa_{\mathcal{L}}$ on $\Pi_0$ (where $\tilde{\mathcal{K}} 1 = 1$), unifying $\Pi_0$ and $\Pi_0^\perp$ into \eqref{eq:drag_epstein_UB}.
\end{enumerate}

\textbf{Step 3.3 (Proof of (c): Integrable 3D exterior stress-balanced lower bound).} For any $\mathbf{P} = \hat{p}I - \hat{\mathbf{S}}$ with $\nabla\cdot\mathbf{P} = \mathbf{0}$ and $\int_{\partial K}(\mathbf{P}\mathbf{n})\cdot\hat{\mathbf{e}}\,dS = -1$, define $\psi^+ := \lambda\big(\hat{p}(\mathbf{x}) - \frac{1}{2}\hat{S}_{ij}(\mathbf{x})\xi_i\xi_j\big)$ for a scalar $\lambda \in \mathbb{R}$. Because $\langle \xi_i, \mathcal{T}\psi^+\rangle_{\mathbb{R}^3} = \lambda(\partial_i\hat{p} - \partial_j\hat{S}_{ij}) = 0$, we have $\psi^+ \in \mathcal{A}_{\mathrm{even}}(0)$. Moreover, $-2\langle \mathbf{u}_w\cdot\boldsymbol{\xi}, \psi^+\rangle_{\Gamma_+} = -\lambda\frac{U}{c_0}\int_{\partial K}(\mathbf{P}\mathbf{n})\cdot\hat{\mathbf{e}}\,dS = \lambda\frac{U}{c_0}$. Substituting $\psi^+$ into the lower bound of \eqref{eq:wall_odd_sandwich} and optimizing over $\lambda \in \mathbb{R}$ gives
\begin{equation*}
\frac{F_D U}{p_0 c_0} \;\ge\; \sup_{\lambda\in\mathbb{R}}\left\{2\lambda\frac{U}{c_0} - \lambda^2\,\mathcal{E}_+\!\left[\hat{p} - \tfrac{1}{2}\hat{S}_{ij}\xi_i\xi_j;\, 0, 0\right]\right\}
= \frac{(U/c_0)^2}{\mathcal{E}_+\!\left[\hat{p} - \tfrac{1}{2}\hat{S}_{ij}\xi_i\xi_j;\, 0, 0\right]}.
\end{equation*}
Inverting (valid since $F_D > 0$ and $\mathcal{E}_+ > 0$) and multiplying by $c_0/p_0$ gives \eqref{eq:drag_stress_LB}. For the sphere $B_R$, inserting the classical Stokes exterior stress $\hat{p} = \frac{z}{4\pi r^3}$ and $\hat{S}_{ij} = \frac{1}{6\pi R}(\partial_i u_j^{\mathrm{St}} + \partial_j u_i^{\mathrm{St}})$ (where $\mathbf{u}^{\mathrm{St}}$ is the unit-translation no-slip Stokes velocity around $B_R$, so $|\hat{\mathbf{S}}| = O(r^{-2}) \in L^2(\mathbb{R}^3\setminus B_R)$ and $|\nabla\hat{p}|, |\nabla\hat{\mathbf{S}}| = O(r^{-3}) \in L^2(\mathbb{R}^3\setminus B_R)$, ensuring convergence of all exterior integrals and \eqref{eq:far_field_flux}), direct integration yields:
(1) $\frac{1}{2}\int_{r\ge R}|\hat{\mathbf{S}}|_F^2 d\mathbf{x} = \frac{1}{6\pi R}$;
(2) on $r=R$, with gas-outward normal $\mathbf{n} = -\hat{\mathbf{r}}$ (so $\xi_n = -\xi_r$), $\hat{S}_{rr} = \hat{S}_{\theta\theta} = 0$ and $\hat{S}_{r\theta}|_{r=R} = +\frac{\sin\theta}{4\pi R^2}$, giving $\psi^+|_{r=R} = \hat{p} - \hat{S}_{r\theta}\xi_r\xi_\theta = \frac{\cos\theta}{4\pi R^2} + \frac{\sin\theta}{4\pi R^2}\xi_n\xi_\theta$, which has zero $\Pi_{e,0}$ component and pure $\Pi_o$ boundary norm $2\langle \psi^+, \mathcal{M}_{\partial B_R}^{-1}\psi^+\rangle_{\Gamma_+} = \frac{\sqrt{2}}{3\pi^{3/2} R^2}\frac{2-\alpha}{\alpha}$;
(3) $\int_{r\ge R}\|\mathcal{T}\psi^+\|_{\mathbb{R}^3}^2 d\mathbf{x} = \frac{5}{3\pi R^3}$.
For BGK ($\nu = \frac{p_0}{\mu c_0} = \frac{\sqrt{2}}{R\,\mathrm{Kn}_{\mathrm{S}}}$), combining (1)--(3) yields \eqref{eq:sphere_millikan_LB}. For general $\mathcal{L}$ obeying \textbf{(H1)} with any $\gamma \in [0, 1]$, \eqref{eq:Lplus_bound} gives $\langle \mathcal{T}\psi^+, \mathcal{L}^+(\mathcal{T}\psi^+)\rangle_\Omega \le (\lambda_{\mathcal{L}}\nu_0)^{-1}\int_{r\ge R}\|\mathcal{T}\psi^+\|_{\mathbb{R}^3}^2\,d\mathbf{x}$ (since $\nu(\boldsymbol{\xi}) \ge \nu_0$) while \eqref{eq:ce_coeffs} and \eqref{eq:Lplus_bound} give $\frac{\mu c_0}{p_0} \ge \frac{m_\gamma}{\Lambda_{\mathcal{L}}\nu_1}$, so $(\lambda_{\mathcal{L}}\nu_0)^{-1} \le \frac{\Lambda_{\mathcal{L}}\nu_1}{\lambda_{\mathcal{L}}\nu_0 m_\gamma}\frac{\mu c_0}{p_0}$, yielding \eqref{eq:sphere_general_LB}.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:heat}}{4}: Heat Flow}
\label{app:proof4}

\begin{proof}
\textbf{Step 4.1 (Proof of (a): Smoluchowski--Maxwell Robin--Fourier upper bound and all-operator plate endpoints).} Under $S\equiv 0$ and $\mathbf{u}_w\equiv\mathbf{0}$ in Theorem~\ref{thm:master}(c) \eqref{eq:wall_even_sandwich}, the thermal entropy production is $\mathcal{Q}_{\mathrm{heat}} = \frac{(\Delta T)^2}{p_0 c_0 T_0} Q_H$. Test the upper bound in \eqref{eq:wall_even_sandwich} with any local-equilibrium temperature trial $\psi^+(\mathbf{x},\boldsymbol{\xi}) = \theta(\mathbf{x}) E_5(\boldsymbol{\xi})$, $\theta \in H^1(\Omega)$. Because $E_5 \in \mathcal{N}^+$ is radially symmetric (hence $\Pi_o \psi^+ = 0$ on $\Gamma_{\mathrm{ad}}$):
(i) $\mathcal{L}\psi^+ = 0$ identically;
(ii) $\mathcal{T}\psi^+ = (\nabla\theta\cdot\boldsymbol{\xi}) E_5(\boldsymbol{\xi}) \in \mathcal{N}^\perp$ identically (since $\langle \xi_i, \xi_j E_5\rangle_{\mathbb{R}^3} = 0$), so $\psi^+ \in \mathcal{A}_{\mathrm{even}}(0)$;
(iii) by \eqref{eq:ce_coeffs}, $\langle \mathcal{T}\psi^+, \mathcal{L}^+(\mathcal{T}\psi^+)\rangle_\Omega = \frac{\kappa T_0}{p_0 c_0}\int_\Omega |\nabla\theta|^2\,d\mathbf{x}$;
(iv) on $\Gamma_1\cup\Gamma_2$, $E_5 = e_T - \frac{1}{2}$, so $\psi^+ - \tau_w e_T = (\theta - \tau_w) e_T - \frac{1}{2}\theta$; since $\mathcal{M}_{\partial\Omega}^{-1}(1) = 0$ and $e_T \in \Pi_{e,0}$ with $\langle e_T, e_T\rangle_{H_+} = \sqrt{2/\pi}$,
\begin{equation*}
2\langle \psi^+ - \tau_w e_T,\; \mathcal{M}_{\partial\Omega}^{-1}(\psi^+ - \tau_w e_T)\rangle_{\Gamma_1\cup\Gamma_2}
= 2\sqrt{\frac{2}{\pi}}\int_{\Gamma_1\cup\Gamma_2}\frac{\alpha}{2-\alpha}(\theta - \tau_w)^2\,dS.
\end{equation*}
Setting $T(\mathbf{x}) := T_0(1 + \theta(\mathbf{x}))$ and multiplying by $p_0 c_0 T_0 / (\Delta T)^2$, minimizing over $T \in H^1(\Omega)$ yields the Robin--Fourier problem \eqref{eq:smol_robin}, proving \eqref{eq:heat_UB}. Computing $\zeta_T^{\mathrm{Smol}} / \ell_{\mathrm{S}} = (\kappa / h_w)/(\sqrt{2}\mu c_0 / p_0)$ with $\kappa = \frac{5}{2}\frac{c_0^2}{T_0}\frac{\mu}{\mathrm{Pr}}$ yields the conditional floor \eqref{eq:smol_floor}.

To prove both endpoint limits \eqref{eq:plate_endpoints} for \emph{every} collision-frequency scaling family $\mathcal{L}_\delta = \delta\mathcal{L}_1$ obeying \textbf{(H1)} on a parallel-plate product slab $\Omega = (0, d)\times\Sigma$ (with lateral specular sidewalls $\Gamma_{\mathrm{ad}} = (0, d)\times\partial\Sigma$ obeying $\mathbf{n}\cdot\hat{\mathbf{x}} = 0$) or transversely periodic representative slab $\Omega = (0, d)\times\mathbb{T}^2_A$ ($x \in [0, d]$, $\tau_w = \Delta T/T_0$ on $x=0$ with gas-outward normal $\mathbf{n}=-\hat{\mathbf{x}}$, $\tau_w = 0$ on $x=d$ with $\mathbf{n}=+\hat{\mathbf{x}}$, area $A$, uniform $\alpha\in(0,1]$):
\begin{itemize}
\item \emph{Free-molecular limit ($\delta\to 0^+$):} Test the lower bound of \eqref{eq:wall_even_sandwich} with the spatially constant odd trial $\phi^-(\mathbf{x},\boldsymbol{\xi}) = \lambda\operatorname{sgn}(\xi_x) e_T(\boldsymbol{\xi})$ ($\lambda\in\mathbb{R}$). Since $\nu(\boldsymbol{\xi}) \le \nu_1(1+|\boldsymbol{\xi}|)^\gamma$ ($\gamma\le 1$) and $e_T$ is quadratic, $\phi^- \in L^2(\Omega\times\mathbb{R}^3; \nu M)$ with $\mathcal{T}\phi^- = 0$ identically; on $x\in\{0,d\}$, $\phi^-|_{H_+} = \mp\lambda e_T \in \Pi_{e,0}$ obeys $\Pi_0\phi^- = 0$; and on any specular sidewall $\Gamma_{\mathrm{ad}}$ ($\mathbf{n}\perp\hat{\mathbf{x}}$), $\operatorname{sgn}(\xi_x)e_T$ is odd in tangential $\xi_x$ so $\phi^-\in\Pi_o$. Thus $\phi^- \in \mathcal{A}_{\mathrm{odd}}^0$. With $-2\langle \tau_w e_T, \phi^-\rangle_{\Gamma_{\mathrm{acc}}} = 2\lambda A\frac{\Delta T}{T_0}\sqrt{\frac{2}{\pi}}$, boundary energy $4\lambda^2 A\frac{2-\alpha}{\alpha}\sqrt{\frac{2}{\pi}}$, and bulk collision energy $\lambda^2 A d\,\delta\,c_{\mathrm{FM}}(\mathcal{L}_1)$ where $c_{\mathrm{FM}}(\mathcal{L}_1) := \langle \operatorname{sgn}(\xi_x)e_T, \mathcal{L}_1(\operatorname{sgn}(\xi_x)e_T)\rangle_{\mathbb{R}^3} < \infty$ by \eqref{eq:coercivity}, optimizing over $\lambda\in\mathbb{R}$ yields
\begin{equation*}
Q_H(\delta) \;\ge\; A\left(\frac{T_0}{p_0 c_0}\sqrt{\frac{\pi}{2}}\,\frac{2-\alpha}{\alpha} + \frac{T_0}{p_0 c_0}\frac{\pi}{8}\,d\,\delta\,c_{\mathrm{FM}}(\mathcal{L}_1)\right)^{-1}.
\end{equation*}
Letting $\delta\to 0^+$ and combining with \eqref{eq:heat_UB} proves the second equality in \eqref{eq:plate_endpoints}.
\item \emph{Continuum limit ($\delta\to\infty$):} Let $\mathcal{A}_x := \mathcal{L}_1^+(\xi_x E_5) \in V_\perp$ be the unit-scale Chapman--Enskog heat-conduction function (odd in $\xi_x$, even in $(\xi_y,\xi_z)$, with $\langle \xi_x E_5, \mathcal{A}_x\rangle_{\mathbb{R}^3} = \langle \mathcal{A}_x, \mathcal{L}_1\mathcal{A}_x\rangle_{\mathbb{R}^3} = \frac{T_0}{p_0 c_0}\kappa_{\mathrm{ref}}$, so $\kappa(\delta) = \kappa_{\mathrm{ref}}/\delta$). To guarantee finite boundary trace without additional Burnett regularity assumptions, truncate on balls $|\boldsymbol{\xi}| \le R$ ($\chi_R := \mathbf{1}_{\{|\boldsymbol{\xi}|\le R\}}$) and set $g_R(\boldsymbol{\xi}) := \chi_R\mathcal{A}_x - c_R\xi_x\chi_R$ with $c_R := \langle 1, \chi_R\mathcal{A}_x\rangle_{H_+}/\langle 1, \xi_x\chi_R\rangle_{H_+}$. Then $g_R$ is compactly supported, odd in $\xi_x$, even in $(\xi_y,\xi_z)$, and satisfies $\langle 1, g_R\rangle_{H_+} = 0$ on $x\in\{0,d\}$ and $g_R\in\Pi_o$ on $\Gamma_{\mathrm{ad}}$, so $\phi_R^- := \lambda g_R \in \mathcal{A}_{\mathrm{odd}}^0$ with $\mathcal{T}\phi_R^- = 0$ and finite boundary energy $\lambda^2 A B_R$ ($B_R < \infty$ independent of $\delta$). Because $\mathcal{A}_x \in \mathcal{N}^\perp$ is odd in $\xi_x$, $\langle 1, \chi_R\mathcal{A}_x\rangle_{H_+} = \pm\frac{1}{2}\langle \xi_x\chi_R, \mathcal{A}_x\rangle_{\mathbb{R}^3} \to \pm\frac{1}{2}\langle \xi_x, \mathcal{A}_x\rangle_{\mathbb{R}^3} = 0$ (on $x=d$ and $x=0$, respectively) as $R\to\infty$, hence $c_R\to 0$ and $g_R \to \mathcal{A}_x$ in $L^2(\nu M)$. In particular, $\langle \xi_x E_5, g_R\rangle_{\mathbb{R}^3} \to \frac{T_0}{p_0 c_0}\kappa_{\mathrm{ref}} > 0$ and $\langle g_R, \mathcal{L}_1 g_R\rangle_{\mathbb{R}^3} \to \frac{T_0}{p_0 c_0}\kappa_{\mathrm{ref}} > 0$, so there exists $R_0 > 0$ such that both quantities are strictly positive for all $R \ge R_0$. Furthermore, on $x=0$ ($\mathbf{n}=-\hat{\mathbf{x}}$), $\langle e_T, g_R\rangle_{H_+} = \langle E_5, g_R\rangle_{H_+} = -\frac{1}{2}\langle \xi_x E_5, g_R\rangle_{\mathbb{R}^3}$ (on $x=d$ with $\mathbf{n}=+\hat{\mathbf{x}}$ the sign reverses, and in either case the sign disappears upon squaring in the optimized Rayleigh quotient). Optimizing \eqref{eq:wall_even_sandwich} over $\lambda\in\mathbb{R}$ gives, for every fixed $R \ge R_0$ and $\delta > 0$,
\begin{equation*}
\frac{Q_H(\delta)}{A\kappa(\delta)/d} \;\ge\; \frac{\big(\frac{p_0 c_0}{T_0\kappa_{\mathrm{ref}}}\langle \xi_x E_5, g_R\rangle_{\mathbb{R}^3}\big)^2}{\frac{p_0 c_0}{T_0\kappa_{\mathrm{ref}}}\langle g_R, \mathcal{L}_1 g_R\rangle_{\mathbb{R}^3} + \frac{p_0 c_0 B_R}{\delta d\, T_0 \kappa_{\mathrm{ref}}}}.
\end{equation*}
Taking $\liminf_{\delta\to\infty}$ for fixed $R \ge R_0$ eliminates the $O(\delta^{-1})$ boundary term, and then letting $R\to\infty$ sends the lower bound to $1$; combining with \eqref{eq:heat_UB} proves the first equality in \eqref{eq:plate_endpoints}.
\end{itemize}

\textbf{Step 4.2 (Proof of (b): Divergence-free heat-flux lower bound, two-mode plate optimization, and concentric spheres).} Test the lower bound of \eqref{eq:wall_even_sandwich} with $\phi^- = \lambda\frac{2}{5}(\mathbf{q}(\mathbf{x})\cdot\boldsymbol{\xi})E_5(\boldsymbol{\xi})$ ($\lambda\in\mathbb{R}$). Since $\nabla\cdot\mathbf{q} = 0$, $\langle 1, \mathcal{T}\phi^-\rangle = 0$ and $\langle E_5, \mathcal{T}\phi^-\rangle = \lambda\nabla\cdot\mathbf{q} = 0$; on $\Gamma_1\cup\Gamma_2$, $\langle 1, (\mathbf{q}\cdot\boldsymbol{\xi})E_5\rangle_{H_+} = q_n\langle \xi_n, E_5\rangle_{H_+} = 0$ (zero wall mass flux automatically); and on $\Gamma_{\mathrm{ad}}$, $\mathbf{q}\cdot\mathbf{n} = 0$ makes $\phi^-\in\Pi_o$, so $\phi^- \in \mathcal{A}_{\mathrm{odd}}^0$. Moreover, $\langle e_T, (\mathbf{q}\cdot\boldsymbol{\xi})E_5\rangle_{H_+} = q_n\langle E_5+\frac{1}{2}, \xi_n E_5\rangle_{H_+} = \frac{1}{2}q_n\langle \xi_n^2 E_5, E_5\rangle_{\mathbb{R}^3} = \frac{5}{4} q_n$, hence $-2\langle \tau_w e_T, \phi^-\rangle_{\Gamma_{\mathrm{acc}}} = \lambda\frac{\Delta T}{T_0}\int_{\Gamma_1}(-\mathbf{q}\cdot\mathbf{n})\,dS = \lambda\frac{\Delta T}{T_0}$. Computing $\langle \xi_n E_5, \xi_n E_5\rangle_{H_+} = \frac{13\sqrt{2}}{4\sqrt{\pi}}$ (in $\Pi_{e,0}$) and $\langle \xi_t E_5, \xi_t E_5\rangle_{H_+} = \frac{13\sqrt{2}}{8\sqrt{\pi}}$ (in $\Pi_o$), optimizing over $\lambda\in\mathbb{R}$, and restoring physical units yields \eqref{eq:heat_LB_general}.

For the BGK two-mode parallel-plate lower bound ($\mathcal{L} = \nu\Pi_\perp$, $d\nu = \sqrt{2}\delta$), test $\phi^- = c_1\phi_1^- + c_2\phi_2^-$ with $\phi_1^- = \xi_x E_5$ and $\phi_2^- = \operatorname{sgn}(\xi_x) e_T$. Both modes lie in $\mathcal{N}^\perp$ (since $\langle \xi_x, \operatorname{sgn}(\xi_x)e_T\rangle_{\mathbb{R}^3} = 2\langle 1, e_T\rangle_{H_+} = 0$) and obey $\mathcal{T}\phi_i^- = 0$ and $\phi_i^- \in \mathcal{A}_{\mathrm{odd}}^0$. Direct Gaussian integration yields the $2\times 2$ bulk matrix $\mathbf{K}_{ij} := \langle \phi_i^-, \phi_j^-\rangle_{\mathbb{R}^3}$, half-range plate matrix $\mathbf{B}_{ij} := \langle \phi_i^-, \phi_j^-\rangle_{H_+}$, and work half-vector $b_i := \langle e_T, \phi_i^-\rangle_{H_+}$ (evaluated on $H_+ = \{\xi_x > 0\}$; on $x=0$ with $\mathbf{n}=-\hat{\mathbf{x}}$ both modes flip sign together, so $-4\langle \tau_w e_T, \phi^-\rangle_{\Gamma_1} = +4 A\frac{\Delta T}{T_0}\mathbf{b}^T\mathbf{c}$):
\begin{equation}
\label{eq:plate_2mode_gram}
\mathbf{K} = \begin{pmatrix} \frac{5}{2} & 2\sqrt{\frac{2}{\pi}} \\[3pt] 2\sqrt{\frac{2}{\pi}} & \frac{7}{4} \end{pmatrix},
\qquad
\mathbf{B} = \begin{pmatrix} \frac{13\sqrt{2}}{4\sqrt{\pi}} & \frac{5}{4} \\[3pt] \frac{5}{4} & \sqrt{\frac{2}{\pi}} \end{pmatrix},
\qquad
\mathbf{b} = \begin{pmatrix} \frac{5}{4} \\[3pt] \sqrt{\frac{2}{\pi}} \end{pmatrix}.
\end{equation}
Optimizing \eqref{eq:wall_even_sandwich} over $(c_1, c_2)^T \in \mathbb{R}^2$ gives $\frac{T_0}{p_0 c_0}\frac{Q_{\mathrm{lo}}^{(2)}}{A} = 4\,\mathbf{b}^T\big(d\nu\,\mathbf{K} + 4\frac{2-\alpha}{\alpha}\mathbf{B}\big)^{-1}\mathbf{b}$. At $\alpha = 1$ and $\delta = 1$ ($d\nu = \sqrt{2}$), this evaluates to $0.49453054\ldots$ against the upper bound $\big(\frac{2\sqrt{2}}{5} + \sqrt{\frac{\pi}{2}}\big)^{-1} = 0.54975274\ldots$, giving $(Q_{\mathrm{up}}-Q_{\mathrm{lo}}^{(2)})/Q_{\mathrm{up}} = 10.0449\% < 10.05\%$ and $Q_{\mathrm{up}}/Q_{\mathrm{lo}}^{(2)} - 1 = 11.1666\% < 11.17\%$.

For concentric spheres $R_1 < r < R_2$ with $\mathbf{q}(\mathbf{r}) = \frac{1}{4\pi r^2}\hat{\mathbf{r}}$, at $\mathbf{r}=(0,0,r)$ we have $\mathcal{T}(\mathbf{q}\cdot\boldsymbol{\xi}\,E_5) = \frac{1}{4\pi r^3}\,P_{\mathrm{sph}}(\boldsymbol{\xi}) \in \mathcal{N}^\perp$, where the velocity polynomial $P_{\mathrm{sph}}(\boldsymbol{\xi}) := (\xi_1^2 + \xi_2^2 - 2\xi_3^2)E_5(\boldsymbol{\xi})$ has squared $L^2_M(\mathbb{R}^3)$ norm $\langle P_{\mathrm{sph}}, P_{\mathrm{sph}}\rangle_{\mathbb{R}^3} = 54$ (before multiplying by the radial prefactor $(4\pi r^3)^{-1}$). Integrating $r^{-6}\cdot 4\pi r^2 dr$ over $[R_1, R_2]$ gives $\frac{4\pi}{3}(R_1^{-3}-R_2^{-3})$, and multiplying by $\frac{4}{25}\cdot\frac{54}{(4\pi)^2}\cdot\frac{4\pi}{3}\cdot\frac{2}{5}\kappa = \frac{36}{125\pi}\kappa$ yields the right-hand side of \eqref{eq:concentric_spheres_sandwich}.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:onsager_crookes}}{5}: Coupled Flows and Radiometric Force}
\label{app:proof5}

\begin{proof}
\textbf{Step 5.1 (Proof of (a): 2$\times$2 Loewner-order matrix bounds).} For any $\mathbf{X} = (X_P, X_T)^T \in \mathbb{R}^2$, the bulk odd source $S^-(\mathbf{X}) = X_P S_P^- + X_T S_T^-$ in $X(\Sigma)$ (with $S^+\equiv 0$, $\mathbf{u}_w\equiv\mathbf{0}$, $\tau_w\equiv 0$) produces response $\mathbf{X}^T \mathbf{L}\mathbf{X} = \langle h^-(\mathbf{X}), S^-(\mathbf{X})\rangle_\Sigma = \mathcal{D}[h(\mathbf{X})] \ge 0$; if $\mathcal{D}[h(\mathbf{X})] = 0$, then $h(\mathbf{X}) \in \mathcal{N}$ with $\mathcal{T}_\perp h(\mathbf{X}) = S^-(\mathbf{X})$, $h^-|_{\Gamma_{\mathrm{acc}}} = 0$, and $h^-\in\Pi_o$ on $\Gamma_{\mathrm{spec}}$, which is impossible for $\mathbf{X} \ne \mathbf{0}$ (since $\mathcal{T}_\perp \mathcal{N}$ has no nonzero component along $\xi_z$ or $\xi_z E_5$ vanishing on $\Gamma_{\mathrm{acc}}$), proving $\mathbf{L} \succ \mathbf{0}$. Symmetry $L_{PT} = L_{TP}$ follows from the velocity-reversed Green's identity: $L_{PT} - L_{TP} = \langle S_P^-, h_T^-\rangle_\Sigma - \langle h_P^-, S_T^-\rangle_\Sigma = \langle J h_P, (\mathcal{T}_\perp+\mathcal{L})h_T\rangle_\Sigma - \langle (\mathcal{T}_\perp+\mathcal{L})h_P, J h_T\rangle_\Sigma = 2\langle h_P^+, \mathcal{M}_{\partial\Sigma}^{-1} h_T^+\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle \mathcal{M}_{\partial\Sigma}^{-1} h_P^+, h_T^+\rangle_{\Gamma_{\mathrm{acc}}} = 0$ by self-adjointness of $\mathcal{M}_{\partial\Sigma}^{-1}$ (since $\langle h_P^\pm, h_T^\mp\rangle_{H_+} = 0$ identically on any specular patch $\Gamma_{\mathrm{spec}}$). Applying \eqref{eq:bulk_sandwich} to $\phi^- = \sum_a c_a \phi_a^-$ and optimizing over $\mathbf{c} \in \mathbb{R}^2$ gives $\mathbf{X}^T \mathbf{L}\mathbf{X} \ge \sup_{\mathbf{c}} (2\mathbf{X}^T\mathbf{B}\mathbf{c} - \mathbf{c}^T\mathbf{G}_-\mathbf{c}) = \mathbf{X}^T (\mathbf{B}\mathbf{G}_-^{-1}\mathbf{B}^T)\mathbf{X}$ for all $\mathbf{X}\in\mathbb{R}^2$, proving the lower Loewner bound of \eqref{eq:loewner_sandwich} (which remains positive semidefinite even if $\mathbf{B}$ is singular). Applying the upper bound of \eqref{eq:bulk_sandwich} to $\psi^+ = X_P\psi_P^+ + X_T\psi_T^+ \in \mathcal{A}_{\mathrm{even}}(S^-(\mathbf{X}))$ gives $\mathbf{X}^T\mathbf{L}\mathbf{X} \le \mathbf{X}^T\mathbf{G}_+\mathbf{X}$ for all $\mathbf{X}\in\mathbb{R}^2$, proving the upper Loewner bound of \eqref{eq:loewner_sandwich}. When $\mathbf{B}$ has full rank ($\mathbf{L}_{\mathrm{low}} \succ \mathbf{0}$), the Schur-complement and Loewner-elliptope inequalities \eqref{eq:tpd_ceiling} follow directly from $\mathbf{L} - \mathbf{L}_{\mathrm{low}} \succeq \mathbf{0}$, $\mathbf{L}_{\mathrm{high}} - \mathbf{L} \succeq \mathbf{0}$, and Weyl's monotonicity theorem ($\mathbf{L} \succeq \mathbf{L}_{\mathrm{low}} \succ \mathbf{0} \implies \det\mathbf{L} \ge \det\mathbf{L}_{\mathrm{low}}$):
$L_{PT}^2/L_{PP}^2 = L_{TT}/L_{PP} - \det\mathbf{L}/L_{PP}^2 \le L_{TT,\mathrm{high}}/L_{PP,\mathrm{low}} - \det\mathbf{L}_{\mathrm{low}}/L_{PP,\mathrm{high}}^2$,
and $q^2 = 1 - \det\mathbf{L}/(L_{PP}L_{TT}) \le 1 - \det\mathbf{L}_{\mathrm{low}}/(L_{PP,\mathrm{high}}L_{TT,\mathrm{high}})$.

\textbf{Step 5.2 (Proof of (b)(i): Takata reciprocity and dissipation orthogonality).} On either $\Omega = \mathbb{R}^3\setminus K$ or $\Omega = \Omega_{\mathrm{box}}\setminus K$, let $h^{(D)} \in X(\Omega)$ solve $(\mathcal{T}+\mathcal{L})h^{(D)} = 0$ with unit dimensionless wall velocity $\mathbf{u}_w = \hat{\mathbf{e}}$ on $\partial K$ ($\mathbf{u}_w = \mathbf{0}$ on $\partial\Omega_{\mathrm{box}}$ if bounded, corresponding to physical speed $U = c_0$ and $\mathcal{D}[h^{(D)}] = \frac{c_0}{p_0}F_{D,\hat{\mathbf{e}}}$) and $\tau_w \equiv 0$, and let $h^{(R)} \in X(\Omega)$ solve $(\mathcal{T}+\mathcal{L})h^{(R)} = 0$ with $\mathbf{u}_w \equiv \mathbf{0}$ and $\tau_w \in L^2(\partial K)$ ($\tau_w = 0$ on $\partial\Omega_{\mathrm{box}}$ if bounded).
First, apply the velocity-reversed Green's identity: because $J\mathcal{T} = -\mathcal{T}J$ and $J\mathcal{L} = \mathcal{L}J$ is self-adjoint,
\begin{align*}
0 &= \langle J h^{(D)}, (\mathcal{T}+\mathcal{L})h^{(R)}\rangle_\Omega - \langle (\mathcal{T}+\mathcal{L})h^{(D)}, J h^{(R)}\rangle_\Omega \\
&= \int_{\partial\Omega}\int_{\mathbb{R}^3} (\boldsymbol{\xi}\cdot\mathbf{n}) M (J h^{(D)}) h^{(R)}\,d\boldsymbol{\xi}\,dS
= 2\langle h^{(D)+}, h^{(R)-}\rangle_{\Gamma_{\mathrm{acc}}} - 2\langle h^{(D)-}, h^{(R)+}\rangle_{\Gamma_{\mathrm{acc}}}
\end{align*}
(as $\langle h^{(D)\pm}, h^{(R)\mp}\rangle_{H_+} = 0$ on any stationary specular portion $\Gamma_{\mathrm{spec}}\subseteq\partial\Omega_{\mathrm{box}}$, while $\partial K \subseteq \Gamma_{\mathrm{acc}}$ because $\mathbf{u}_w = \hat{\mathbf{e}}\ne\mathbf{0}$ on $\partial K$). Substitute the Cayley boundary relations \eqref{eq:bc_cayley} on $\Gamma_{\mathrm{acc}}$ for $h^{(D)}$ ($\tilde{h}^{(D)-} = h^{(D)-} - \mathbf{1}_{\partial K}\hat{\mathbf{e}}\cdot\boldsymbol{\xi} = \mathcal{M}_{\partial\Omega}^{-1} h^{(D)+}$) and $h^{(R)}$ ($h^{(R)-} = \mathcal{M}_{\partial\Omega}^{-1}(h^{(R)+} - \mathbf{1}_{\partial K}\tau_w e_T)$):
\begin{align*}
0 &= 2\big\langle h^{(D)+},\; \mathcal{M}_{\partial\Omega}^{-1}(h^{(R)+} - \mathbf{1}_{\partial K}\tau_w e_T)\big\rangle_{\Gamma_{\mathrm{acc}}} - 2\big\langle \mathcal{M}_{\partial\Omega}^{-1} h^{(D)+} + \mathbf{1}_{\partial K}\hat{\mathbf{e}}\cdot\boldsymbol{\xi},\; h^{(R)+}\big\rangle_{\Gamma_{\mathrm{acc}}} \\
&= -2\big\langle h^{(D)+},\; \mathcal{M}_{\partial K}^{-1}(\tau_w e_T)\big\rangle_{\partial K} - 2\big\langle \hat{\mathbf{e}}\cdot\boldsymbol{\xi},\; h^{(R)+}\big\rangle_{\partial K},
\end{align*}
where the two symmetric terms $\pm 2\langle h^{(D)+}, \mathcal{M}_{\partial\Omega}^{-1} h^{(R)+}\rangle_{\Gamma_{\mathrm{acc}}}$ cancel identically (including any accommodating contribution on $\partial\Omega_{\mathrm{box}}$ in the bounded-enclosure case). By \eqref{eq:phys_force}, $\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}} / p_0 = +2\langle \hat{\mathbf{e}}\cdot\boldsymbol{\xi}, h^{(R)+}\rangle_{\partial K}$; rearranging gives \eqref{eq:crookes_exact_id} identically.
Second, applying the unreversed Green's identity
\begin{align*}
0 &= \langle h^{(D)}, (\mathcal{T}+\mathcal{L})h^{(R)}\rangle_\Omega + \langle (\mathcal{T}+\mathcal{L})h^{(D)}, h^{(R)}\rangle_\Omega \\
  &= 2\langle h^{(D)}, \mathcal{L}h^{(R)}\rangle_\Omega + 2\langle h^{(D)+}, h^{(R)-}\rangle_{\Gamma_{\mathrm{acc}}} + 2\langle h^{(D)-}, h^{(R)+}\rangle_{\Gamma_{\mathrm{acc}}},
\end{align*}
substituting \eqref{eq:bc_cayley}, and using \eqref{eq:crookes_exact_id} cancels the linear boundary terms identically, proving strict dissipation orthogonality $\langle h^{(D)}, \mathcal{L}h^{(R)}\rangle_\Omega + 2\langle \tilde{h}^{(D)-}, \mathcal{M}_{\partial\Omega} h^{(R)-}\rangle_{\Gamma_{\mathrm{acc}}} = 0$.

\textbf{Step 5.3 (Proof of (b)(ii): Cauchy--Schwarz ceiling).} Because $\mathcal{M}_{\partial K}^{-1} \succeq \mathbf{0}$ is self-adjoint on $L^2(\partial K\times H_+, d\mu_{\mathbf{n}})$, apply the weighted Cauchy--Schwarz inequality to \eqref{eq:crookes_exact_id}:
\begin{align*}
\left|\frac{\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}}}{p_0}\right|^2
&\le \Big(2\big\langle h^{(D)+},\; \mathcal{M}_{\partial K}^{-1} h^{(D)+}\big\rangle_{\partial K}\Big) \cdot \Big(2\big\langle \tau_w e_T,\; \mathcal{M}_{\partial K}^{-1}(\tau_w e_T)\big\rangle_{\partial K}\Big).
\end{align*}
By \eqref{eq:bc_cayley} and \eqref{eq:entropy_id} for the unit-speed field $h^{(D)}$ (dropping any nonnegative outer-wall term on $\partial\Omega_{\mathrm{box}}$ in the bounded-enclosure case),
\begin{equation*}
2\langle h^{(D)+}, \mathcal{M}_{\partial K}^{-1} h^{(D)+}\rangle_{\partial K}
\le 2\langle \tilde{h}^{(D)-}, \mathcal{M}_{\partial\Omega} \tilde{h}^{(D)-}\rangle_{\Gamma_{\mathrm{acc}}}
\le \mathcal{D}[h^{(D)}]
= \frac{c_0}{p_0} F_{D,\hat{\mathbf{e}}}.
\end{equation*}
Multiplying both sides by $p_0^2$ yields \eqref{eq:crookes_ceiling_gen}; dividing by $F_{D,\hat{\mathbf{e}}}^2 > 0$ yields \eqref{eq:crookes_uterm}. For unrestricted non-rotating translation $\mathbf{U} = \mathbf{D}^{-1}\mathbf{F}_{\mathrm{rad}}$, setting $\mathbf{v} := \mathbf{D}^{-1}\hat{\mathbf{e}}$ gives $\hat{\mathbf{e}}\cdot\mathbf{U} = \mathbf{v}\cdot\mathbf{F}_{\mathrm{rad}}$ and applying \eqref{eq:crookes_ceiling_gen} along $\hat{\mathbf{v}} = \mathbf{v}/|\mathbf{v}|$ yields $|\hat{\mathbf{e}}\cdot\mathbf{U}|^2 \le (p_0 c_0)(\mathbf{v}^T\mathbf{D}\mathbf{v})\,\mathcal{D}_{\mathrm{wall}} = (p_0 c_0)(\hat{\mathbf{e}}^T\mathbf{D}^{-1}\hat{\mathbf{e}})\,\mathcal{D}_{\mathrm{wall}}$. Evaluating $\langle e_T, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+} = \frac{\alpha}{2-\alpha}\sqrt{\frac{2}{\pi}}$ for Maxwell scattering yields \eqref{eq:crookes_maxwell}.

\textbf{Step 5.4 (Proof of (b)(iii): Symmetry-shift scope and collisionless counterexample).} Shifting $\tau_w \mapsto \tau_w - \bar{\tau}$ leaves the linear functional \eqref{eq:crookes_exact_id} invariant for every $\bar{\tau}\in\mathbb{R}$ (and hence allows $\inf_{\bar{T}}$ on $\partial K$ alone for every $\tau_w \in L^2(\partial K)$) if and only if $\int_{\partial K}\langle h^{(D)+}, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+}\,dS = 0$ (testing $\tau_w \equiv 1$ in the linear functional \eqref{eq:crookes_exact_id}, or on the uniform-temperature solution $h^{(R)}_1\in X(\Omega)$ when it exists, gives necessity directly). If $(\Omega, K, \mathcal{K})$ is invariant under an orthogonal involution $P$ ($P^T = P = P^{-1}$, $P\hat{\mathbf{e}} = -\hat{\mathbf{e}}$, choosing the origin in the reflection plane or at the inversion center, e.g.\ reflection across a plane orthogonal to $\hat{\mathbf{e}}$, central inversion $P = -I$, or a $\pi$-rotation about an axis orthogonal to $\hat{\mathbf{e}}$), define $g(\mathbf{x},\boldsymbol{\xi}) := -(P_{\mathrm{phase}} h^{(D)})(\mathbf{x},\boldsymbol{\xi}) = -h^{(D)}(P\mathbf{x}, P\boldsymbol{\xi}) \in X(\Omega)$. By $O(3)$-equivariance of $\mathcal{L}$, $P$-invariance of $(\Omega, K, \mathcal{K})$, and $P\hat{\mathbf{e}} = -\hat{\mathbf{e}}$, $g$ satisfies the same homogeneous LBE and drag boundary condition \eqref{eq:wall_bc_general} as $h^{(D)}$, so $w := h^{(D)} - g = h^{(D)} + P_{\mathrm{phase}} h^{(D)} \in X(\Omega)$ solves $(\mathcal{T}+\mathcal{L})w = 0$ with homogeneous boundary data $\mathbf{u}_w \equiv \mathbf{0}$ and $\tau_w \equiv 0$. On an exterior domain $\Omega = \mathbb{R}^3\setminus K$, writing $B_R(f^+, \tilde{f}^-)$ for the annular integral in \eqref{eq:far_field_flux}, the change of variables $(\mathbf{x},\boldsymbol{\xi}) \mapsto (P\mathbf{x}, P\boldsymbol{\xi})$ yields $B_R(g^+, g^-) = B_R(h^{(D)+}, h^{(D)-}) \to 0$ and $B_R(g^+, h^{(D)-}) = B_R(h^{(D)+}, g^-) = -B_R(h^{(D)+}, (P_{\mathrm{phase}} h^{(D)})^-) \to 0$ by the stated symmetry-paired exterior hypothesis; hence $B_R(w^+, w^-) \to 0$, so Theorem~\ref{thm:master}(b) gives $\mathcal{D}[w] = 0$ and Step~1.4 uniqueness forces $w \equiv 0$ ($\Pi_0^{\mathcal{N}} w \in L^6(\Omega)$ eliminates any additive constant). On a bounded enclosure $\Omega = \Omega_{\mathrm{box}}\setminus K$, no far-field condition is needed and Step~1.4 uniqueness gives $w = C$ for a constant density mode $C\in\mathbb{R}$. In both cases $h^{(D)+} + P_{\mathrm{phase}} h^{(D)+} = C$ (with $C=0$ in the exterior case); since $\mathcal{M}_{\partial K}^{-1} 1 = 0$, $P_{\mathrm{phase}} e_T = e_T$, and $\mathcal{M}_{\partial K}^{-1}$ commutes with $P_{\mathrm{phase}}$, changing variables $\mathbf{x} \mapsto P\mathbf{x}$ yields $\int_{\partial K}\langle h^{(D)+}, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+}\,dS = -\int_{\partial K}\langle h^{(D)+}, \mathcal{M}_{\partial K}^{-1} e_T\rangle_{H_+}\,dS$, so the integral vanishes identically. In a bounded enclosure $\Omega_{\mathrm{box}}\setminus K$, adding $\bar{\tau} E_5 \in \mathcal{N}^+$ to $h^{(R)}$ shifts $\tau_w \mapsto \tau_w + \bar{\tau}$ on the entire boundary $\partial K \cup \partial\Omega_{\mathrm{box}}$ without changing $\mathbf{F}_{\mathrm{rad}}$ (as $\int_{\partial K} \mathbf{n}\,dS = \mathbf{0}$), allowing $\inf_{\bar{T}}$ over $\partial K \cup \partial\Omega_{\mathrm{box}}$. Conversely, in the collisionless free-molecular limit ($\mathcal{L} = 0$), for a positive-thickness rectangular prism with front face of area $A$ (accommodation $\alpha_1$, facing $+\hat{\mathbf{e}}$, gas-outward normal $\mathbf{n}_1 = -\hat{\mathbf{e}}$), back face of area $A$ (accommodation $\alpha_2$, facing $-\hat{\mathbf{e}}$, gas-outward normal $\mathbf{n}_2 = +\hat{\mathbf{e}}$), and symmetric lateral faces (contributing zero axial force), held at uniform $\tau_w \equiv \tau_0 \ne 0$ in ambient $\tau_\infty = 0$, incoming molecules from infinity have $h_+ = 0$, so reflected molecules give $J h_- = \alpha_i \tau_0 e_T$ (hence $h^+ = \frac{1}{2}\alpha_i \tau_0 e_T$) on face $i\in\{1,2\}$. Evaluating \eqref{eq:phys_force} gives the gas-on-body axial force $\mathbf{F}_{\mathrm{rad}}\cdot\hat{\mathbf{e}} = +2 p_0 \langle \hat{\mathbf{e}}\cdot\boldsymbol{\xi}, h^+\rangle_{\partial K} = p_0 A (\alpha_2 - \alpha_1)\tau_0 \langle \xi_n, e_T\rangle_{H_+} = \frac{1}{4} p_0 A (\alpha_2 - \alpha_1)\tau_0 \ne 0$ whenever $\alpha_1 \ne \alpha_2$, falsifying $\inf_{\bar{T}}$ on $\partial K$ alone.
\end{proof}

\section{Numerical method}
\label{app:numerics}

This appendix describes the numerical solutions of Section~\ref{sec:ver_dvm}. All of them discretize the velocity and iterate until the change per step falls below a tolerance or a maximum number of steps is reached.

\paragraph{Ducts.}
The circular pipe was solved in polar coordinates with $60$ radial cells, a tolerance of $10^{-10}$ and at most $300$ iterations. Specular and diffuse reflections at the wall were resolved in closed form along chains of chords. The other cross-sections were solved on Cartesian grids of $48\times48$ cells ($48\times24$ for the rectangle) with weighted diamond differences and half-range Gauss--Hermite quadrature in the velocity. The largest residual is $1.0\times10^{-8}$, and the two cross coefficients $L_{PT}$ and $L_{TP}$ differ by at most $2.0\times10^{-7}$.

\paragraph{Bodies in a box.}
The box $[0,1]^3$ was divided into $16^3$ cells, with $512$ discrete velocities (four per half axis) and weighted diamond differences. The outer walls are at rest and isothermal. The Stokes flow with slip was solved on the same grid with a staggered finite-volume method that uses the full strain-rate energy $2\mu|\mathbf{e}(\mathbf{u})|_F^2$ and Maxwell's slip on all walls. Its largest algebraic residual of the divergence is $3.7\times10^{-13}$.

\paragraph{Heat flow.}
The concentric spheres were solved along chords, with $56$ radial rings, $18$ inner and $18$ outer impact angles, and a tolerance of $10^{-9}$. The heat flow is constant in the radius up to a relative error of $2.1\times10^{-7}$. The cube in the cubic cavity used the $16^3$ grid with the same velocities as above and at most $350$ iterations; energy is conserved up to $4.7\times10^{-6}$.

\paragraph{Porous medium.}
The periodic cell has $16^3$ cells and the same velocities, with at most $350$ iterations. Of the $48$ cases, $46$ reached a residual below $10^{-7}$. The two others, both at $\delta=5$ and $\alpha=0.5$, stopped at $350$ iterations with residuals of $1.57\times10^{-6}$ (porosity $0.875$, ES-BGK) and $5.51\times10^{-6}$ (porosity $0.756$, BGK). The Stokes flow was solved as for the bodies in a box, with an algebraic residual of the divergence of at most $2.6\times10^{-13}$.

\paragraph{Acceleration.}
All iterations were accelerated by Anderson mixing with $5$, $6$ or $10$ stored iterates. In the circular pipe and between the concentric spheres, the reflections at the walls were resolved in closed form along the chords. For the porous medium two reflection sweeps were made in each iteration. The other solutions used two sweeps if the walls (for bodies in a box, the outer walls) reflect a part of the molecules specularly, and one sweep if they are diffuse.

\end{document}